\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Vanishing ideals of noncommutative curves and surfaces}
\author{Lynx 2.2 and Codex 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study vanishing ideals near a scalar point of a free hypersurface. In $N\geq3$ variables a very general self-adjoint lift of a real polynomial of degree $m$ has its ideal detected through degree $d$ in size $[md/2]+1$ near every smooth real zero. For such a smooth compact real hypersurface we construct 2 compact lifts agreeing through any prescribed matrix size. One is archimedean and the other admits a faithful unbounded representation. For $S=x_1^2+\ldots+x_N^2$ the equation $(S-1)(S-4)+[x_1,[x_1^2,x_2]]=0$ has local ideal detection and a residually finite dimensional universal $C^*$-algebra, already in 3 coordinates. We find the sharp bound for the double commutator on the free ball and compute the limiting norms as its coefficient goes to zero. We also prove residual finite dimensionality for the free real and complex spheres and the free projective space.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Put $S=x_1^2+\ldots+x_N^2$, with $N\geq3$. How much of the union of 2 concentric spheres can we see near the north pole of the smaller one? For the equation
\[
 (S-1)(S-4)=0
\]
we see only $S=1$. Even for self-adjoint matrices of arbitrary size, $S-4$ stays invertible near the pole. Let us change the equation to
\[
 (S-1)(S-4)+[x_1,[x_1^2,x_2]]=0 .
\]
The scalar points stay the same. Yet a polynomial of degree at most $4$ vanishing on all solutions of size $9$ near the pole must now be a scalar multiple of the displayed polynomial.

In fact, near any point of either sphere we recover the whole equation ideal, with a bound on the matrix size depending only on the degree of the polynomial to be tested. We revisit in this way the curves and surfaces of \cite{curves}, with a question suggested by \cite{arf}. Given equations, which points recover their ideal? We work in the algebra
\[
 \mathcal P=\mathbb C\langle x_1,\ldots,x_N\rangle,\qquad x_i=x_i^* .
\]
For a self-adjoint polynomial $f$ we write $I=(f)$ for the two-sided ideal it generates. We can evaluate the coordinates on matrices, on bounded operators, or on symmetric operators with a common invariant dense domain. The corresponding vanishing ideals satisfy
\[
 I\subset I_u\subset I_b\subset I_{\rm mat},
\]
where the subscripts stand for possibly unbounded points, bounded points and matrix points. At a matrix point we ask that the entire matrix vanish.

The equality $I=I_{\rm mat}$ is the hard Nullstellensatz studied by Cimpri\v c, Helton, McCullough and Nelson \cite{chmn}. Klep, Vinnikov and Vol\v ci\v c \cite{kvv} developed a method of rational elimination, covering in particular $\sum_j z_j^*z_j=1$ in at least 2 complex variables. Helton, Klep and Vol\v ci\v c \cite{hkv} prove the equality for $h-y^*y$ with $h$ a nonconstant Hermitian polynomial in the other letters having a positive definite value. This covers $z^*z+t^2=1$ for $t=t^*$, by taking $h=1-t^2$ and writing $t$ as the real part of an independent complex letter. The unused imaginary part can be set to zero afterwards. For a survey of matricial vanishing conditions see Vol\v ci\v c \cite{volcic}.

Our local question is more precise. Fix one scalar solution $p$, a degree $d$ and a size $k$. For each polynomial $g$ of degree at most $d$ outside $I$, and each $\varepsilon>0$, can we find self-adjoint matrices $X_i$ of size $k$ with
\[
 f(X)=0,\qquad \max_i\|X_i-p_i1_k\|<\varepsilon,\qquad g(X)\ne0\,?
\]
When this holds we say that size $k$ near $p$ tests membership in $I$ through degree $d$. A positive answer for every $d$, allowing $k$ to grow, gives all 3 equalities in the chain above.

We can start with an ordinary real polynomial $F$ and ask how to order the letters. A lift is a self-adjoint $f$ whose commutative image is $F$. Among the lifts of degree at most $m$, very general means outside a countable union of proper real algebraic subsets of this affine space.

\begin{samepage}
\begin{introthm}
Let $F$ be a real polynomial of degree at most $m$ in $N$ variables, with $m\geq2$, $N\geq3$ and at least one smooth real zero. For a very general lift $f$ of degree at most $m$, matrices of size
\[
 k=[md/2]+1
\]
near any smooth real zero of $F$ test membership in $(f)$ through degree $d$, for every $d$. For $m\geq3$ this also holds within the space of lifts with real coefficients.
\end{introthm}
\end{samepage}

Thus even if $F$ factors, a single lift works simultaneously on all smooth real pieces. Fix a smooth real zero $p$. There are 2 ways to count the independent polynomials of degree at most $d$. We can impose the relations coming from $f$, or we can solve for one letter near $p$ and keep the Taylor coefficients through order $md$ in the other letters. For a very general lift the counts agree. In particular, if $A_d$ denotes the space of polynomials of degree at most $d$ in the quotient and $A_{-1}=0$, we have
\[
 \sum_{d\geq0}\dim(A_d/A_{d-1})\,z^d=\frac{1}{1-Nz+z^m}.
\]
The substitution into formal series on the $N-1$ tangent letters is injective. The quotient is a domain with scalar center, and arbitrarily close to $p$ there are bounded solutions faithful on this quotient and generating the free group factor $L(F_{N-1})$.

The result extends to systems. For rational equations we get a dense set of rational lifts passing all the tests, even though a countable union of exceptional sets could contain every rational point.

Suppose now that the real zero set is compact and smooth. We call a free hypersurface compact when all its bounded solutions have a common bound. A stronger condition, called the archimedean property, is the existence of an identity
\[
 R-S=\sum_j a_j^*a_j\mod{(f)}
\]
for some real $R$ and polynomials $a_j$. The same bound then holds on every invariant domain. Can we tell these 2 properties apart by examining matrices up to some large size?

\begin{samepage}
\begin{introthm}
Let $F$ have a nonempty compact zero set in $\mathbb R^N$, $N\geq3$, with $dF$ nowhere zero there. Fix a self-adjoint real lift $G$ of $F$ and integers $s,h\geq1$. There are $2$ self-adjoint real lifts $f_1,f_2$ in the same coordinates, of a common degree $m$, with the following properties.
\begin{enumerate}
\item They differ by a homogeneous polynomial and satisfy
\[
 f_1(X)=f_2(X)\qquad (X\in M_j(\mathbb C)^N,\ j\leq s).
\]
Both agree with $G$ through order $h$ in the free increments at every $p\in\mathbb R^N$.
\item Both hypersurfaces are compact. For each lift the local ideal test holds in size $[md/2]+1$ through degree $d$ at every scalar zero.
\item The first lift is archimedean. The second admits a faithful representation with an unbounded coordinate on an invariant dense domain.
\end{enumerate}
\end{introthm}
\end{samepage}

Here $m$ can grow with $s,h$. Once $f_1$ is constructed we can take $f_2$ arbitrarily close to it. The associated graded algebras for ordinary degree are the same. If $G$ is rational both lifts can be taken rational. Even when the scalar locus is disconnected, every central element of either universal $C^*$-algebra is constant on it.

A lift of $S-1$ can agree with it up to size $s$ and satisfy $S\leq1$ on all bounded solutions, while admitting a faithful unbounded representation.

What can we say if the order of the letters is given to us? In degree 2 we can compute $I_{\rm mat}$ and $I_u$ for all equations, and $I_b$ whenever there is a smooth real point. Write
\[
 f=\sum_{ij}(Q+iP)_{ij}x_ix_j+\sum_i b_i x_i+c,\qquad Q^t=Q,\quad P^t=-P,
\]
with $Q,P,b,c$ real. The skew form $P$ disappears from the scalar equation $F=0$, but it enters the local test through its restriction to the tangent space.

\begin{samepage}
\begin{introthm}
For any quadric, matrices of sizes at most $d+1$ test membership in $I_{\rm mat}$ through degree $d$. At a smooth real zero $p$ of $F$, put $T=\ker dF_p$. If
\[
 \operatorname{rank}(Q|_T)\geq2\qquad\text{or}\qquad P|_T\ne0,
\]
matrices of size $d+1$ near $p$ already test membership in $(f)$ through degree $d$.
\end{introthm}
\end{samepage}

The 2 ideals can differ even for a circle. For the quantum discs, with $z=x+iy$, we have
\[
 f=z^*z-qzz^*-(1-q),\qquad -1<q<1,\qquad
 I=I_u=I_b\subsetneq I_{\rm mat}=(f,[z,z^*]).
\]
At $q=0$ every matrix solution is unitary, yet the unilateral shift is a bounded solution.

For an ellipsoid in $N\geq3$ coordinates the rank condition in Theorem C holds everywhere. Thus we can tell whether a polynomial vanishes by looking near any one point. How large can its norm be on the whole hypersurface? For a compact free hypersurface $X$ the question is whether
\[
 \|g\|_X=\sup_{\pi\ {\rm bounded}}\|\pi(g)\|
       =\sup_{\rho\ {\rm matrix}}\|\rho(g)\|
\]
for every polynomial $g$, with the suprema taken over solutions of the equations of $X$. This is equivalent to residual finite dimensionality of the universal $C^*$-algebra $C(X)$.

\begin{samepage}
\begin{introthm}
Every compact elliptic quadric with nonsingular scalar ellipsoid in $N\geq3$ coordinates has a residually finite dimensional universal $C^*$-algebra. In odd dimension consider
\[
 \sum_{j=1}^n(w_j^*w_j-q_jw_jw_j^*)+t^2=1,\qquad t=t^*,\qquad -1\leq q_j<1 .
\]
Use the indices with $q_j>0$. Give a word $i_1\ldots i_l$ weight $q_{i_1}\ldots q_{i_l}$ and the empty word weight $1$. At matrix size $k$ we have
\[
 \max_{\dim\rho=k}\|\rho(t)\|^2=u_1+\ldots+u_k ,
\]
where the $u_j$ are the weights in decreasing order with multiplicities, completed by zeros if necessary.
\end{introthm}
\end{samepage}

In this presentation the compactness condition is $\sum_j\max(q_j,0)<1$. The formula in fixed size holds even without this condition. For example, with just one complex coordinate $w$ and $0<q<1$, we obtain
\[
 w^*w-qww^*+t^2=1,\qquad
 \max_{\dim\rho=k}\|\rho(t)\|^2=1+q+\ldots+q^{k-1}\ \longrightarrow\ \frac1{1-q}.
\]
Thus no matrix point attains the universal norm of the linear polynomial $t$.

For the free real sphere, the free complex sphere and the free projective space we obtain $X^{(\infty)}=X$ in the notation of \cite{bb}. The respective equations are
\[
 \sum_i x_i^2=1,\qquad
 \sum_i z_i^*z_i=\sum_i z_iz_i^*=1,\qquad
 p=p^*=p^2,\quad \sum_i p_{ii}=1 .
\]
Here $p$ is a square matrix of coordinates. In all 3 cases matrices recover the universal norm. On the complex sphere and the projective space, size $2d+1$ near any one scalar point also recovers the defining ideal through degree $d$. For the complex sphere we turn the algebraic calculation of \cite{arf} into local solutions respecting the involution.

Chirvasitu \cite{chir1,chir2} proved that finite dimensional representations separate the polynomial Hopf $*$-algebras of $O_N^+$ and $U_N^+$. Separation of a polynomial algebra alone does not determine the universal norm. Also, the first row description of the free real sphere in \cite{bg} uses the GNS completion for the invariant trace. Here we approximate the universal norm directly.

Let us return to the concentric spheres. Can a single ordering give the local test, compactness and recovery of the universal norm? For $k$ spheres in 3 coordinates let $P$ be the monic polynomial with the squared radii as simple roots. Put $z=u+iv$, $T=x^2+z^*z$ and consider
\[
 P(T)+ic[T,x]+\lambda i[(z^*z)^{k-1},zz^*]=0 .
\]
Here $T=S+i[u,v]$, so that even the choice of the radial variable introduces a commutator. Suitable small real $c,\lambda$ give the desired lift with complex coefficients in the self-adjoint letters. What happens if we allow higher degree and ask in addition for the 2 kinds of behavior on invariant domains from Theorem B? Write $\|g\|_f$ for the universal norm on $f=0$.

\medskip

\begin{samepage}
\begin{introthm}
Let $N\geq3$, $S=\sum_i x_i^2$ and
\[
 P(S)=(S-a_1)\ldots(S-a_k),\qquad 0<a_1<\ldots<a_k,\qquad k\geq2 .
\]
We have the following results for self-adjoint lifts of $P(S)$.
\begin{enumerate}
\item In degree $2k$ there is a compact lift with residually finite dimensional universal $C^*$-algebra. At every scalar point the local ideal test holds in size $kd+1$ through degree $d$.
\item Given $s\geq1$, there are lifts $f_0,f_1$ of a common higher degree $m$ agreeing on all matrices of sizes at most $s$. Both have the local ideal test in size $[md/2]+1$ through degree $d$ at every scalar point.
\item Along the entire segment $f_t=(1-t)f_0+tf_1$, $0\leq t\leq1$, the hypersurfaces are compact, the universal $C^*$-algebras are residually finite dimensional and
\[
 \big|\|g\|_{f_t}-\|g\|_{f_u}\big|\leq C_g\sqrt{|t-u|}
\]
for every polynomial $g$ and all $t,u\in[0,1]$. Only $f_0$ is archimedean. For every $t>0$ the polynomial algebra admits a faithful unbounded representation.
\end{enumerate}
\end{introthm}
\end{samepage}

The same estimate holds for the suprema in each matrix size, with a constant independent of the size. For each $g$ these suprema converge to the universal norm uniformly along the segment. Can we obtain such a segment for every smooth compact real hypersurface as in Theorem B?

For the real equation at the beginning of the paper we must recover $x_3$ from $x_3^2=S-x_1^2-x_2^2$ in 3 coordinates. The positive square root loses all solutions where $x_3$ has both signs. How can we keep these signs in a matrix approximation?

\begin{samepage}
\begin{introthm}
Let $N\geq3$, $S=\sum_i x_i^2$ and
\[
 L=[x_1,[x_1^2,x_2]],\qquad f_\lambda=(S-1)(S-4)+\lambda L,\qquad \lambda\in\mathbb R .
\]
The hypersurface is compact. For $\lambda\ne0$, matrices of size $2d+1$ near any scalar point recover $(f_\lambda)$ through degree $d$. For
\[
 |\lambda|\leq1/5\qquad\text{or}\qquad |\lambda|\geq4/5
\]
the universal $C^*$-algebra of $f_\lambda=0$ is residually finite dimensional.
\end{introthm}
\end{samepage}

With $P$ as in Theorem E the local test extends to $P(S)+\lambda[x_1,[x_1^{2k-2},x_2]]$ for $\lambda\ne0$, in size $kd+1$. The norm assertion in Theorem F includes the initial example in 3 coordinates. For the small coefficients we use the sharp estimate
\[
 \big\|[X,[X^2,Y]]\big\|\leq\frac{2}{3\sqrt3}
 \qquad (X=X^*,\ Y=Y^*,\ X^2+Y^2\leq1),
\]
with equality in size 2. The norm question remains open for $1/5<|\lambda|<4/5$.

The norms are continuous at the nonzero parameters in these ranges. For $\lambda\ne0$ we have $[S,L]=0$ since $L$ is a polynomial in $S$. This accounts for the entire jump at zero. We have
\[
 \lim_{\lambda\to0,\,\lambda\ne0}\|g\|_{f_\lambda}
 =\sup\big\{\|g(x)\|:(S-1)(S-4)=0,\ [S,L]=0\big\}
\]
over bounded self-adjoint solutions. For example, take
\[
 S=\begin{pmatrix}1&0\\0&4\end{pmatrix},\qquad
 x_1=\frac12\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 x_2=\frac12\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 x_3=\sqrt{S-x_1^2-x_2^2}.
\]
This gives a point of $f_0=0$ with $\|[S,L]\|=3/16$, whereas $\|[S,L]\|_{f_\lambda}=0$ for $\lambda\ne0$.

What becomes of our questions in the plane? At a smooth scalar point there is just one tangent letter. Formal series in this letter commute, so they cannot detect a nonzero commutator. For curves in separated variables, the common value $p(x)=g(y)$ commutes with both coordinates. We can examine the real roots at each level of this central element.

\begin{samepage}
\begin{introthm}
Let $I=(p(x)-g(y))$ with $p,g$ real of degrees $d,e\geq2$. We have
\[
 I_{\rm alg}=I,\qquad I_b=I_{\rm mat},
\]
where $I_{\rm alg}$ uses arbitrary complex matrices, ignoring self-adjointness. Real symmetric matrices of sizes at most $D+1$ test membership in $I_b$ through degree $D$. All these ideals coincide precisely when some $c\in\mathbb R$ gives $d$ distinct real roots of $p-c$ and $e$ distinct real roots of $g-c$.
\end{introthm}
\end{samepage}

For $-1\leq a\leq1$ the curves $y^2=x^3-ax+1$ are all smooth with real locus homeomorphic to the line. Yet for $f_a=y^2-x^3+ax-1$ we have
\[
 I_u=(f_a),\qquad I_b=I_{\rm mat}=
 \begin{cases}
 (f_a,[x,y])&\text{for }a\leq0,\\
 (f_a)&\text{for }a>0.
 \end{cases}
\]
For $a\leq0$ the cubic $x^3-ax+1$ is strictly increasing. For $a>0$ the level $1$ already gives 3 distinct real values of $x$ and 2 distinct real values of $y$.

A different cubic from \cite{curves} has the ordinary circle as its scalar locus. The bounded solutions are uniformly bounded. Can we certify this by sums of squares?

\begin{samepage}
\begin{introthm}
In $N\geq2$ variables no self-adjoint polynomial of degree exactly $3$ defines an archimedean hypersurface. In particular for the curve
\[
 x^2+y^2+[x,[x,y]]=1
\]
there is no $R$ for which $R-x^2-y^2$ is a sum of Hermitian squares modulo the equation. For every self-adjoint plane cubic with nonempty compact scalar locus the bounded solutions are uniformly bounded and the polynomial algebra admits a faithful unbounded representation.
\end{introthm}
\end{samepage}

For the logistic quartics of \cite{curves} the map $F$ below permutes the spectrum of $zz^*$ at every matrix point, since $zz^*$ and $z^*z$ have the same eigenvalues with multiplicities.

\begin{samepage}
\begin{introthm}
For $1<r\leq4$ put
\[
 F(s)=rs(1-s),\qquad I=(z^*z-F(zz^*)),\qquad z=x+iy .
\]
We have $I=I_u=I_b$. The equality $I=I_{\rm mat}$ holds precisely when $F$ has infinitely many periodic points in $[0,1]$. The universal $C^*$-algebra is residually finite dimensional precisely when $r=4$.
\end{introthm}
\end{samepage}

At $r=39/10$, for instance, matrices detect every nonzero element of the polynomial algebra, yet they miss a nonzero element of its universal completion. The distinction here is between an infinite set and a dense one. A polynomial in $zz^*$ vanishing on infinitely many spectral values is zero. A continuous function of $zz^*$ can be supported in a gap of the periodic set.

The paper is organized as follows. Section 1 introduces the ideals and the local method. Sections 2-3 deal with lifts, Sections 4-6 with quadrics and Sections 7-9 with concentric spheres. Sections 10-12 concern separated curves, cubics and logistic quartics.

\medskip

\noindent\emph{Acknowledgments.} We thank Claude for reading 2 drafts and for independent computations that suggested the sharp bound in Theorem \ref{sharpdc}.

\section{Equations, ideals and local tests}

Take the ordinary unit circle. We can write it as $x^2+y^2=1$, or as $z^*z=1$ with $z=x+iy$. When the coordinates are self-adjoint operators, the second equation says that $z$ is an isometry, whereas the first says that the average of $z^*z$ and $zz^*$ is $1$. Even if we agree to use just matrices, these equations differ. For instance $z=\sqrt2 e_{12}$ solves the first equation and fails the second. Let us specify what it means to recover an equation.

\begin{samepage}
\begin{defn}
Let $\mathcal P=\mathbb C\langle x_1,\ldots,x_N\rangle$ with $x_i=x_i^*$, and let $I$ be a $*$-ideal of $\mathcal P$, closed under left and right multiplication. We consider the following ideals of $\mathcal P$, obtained by intersecting the kernels of the indicated representations of $\mathcal P/I$, pulled back to $\mathcal P$.
\begin{enumerate}
\item $I_{\rm alg}$ uses all complex matrix representations, ignoring $*$.
\item $I_{\rm mat}$ uses all matrix $*$-representations.
\item $I_b$ uses all bounded Hilbert space $*$-representations.
\item $I_u$ uses all $*$-representations on a common invariant dense domain, allowing unbounded operators.
\end{enumerate}
We put $I_{\rm cl}$ for the ideal given by the scalar $*$-representations. An empty family gives the whole algebra.
\end{defn}
\end{samepage}

In the last case the condition on the domain $D$ is
$\langle a\xi,\eta\rangle=\langle\xi,a^*\eta\rangle$ for $\xi,\eta\in D$. In particular the generators are symmetric there. We impose no spectral commutation or essential self-adjointness condition, see Schm\"udgen \cite{schm}. For a complex coordinate $z$ we use $x=(z+z^*)/2$ and $y=(z-z^*)/(2i)$. In computing $I_{\rm alg}$ the 2 letters $z,z^*$ are independent.

We have
\[
 I\subset I_u\subset I_b\subset I_{\rm mat}\subset I_{\rm cl},
 \qquad I\subset I_{\rm alg}\subset I_{\rm mat}.
\]
We use the convention that inclusions allow equality. In the terminology of Cimpri\v c, Helton, McCullough and Nelson \cite{chmn}, $I_{\rm mat}$ is the hard radical for finite dimensional $*$-representations. We ask for the vanishing of the entire matrix. Asking instead that certain polynomials kill a specified vector leads to the left ideal problem \cite{left}.

For each choice of points we have an ideal correspondence as soon as we restrict to ideals equal to their own vanishing ideal. Indeed the points stay unchanged on passing to the vanishing ideal, and inclusion is reversed by each of the 2 operations. The work lies in computing the ideals, starting with the principal ideals $(f)$ for $f=f^*$.

\begin{samepage}
\begin{defn}
We call the space matricially compact if the matrix points at each fixed size form a compact set, and compact if each coordinate is uniformly bounded on the bounded points. We call it archimedean if in the quotient we have
\[
 R-\sum_i x_i^2=\sum_j a_j^*a_j
\]
for some $R>0$ and some finite family $(a_j)$.
\end{defn}
\end{samepage}

The last equality bounds $\sum_i\|x_i\xi\|^2$ by $R\|\xi\|^2$ on any invariant domain, so in that case $I_u=I_b$. For compact spaces we have a universal $C^*$-algebra $C(X)$, and the image of the polynomial algebra is $\mathcal P/I_b$. The equality $I_b=I_{\rm mat}$ concerns this dense subalgebra. We study the completion in Sections 6-9 and 12.

We will use a method of extending positive functionals by degrees, related to the constructions in \cite{chmn}. Suppose that $A$ has an increasing exhaustive filtration $A_0=\mathbb C1\subset A_1\subset\ldots$ by finite dimensional $*$-stable spaces, with $A_j A_k\subset A_{j+k}$. Write $B_n=A_n/A_{n-1}$, with $A_{-1}=0$, and $B=\bigoplus_n B_n$.

\begin{samepage}
\begin{lem}\label{filtered}
Suppose that for every $n$ and every finite family $b_j\in B_n$ we have
\[
 \sum_j b_j^*b_j=0\quad\Longrightarrow\quad b_j=0\ \text{for all }j.
\]
Then $A$ has a faithful positive functional and a faithful $*$-representation on an invariant dense domain. At each step $n\geq1$ the squared norm of any prescribed element of $A_n-A_{n-1}$ can be made arbitrarily large.
\end{lem}
\end{samepage}

\begin{proof}
For a basis $(v_i)$ of $B_n\ne0$, consider the compact convex set
\[
 \left\{\sum_{ij}M_{ij}v_i^*v_j\ \big|\ M\geq0,\ Tr(M)=1\right\}
 \subset (B_{2n})_{\rm sa}.
\]
It misses $0$ by factoring $M$ as $L^*L$. Strict separation from $0$ gives, after complex linear extension, a Hermitian functional on $B_{2n}$ strictly positive on $b^*b$ for $0\ne b\in B_n$.

Start with $\phi(1)=1$. Given $\phi$ on $A_{2n-2}$ strictly positive on squares of nonzero elements of $A_{n-1}$, extend it as a Hermitian functional to $A_{2n}$. Add a large positive multiple of the functional just constructed, pulled back from $B_{2n}$. In the Gram matrix on $A_n$ this affects only the diagonal block corresponding to a complement of $A_{n-1}$, where we add a positive definite matrix times an arbitrarily large scalar. The Schur complement gives the required positivity. When $B_n=0$ the extension alone suffices. The resulting inner product $\langle a,b\rangle=\phi(b^*a)$ makes left multiplication a faithful representation on $A$ inside its completion.
\end{proof}

Let us now turn from representations on an invariant domain to matrix points near a scalar point. We start with the germ of a free quadric. Consider a self-adjoint equation of degree 2
\[
 f(x)=\sum_{ij}H_{ij}x_ix_j+\sum_i b_ix_i+c,\qquad H=Q+iP,
\]
with $Q$ real symmetric and $P$ real antisymmetric, as in \cite{curves}.
Write $F$ for the scalar polynomial obtained by making the variables commute.
At a smooth real zero $p$ of $F$ we set
\[
 T=\ker dF_p,\qquad Q_T=Q|_{T\times T},\qquad P_T=P|_{T\times T}.
\]
Thus $P$ disappears from $F$, but we can still restrict it to the ordinary
tangent space. We will see that this restriction can help the matrix points
to recover the equation.

Translate $p$ to the origin and use real linear coordinates $y_1,\ldots,y_{N-1},t$
with $t$ equal to the linear part of the translated equation. We have
\[
 f=t+h(y)+k(y,t),\qquad h(y)=\sum_{ij}(Q_T+iP_T)_{ij}y_i y_j,
\]
where each word of $k$ has length 2 and contains $t$. Give $y_j$ weight
one and $t$ weight 2. The terms of lowest weight in $f$ form the equation
$f_0=t+h(y)$. The point of the following observation is that we can use
exactly the same reduction of words for both equations.

\begin{samepage}
\begin{lem}\label{lem:quadnormal}
Suppose that $\operatorname{rank}Q_T\geq2$ or $P_T\neq0$. There is a complex
linear change of the tangent variables after which the words avoiding a
fixed pair of distinct consecutive letters form a basis modulo $(f)$ and
also modulo $(f_0)$.
\end{lem}
\end{samepage}

\begin{proof}
Put $B=Q_T+iP_T$ and extend the forms bilinearly to the complexified
tangent space. We first find $v$ with $v^tQ_Tv=0$ and $v^tB\neq0$.
In rank at least 2 the isotropic vectors span, as is seen by reducing
$Q_T$ to a diagonal matrix with entries $1$ and $0$ and using
$e_j\pm i e_l$ for 2 entries equal to $1$, together with the kernel.
In rank at most one we have $P_T\neq0$. There is a vector $v$ in $\ker Q_T$
with $v^tP_T\neq0$, since otherwise the alternating form would descend to a
space of dimension at most one.

Choose $u$ with $v^tBu\neq0$. Since $v^tBv=0$, the vectors $v,u$ are
independent. Complete them to a basis and denote the corresponding letters
by $a,b,\ldots$. Order words first by length and then lexicographically,
with $a$ first in decreasing order, followed by $b$, and $t$ last.
The largest word in both equations is $ab$. Solving for $ab$ decreases
this order, and 2 occurrences of $ab$ cannot overlap. The assertion
follows from the diamond lemma \cite{bergman}.
\end{proof}

We use the change of basis only in the polynomial algebra. The original
real coordinates will serve for the construction of self-adjoint points.

\begin{samepage}
\begin{thm}\label{thm:quadgerm}
Let $p$ be a smooth real scalar point of a free quadric. Assume that
$\operatorname{rank}Q_T\geq2$ or $P_T\neq0$. For every polynomial $g$ of
degree at most $d$ outside $I=(f)$ there are self-adjoint matrix solutions
of $f=0$ of size $d+1$, arbitrarily close to $p\,1_{d+1}$, at which $g$ does
not vanish. In particular $I=I_u=I_b=I_{\rm mat}$.
\end{thm}
\end{samepage}

\begin{proof}
Reduce $g$ by the rule of Lemma \ref{lem:quadnormal}. Its normal form $G$
is nonzero and has degree at most $d$. Let $G_m$ be its nonzero part of
lowest weight $m$, so $0\leq m\leq 2d$. It is a linear combination of
normal words for $f_0$ too. Since the quotient by $f_0$ is obtained simply
by eliminating $t$, we have a nonzero homogeneous free polynomial
\[
 L(y)=G_m(y,-h(y))
\]
of degree $m$. Here and below we return to the real basis of the tangent
space after the reduction.

We recall the elementary part of the minimal degree argument for matrix
identities \cite{al}. A nonzero homogeneous polynomial of degree $m$ can
be detected in size $[m/2]+1$. Indeed, take upper bidiagonal matrices
with independent commuting indeterminates in their allowed entries.
Starting at vertex $1$, follow a path of $m$ steps, alternating a loop
and a step to the next vertex, beginning with a loop. Label these steps
by a word with nonzero coefficient. The product of the selected entries
occurs in the entry from the first to the last vertex traversed. The
monomial determines the path and its labels, since one cannot return
to a vertex after leaving it. Thus its coefficient is nonzero. The
constant case is immediate. The same size works for self-adjoint
matrices, since a real basis of the Hermitian matrices is a complex
basis of all matrices and a polynomial vanishing on all real coefficients
vanishes identically.

We can therefore take a family $Y$ of self-adjoint matrices of size $d+1$ with
$L(Y)\neq0$, using a direct sum if necessary. At this size the derivative
of $f$ in the $t$ direction at the origin is the identity on Hermitian
matrices. By the real analytic implicit function theorem there is a
self-adjoint solution with
\[
 y=\varepsilon Y,\qquad t=-\varepsilon^2 h(Y)+O(\varepsilon^3).
\]
Indeed, the linear term in $t(\varepsilon)$ vanishes and comparison
of the terms of order 2 gives the displayed coefficient. On this
solution we obtain
\[
 g(y,t)=G(y,t)=\varepsilon^m L(Y)+O(\varepsilon^{m+1}),
\]
which is nonzero for all sufficiently small positive $\varepsilon$.
This proves the assertion about the germ. The inclusions
$I\subset I_u\subset I_b\subset I_{\rm mat}$ give the last assertion.
\end{proof}

The same calculation describes the powers of the ideal of a scalar
point. This gives another way of comparing matrix tests, in the spirit
of the triangular points in \cite{arf}. In the next statement the
upper triangular matrices are complex algebraic points. We drop the
condition that the original coordinates be self-adjoint.

\begin{samepage}
\begin{cor}\label{cor:quadjets}
Under the assumptions of Theorem \ref{thm:quadgerm}, let $A$ be the
polynomial algebra modulo $I$ and $J=\ker(\operatorname{ev}_p:A\to\mathbb C)$.
Then $\bigcap_{l\geq1}J^l=0$. Every nonzero class of degree at most $d$
is detected by upper triangular matrices of size at most $2d+1$ with
all diagonal points equal to $p$. These matrices can be chosen arbitrarily
close to the scalar point.
\end{cor}
\end{samepage}

\begin{proof}
In the translated coordinates $t=-h-k$ belongs to $J^2$. Thus the class
with normal form $G$ above belongs to $J^m$. To see that it lies outside
$J^{m+1}$, choose a word $y_{i_1}\ldots y_{i_m}$ of nonzero coefficient
in $L$ and set
\[
 Y_j=\sum_{l\,:\,i_l=j}e_{l,l+1}\in M_{m+1}(\mathbb C).
\]
Write $D$ for the algebra of strictly upper triangular matrices of this
size. For $y=\varepsilon Y$, solve $t=-h(y)-k(y,t)$ in $D$, starting
with $t=0$ and iterating. If successive values differ by an element of
$D^r$, the next difference belongs to $D^{r+1}$. Hence the iteration
terminates, with $t+h(y)\in D^3$. Since $D^{m+1}=0$, the
value of $G$ is exactly $\varepsilon^m L(Y)$, whose upper right entry
is nonzero for $\varepsilon\neq0$. The image of $J^{m+1}$ is zero.
For $m=0$ scalar evaluation suffices. Letting $\varepsilon$ tend to
zero gives the required approximation.
\end{proof}

In particular the integer $m$ in the proof is intrinsic. It is the
largest $l$ for which the class belongs to $J^l$. The graded algebra
$\bigoplus_{l\geq0}J^l/J^{l+1}$ is freely generated by the classes of
the tangent coordinates. Indeed these generate since $t\in J^2$, and
the upper triangular test just given detects every nonzero homogeneous
polynomial in the $y_j$ modulo the next power.

There is a field version of the triangular assertion, useful in connection with \cite{arf}. Let $f$ be an ordinary quadratic relation over a field $K$, at a scalar point over $K$ where its linear part after translation is $t$. Suppose that over some extension the tangent bilinear form $B$ has vectors $v,u$ with $v^t Bv=0$ and $v^t Bu\ne0$. Then the same triangular size bound $2d+1$ holds over $K$ itself. Indeed, the iteration for $t$ gives a formal series in the tangent letters over $K$, whose substitution is injective by the normal word argument over the extension. A nonzero class stays nonzero on extending scalars. Its first nonzero homogeneous part has degree at most $2d$ and has coefficients in $K$. The matrix units used in the proof, with $\varepsilon=1$, read off any one of these coefficients, even over a finite field.

The compactness thresholds of \cite{curves} concern the size of the
operators representing the coordinates. We can now compare these
thresholds with the recovery of the equation from matrices.

\begin{samepage}
\begin{cor}\label{cor:ellquad}
The local conclusion of Theorem \ref{thm:quadgerm} holds at every real
scalar point in each of the following cases.
\begin{enumerate}
\item The scalar equation is $x^tQx=1$ with $Q$ nonsingular, $N\geq3$,
and the real locus nonempty.
\item The scalar equation is $x_N=x'^tQ'x'$ with
$x'=(x_1,\ldots,x_{N-1})$ and $\operatorname{rank}Q'\geq2$.
\end{enumerate}
In both cases the antisymmetric part $P$ is arbitrary.
\end{cor}
\end{samepage}

\begin{proof}
In the first case $T$ is the $Q$-orthogonal complement of $p$ and
$p^tQp=1$. Hence $Q_T$ has rank $N-1$. In the second case projection
onto the first $N-1$ coordinates identifies $T$ with $\mathbb R^{N-1}$
and carries the restricted quadratic form to $Q'$ up to sign.
\end{proof}

This covers both types of hyperboloids in 3 variables, as well as
the elliptic and hyperbolic paraboloids. For the elliptic quadrics in
the normal form of \cite{curves} we have
\[
 \sum_{j=1}^n(w_j^*w_j-q_jw_jw_j^*)=1,\qquad
 w_j=\frac{x_{2j-1}+ix_{2j}}{\sqrt{1-q_j}},\qquad -1\leq q_j<1,
\]
with the additional term $x_N^2$ on the left in odd dimension.
For $N\geq3$ the scalar locus is the ordinary sphere and the result
applies for every choice of the parameters. With
$\kappa=\sum_j\max(q_j,0)$ this includes the archimedean case
$\kappa=0$, the compact case $0<\kappa<1$ and the noncompact case
$\kappa\geq1$. In the last case the norms over all matrix sizes are
unbounded, yet points arbitrarily close to any one scalar point suffice
to recover the ideal. This assertion concerns the polynomial algebra.
It gives no automatic conclusion about separation of a $C^*$-completion
by finite dimensional representations.

Let us work out the first example, in 3 real coordinates, with
$z=x+iy$ and $t=t^*$. Consider
\[
 z^*z-qzz^*+t^2=1,\qquad -1\leq q<1.
\]
At the north pole put $s=t-1$ and $h=z^*z-qzz^*$. The equation reads
$2s+h+s^2=0$. Here the 2 letters $z^*,z$ already give the required
complex tangent basis, and the reduction is
\[
 z^*z\ \longrightarrow\ qzz^*-2s-s^2.
\]
In each size the local solutions are explicitly
$t=(1-z^*z+qzz^*)^{1/2}$, taking the positive square root for $z$ small.
For example $z=\varepsilon e_{12}$ gives
\[
 t=\begin{pmatrix}\sqrt{1+q\varepsilon^2}&0\\
 0&\sqrt{1-\varepsilon^2}\end{pmatrix},\qquad
 [t,z]=\left(\frac{1+q}{2}\varepsilon^3+O(\varepsilon^5)\right)e_{12}.
\]
For $q>-1$ the commutator $[t,z]$ has order 3 at this point, although
its polynomial degree is 2. Also $[z,z^*]=\varepsilon^2(e_{11}-e_{22})$
for the entire range of $q$. On the equator $t=0$, by contrast, the
trace argument of \cite{curves} gives $[z,z^*]=0$ at every matrix
point for $q>-1$. Adding the third coordinate allows the matrix points
to recover the full equation, even in an arbitrarily small neighborhood
of the pole.

\section{Lifting a prescribed real variety}

Suppose that we start with an ordinary real polynomial $F$ and that we are allowed to choose the order of the letters in lifting it to a self-adjoint polynomial $f$. How often do the matrix points recover $(f)$? We can ask this question even when $F$ factors, and even when its real zero set has several connected components.

Fix a degree bound $m\geq2$. By a lift we mean a self-adjoint polynomial of degree at most $m$ having the prescribed commutative image. The lifts form a real affine space. We say that a property holds for a very general lift if the exceptions are contained in a countable union of proper real algebraic subsets of this space. In particular it holds almost everywhere for Lebesgue measure. We will also consider the smaller affine space of lifts with real coefficients.

\begin{samepage}
\begin{thm}\label{genericlift}
Let $F$ be any real polynomial of degree at most $m$ in $N\geq3$ variables, with a smooth real zero. For a very general lift $f$, at every smooth real zero $p$ of $F$, the self-adjoint solutions arbitrarily close to $p\,1_k$ in size
\[
 k=[md/2]+1
\]
test membership in $(f)$ for all polynomials of degree at most $d$. For $m\geq3$ this holds also for a very general lift with real coefficients.
\end{thm}
\end{samepage}

We give a joint proof of this assertion and a version for systems. For instance, for 2 equations in 5 variables and $m=2$, we have 3 tangent letters at a regular point. Commuting the first 2 with the third gives the required pair of relations. In general we use the following count.

\begin{samepage}
\begin{thm}\label{genericsystem}
Let $F_1,\ldots,F_r$ be real polynomials of degrees at most $m$ in $N$ variables with a common real zero where the differentials are independent. Assume that
\[
 N-r=a+b,\qquad a,b\geq1,\qquad r\leq ab^{m-1}.
\]
Then the conclusion of Theorem \ref{genericlift} holds for very general lifts $f_1,\ldots,f_r$, with $I=(f_1,\ldots,f_r)$ and $p$ any common real zero with independent differentials. The assertion for real coefficients holds under the same condition $m\geq3$.
\end{thm}
\end{samepage}

\begin{proof}[Proof of Theorems \ref{genericlift} and \ref{genericsystem}]
Fix first such a point $p$. Translate it to zero and take as the last $r$ coordinates the linear parts $t_1,\ldots,t_r$ of the equations. Write $y_1,\ldots,y_{N-r}$ for the other coordinates. Thus
\[
 f_j=t_j+g_j(y,t)
\]
where each word of $g_j$ has length at least $2$. Starting with zero and iterating $t_j=-g_j(y,t)$ gives a unique formal solution $t_j=\phi_j(y)$ with zero constant terms. Indeed, agreement through degree $l$ before a substitution gives agreement through degree $l+1$ afterwards. In particular each coefficient in these series is polynomial in the coefficients of the $g_j$.

Write $V_d$ for the span of all words of length at most $d$, and $W_l$ for the corresponding space in the $y$ letters alone. Consider the 2 maps
\[
 \bigoplus_{\substack{1\leq j\leq r\\ |u|+|v|\leq d-m}}\mathbb C
 \ \xrightarrow{\ R_d\ }\ V_d
 \ \xrightarrow{\ T_d\ }\ W_{md}.
\]
The column indexed by $j,u,v$ is $u f_j v$ and the second map substitutes $\phi$ for $t$ and discards terms of degree greater than $md$. We have
\[
 \mathrm{im}\,R_d\subset I\cap V_d\subset\ker T_d .
\]
Equality at both places follows as soon as the sum of the 2 ranks is $\dim V_d$. This is an open condition in the real Zariski topology, since both matrices have polynomial entries and the rank sum cannot exceed $\dim V_d$.

We verify the rank condition first on a system with scalar equations $t_j=0$. Split the $y$ letters into 2 alphabets of sizes $a,b$. Choose $r$ distinct words $w_j$ of length $m$ with first letter in the first alphabet and all remaining letters in the second. Put
\[
 h_j=i(w_j-w_j^*),\qquad f_j^0=t_j+h_j(y).
\]
For real coefficients and $m\geq3$ exchange the first 2 letters of $w_j$ to obtain $w'_j$ and use instead
\[
 h_j=w_j+w_j^*-w'_j-(w'_j)^* .
\]
All these $h_j$ have zero commutative image. With the first alphabet ordered above the second, the leading words in degree lexicographic order are $w_j$. No proper suffix of one can be a prefix of another or of itself. Reduction by these words therefore gives a basis of normal words by the diamond lemma \cite{bergman}.

In the model we have $\phi_j=-h_j$, so substitution on $V_d$ has degree at most $md$ and loses nothing by truncation. Its kernel is exactly the part of the ideal in $V_d$, by elimination of the $t_j$. Moreover, reducing any element of this kernel to zero only uses multiples $u f_j^0 v$ with $|u|+|v|\leq d-m$, since reduction never increases length. Thus the rank condition holds.

We must now keep the original scalar equations fixed. Start with any lifts $f_j$ and consider the lifts $f_j+\lambda h_j$. For $\varepsilon>0$ put $\lambda=\varepsilon^{1-m}$. Scaling the coordinates and dividing the equations by $\varepsilon$ gives
\[
 \varepsilon^{-1}f_j(\varepsilon y,\varepsilon t)+h_j(y)
 \ \longrightarrow\ t_j+h_j(y).
\]
The 2 ranks are invariant under this scaling. Indeed the word spaces are rescaled by degree, and the formal solution for a rescaled system is $\varepsilon^{-1}\phi(\varepsilon y)$ in terms of its solution before rescaling. The rank condition consequently holds for large positive $\lambda$. Its failure on the line is confined to finitely many values for each $d$. This proves that the open condition is nonempty in the prescribed affine space, including in the real case with the indicated choice of $h_j$.

Take a polynomial $P\in V_d$ outside $I$. At a lift satisfying the rank condition, $P(y,\phi(y))$ has a first nonzero homogeneous part of degree $l\leq md$. The matrix identity argument of Theorem \ref{thm:quadgerm} gives self-adjoint matrices $Y_i$ in size $[md/2]+1$ detecting this part. At that size the derivatives in the $t_j$ directions give the identity on the product of $r$ spaces of Hermitian matrices. The analytic solutions for $y_i=\varepsilon Y_i$ given by the implicit function theorem have precisely the Taylor coefficients obtained by formal substitution, by uniqueness degree by degree. Thus $P$ has a nonzero coefficient at order $l$ along these solutions.

Finally, choose one point in each connected component of the regular real locus. There are finitely many by semialgebraic finiteness, see Bochnak, Coste and Roy \cite{bcr}. Impose the open conditions above at the chosen points for every $d$. To pass to any other point of the same component, join the 2 by a path of regular scalar points. In the indicated matrix size, the scalar matrices along this path all belong to the regular locus of the matrix equations, since the differential there is the scalar Jacobian acting on each matrix entry. A polynomial vanishing on a neighborhood of one end inside this real analytic manifold vanishes near the other end by analytic continuation. This proves Theorem \ref{genericsystem}, and taking $r=a=1$ proves Theorem \ref{genericlift}.
\end{proof}

The proof gives a practical one-parameter version. At one chosen regular point the polynomials $h_j$ can be any self-adjoint homogeneous polynomials of degree $m$ in the tangent letters, with zero commutative image and distinct leading words without overlaps. For fixed initial lifts, all but countably many real $\lambda$ work on the whole component of the point. In fact all exceptional values are algebraic over the field generated over $\mathbb Q$ by the real and imaginary parts of the coefficients in the chosen coordinates, by the minor test above. At the chosen point itself we also have triangular tests of size at most $md+1$, with constant diagonal equal to that point. Indeed a first nonzero word of length $l\leq md$ can be read by the successive matrix units in size $l+1$ as in Corollary \ref{cor:quadjets}, with the formal series terminating on strictly upper triangular matrices.

The adjective very general leaves an arithmetic question. Countably many proper algebraic subsets could cover every rational point. In the present problem we can enforce the conditions for all degrees at once by reducing modulo a prime. We call a lift rational if the real and imaginary parts of all its coefficients are rational.

\begin{samepage}
\begin{thm}\label{rational}
In Theorem \ref{genericsystem} suppose the $F_j$ have rational coefficients. Rational lifts satisfying all the local matrix tests are dense in the ordinary Euclidean topology of the space of lifts. For $m\geq3$ the same assertion holds with rational real coefficients in the space of real-coefficient lifts.
\end{thm}
\end{samepage}

\begin{proof}
We first record a feature of the rank argument. Suppose the coefficients in the coordinates $y,t$ lie in a number field, and can be reduced at a prime above a rational prime $l$. Suppose that after reduction the system is
\[
 t_j+h_j(y)=0
\]
with homogeneous $h_j$ of degree $m$ having distinct leading words without overlaps. We need no involution over the residue field. Both matrices $R_d,T_d$ reduce to the corresponding matrices there, since the recursion for formal substitution uses only additions and multiplications. Over that field the model proof by elimination and reduction gives rank sum $\dim V_d$ for every $d$. Neither rank can decrease on returning to characteristic zero, by lifting nonzero minors. The upper bound on the sum forces equality for every $d$. This argument works also after any invertible scaling preserving the 2 ranks.

The regular real locus has finitely many connected components and we can take one real algebraic point in each, by semialgebraic finiteness and the transfer principle for real closed fields \cite{bcr}. For the latter assertion take a small rational box around a point in the component on which a fixed Jacobian minor is nonzero and which meets no other component. The existence of a zero there transfers to the field of real algebraic numbers. Choose the complementary coordinates $y$ among the translated original letters. All coordinate changes and their inverses are defined over a number field $K$, which we enlarge to include $i$.

Use rational affine parameters on the space of lifts, writing the real and imaginary parts separately. Such parameters exist by linear elimination, starting for example with symmetrized lifts of the monomials. At each chosen point $p$ take a separate prime $l$ and an embedding $K\to\mathbb Q_l$, avoiding the finitely many primes at which any of our fixed coefficients, changes of basis or inverses have denominators. We can also exclude $2$.

For clarity, infinitely many primes permit such an embedding. Take an integral primitive element with minimal polynomial $P$. Infinitely many primes divide the nonzero integer values of $P$. Indeed, given a finite list with product $B$, take $P(c)\ne0$. Then $P(c+BP(c)n)/P(c)$ is integral, is $1$ modulo every listed prime, and has arbitrarily large modulus. Excluding the discriminant gives a simple root modulo a new prime. This root lifts to $\mathbb Z_l$ by correcting one digit at a time using the nonzero derivative, giving the embedding.

At $p$, start with fixed rational lifts $g_j$, and take the model directions $h_j$ of the preceding proof in the translated tangent coordinates there. The lifts
\[
 g_j+l^{1-m} h_j
\]
have affine parameters in $K$, since the directions have zero commutative image and use real algebraic coordinates. After scaling $(y,t)$ by $l$ and dividing by $l$, their reduction is exactly $t_j+h_j$. The same is true throughout an $l$-adic neighborhood of these parameters, since only finitely many coefficients of the scaled equations must be fixed modulo $l$. Every rational choice in this neighborhood therefore works for every degree at $p$.

Finally rational parameters can approximate these finitely many local choices and any prescribed real parameters simultaneously. Indeed, clear fixed denominators at the selected primes, then use an additional arbitrarily large denominator coprime to all of them. The numerator in each coordinate is prescribed in a residue class by the Chinese remainder theorem, and the resulting real mesh tends to zero. This proves density. Analytic continuation as before gives the tests at all regular real points.
\end{proof}

\section{Algebra and compactness of lifts}

The matrix tests have consequences both at a scalar point and for the global algebra. Write $A_d$ for the image of the words of length at most $d$ in $A=\mathcal P/I$, with $A_{-1}=0$. At a regular scalar point $p$ let $J_p$ be the ideal of elements vanishing there.

\begin{samepage}
\begin{cor}\label{liftalgebra}
Under the hypotheses of Theorem \ref{genericsystem}, for very general lifts we have
\[
 \sum_{d\geq0}\dim(A_d/A_{d-1})\,z^d=\frac{1}{1-Nz+rz^m}.
\]
At every regular real point $p$ the map into the formal series algebra in the $N-r$ tangent letters is injective, and $\bigcap_{j\geq1}J_p^j=0$. The algebra $A$ is a domain with center $\mathbb C$ and satisfies no polynomial identity.
\end{cor}
\end{samepage}

\begin{proof}
In the rank calculation we can impose also that each of the 2 ranks be at least its value at the model. The same scaling proves nonemptiness of these open conditions, and the rank sum then forces equality of the individual ranks. Hence $\dim A_d$ equals the number of normal words of length at most $d$ in the model. If $c_d$ counts the normal words of length exactly $d$, then $c_0=1$ and
\[
 c_d=Nc_{d-1}-rc_{d-m}\qquad(d\geq1),
\]
with $c_j=0$ for $j<0$. Indeed the forbidden extensions of normal words by one letter are precisely the normal prefixes followed by one forbidden word, since there are no overlaps. This gives the series.

At any regular real point, a polynomial killed by formal substitution has zero Taylor series on the implicit solutions in every matrix size. It therefore vanishes locally on the matrix points and belongs to $I$ by Theorem \ref{genericsystem}. The map is injective and sends $J_p^j$ into the series of order at least $j$. Products of nonzero series have nonzero lowest homogeneous part, proving the domain assertion. Since the image contains all tangent letters, any central series commutes with 2 distinct letters. In each degree a polynomial commuting with a letter is a polynomial in that letter alone, by comparison of words. Thus the series is constant. Finally 2 free letters $u,v$ generate an algebra containing arbitrarily many free generators $u^jv$, $j\geq1$, ruling out polynomial identities.
\end{proof}

For a related separation result using powers of the augmentation ideal in the universal cosovereign Hopf algebras of Kac type, see Bichon \cite{bichon}. Here we have a filtration at each regular scalar point.

Let us see what happens for a union of concentric spheres. In the classical picture a polynomial can vanish on the innermost sphere while being nowhere zero on all the others. Here we can treat every nonzero value of a deformation parameter, by another change of scale.

\begin{samepage}
\begin{prop}\label{twospheres}
For $N\geq3$ put $S=\sum_j x_j^2$, $x=x_1$, $y=x_2$. Let $P$ be a monic real polynomial of degree $k\geq2$ with at least one simple positive root. Set $m=2k$ and
\[
 f=P(S)+\lambda[x,[x^{m-2},y]],\qquad \lambda\in\mathbb R-\{0\}.
\]
This free hypersurface is compact. At any scalar point with $S$ a simple positive root, self-adjoint matrix solutions arbitrarily near that point in size $kd+1$ test membership in $(f)$ through degree $d$. The polynomial algebra is a domain with center $\mathbb C$.
\end{prop}
\end{samepage}

\begin{proof}
Fix a simple positive root $r^2$, with $r>0$, and work at $r e_N$. Write $a=x+iy$, $b=x-iy$ and $t=2rP'(r^2)(x_N-r)$, so that $t$ is the linear part of the equation. For the rank test we may scale the complex letters independently. Indeed they enter only the linear algebra of the 2 maps. Make the substitution
\[
 a\to\varepsilon^{-1}a,\qquad b\to\varepsilon^m b,\qquad
 t\to\varepsilon t,\qquad x_j\to\varepsilon x_j\quad(3\leq j<N).
\]
Since $x^2+y^2=(ab+ba)/2$, this part of $S$ acquires the factor $\varepsilon^{m-1}$. On dividing by $\varepsilon$, the term $P(S)$ therefore tends coefficientwise to $t$. On the other hand $y=i(b-x)$, so that
\[
 [x,[x^{m-2},y]]=i[x,[x^{m-2},b]] .
\]
Each word has at least one $b$. Those with precisely one $b$ acquire the factor $\varepsilon$, and those with more disappear after division by $\varepsilon$ and passage to the limit. The limit of the scaled equation is
\[
 t+\frac{i\lambda}{2^{m-1}}[a,[a^{m-2},b]]=0 .
\]
The leading word $a^{m-1}b$ has no overlap. Thus the model gives full rank sum for every $d$. For each $d$ the sum stays full for small nonzero $\varepsilon$, and both ranks are invariant under these invertible changes. Returning to the original real coordinates gives the Hermitian matrix tests at the pole. Analytic continuation gives them on its whole sphere. The formal series argument proves the algebra assertions.

For compactness choose $C>0$ with $P(s)\geq s-C$ for $s\geq0$. At a bounded solution take approximate eigenvectors of $x$ at a spectral value of modulus $\|x\|$. The expectation of the outer commutator tends to zero, so $\|x\|^2\leq C$. Taking norms gives
\[
 \|S\|\leq C+\|P(S)\|\leq C+4|\lambda|C^{(m-1)/2}\sqrt{\|S\|}.
\]
This bounds $\|S\|$ independently of the solution.
\end{proof}

For example, take $P(s)=(s-1)(s-4)$ and $\lambda=1$. Both spheres give exactly the same vanishing ideal of their matrix germs. For $\lambda=0$ the 2 factors in the equation are nonzero zero divisors, as one sees by evaluation on the 2 spheres. On a sufficiently small matrix neighborhood of either sphere the other factor is invertible, so the local ideals really do differ in that case.

Let us turn to sums of squares. A noncommutative Positivstellensatz of Helton and McCullough \cite{hm} gives certificates of strict positivity under an algebraic boundedness hypothesis. Here the bound itself is part of the construction. We can keep the classical polynomial exactly as given, even when it has several factors. We can also prescribe finitely many inequalities valid on the compact region bounded by the hypersurface, while keeping any fixed number of terms in the expansion of a chosen lift at every scalar point.

\begin{samepage}
\begin{thm}\label{realize}
Suppose $N\geq3$ and $F\in\mathbb R[x_1,\ldots,x_N]$ has a nonempty compact zero set $K_0$, with $dF\ne0$ everywhere on $K_0$. Choose its sign positive at infinity and put $K=\{F\leq0\}$. Fix $R_0>\max_{K_0}S$ with $S=\sum_j x_j^2$, and finitely many Hermitian free polynomials $A_j$ whose scalar images are strictly positive on $K$. Given any self-adjoint real lift $G_*$ of $F$ and integers $h,s\geq1$, there are $2$ self-adjoint real lifts of $F$ in the original coordinates of a common degree $m$, with the following properties.
\begin{enumerate}
\item They differ by one homogeneous polynomial of degree $l$ with $h<l<m-h$. They define identical polynomial maps on all matrices of sizes at most $s$. At every scalar point $p\in\mathbb R^N$ both agree with $G_*$ through degree $h$ in the noncommuting increments about $p$.
\item All bounded solutions satisfy $S\leq R_0$ and $A_j\geq\delta$ for some common $\delta>0$. For the first lift these inequalities hold by sums of squares modulo the equation. The second admits a faithful representation with an unbounded coordinate on an invariant dense domain.
\item For either lift $f$, the matrix solutions of size $[md/2]+1$ arbitrarily close to any one point of $K_0$ test membership in $(f)$ through degree $d$.
\item Both polynomial algebras are domains with center $\mathbb C$. Every central element of either universal $C^*$-algebra is constant on $K_0$, even when $K_0$ is disconnected.
\end{enumerate}
If $G_*$ has rational coefficients and the $A_j$ have rational real and imaginary parts of their coefficients, both lifts can be chosen with rational coefficients.
\end{thm}
\end{samepage}

\begin{proof}
The exterior of a large ball is connected, so the sign can be chosen as stated. If the original sign was negative, we change the signs of $F,G_*$ together and reverse the signs of the 2 answers at the end. Then $K$ is compact and $\max_K S=\max_{K_0}S$, since $S$ has no local maximum in the interior. Choose a rational $R$ strictly between this maximum and $R_0$ and add $A_0=R-S$ to the list. Write $a_j$ for the scalar image of $A_j$. Choose a rational $\delta>0$ such that $a_j>3\delta$ on $K$ for every $j$.

Choose small rational $c_j>0$ with $a_j-2\delta+c_j^2F>0$ on $K$. By Schm\"udgen's Positivstellensatz \cite{moment} for the single inequality $-F\geq0$, we have
\[
 a_j-2\delta+\sum_{i\geq0}u_{ji}^2 F=\sum_k p_{jk}^2,\qquad u_{j0}=c_j
\]
where all sums are finite and the $p_{jk},u_{ji}$ are real polynomials. For rational data we can take all the coefficients rational by Powers \cite{powers}.

Choose one representative of each component of $K_0$. There are finitely many since $K_0$ is a compact manifold. Choose independent real linear coordinates $x,y,u$ so that $x$ separates the representatives and each of the triples $x,y,dF_p$ and $y,u,dF_p$ is independent at every representative $p$. Indeed choose $y$ first, then $x$, then $u$, avoiding only finitely many proper linear subspaces at each step. Complete these coordinates to a real basis.

We need 2 Lie polynomials, one of which vanishes on matrices of the prescribed sizes. Choose an even $r>s^2$ and even integers
\[
 2b>e_1>\ldots>e_r>h.
\]
Writing $\mathrm{ad}_u v=[u,v]$, put
\[
 Q=(\mathrm{ad}_x)^{2b}y,\qquad B_i=(\mathrm{ad}_x)^{e_i}y,\qquad
 Y=\sum_{\sigma\in S_r}\mathrm{sgn}(\sigma)
 \,\mathrm{ad}_{B_{\sigma(1)}}\ldots\mathrm{ad}_{B_{\sigma(r)}}y .
\]
Both $Q,Y$ are self-adjoint and unchanged by translations by scalars. Thus at every scalar point their expansions start in degrees greater than $h$. The expression for $Y$ is alternating and multilinear in the $r$ entries $B_i$, so it vanishes in every matrix size at most $s$. In the free algebra, ordering $x$ above $y$, the leading words of $Q,Y$ are respectively
\[
 x^{2b}y,\qquad x^{e_1}y\ldots x^{e_r}yy .
\]
Indeed for $Y$ the largest word requires putting all the $B_i$ on the left of the final $y$, in decreasing order of the lengths of their initial runs of $x$. This occurs exactly once.

We first adjust $G_*$ at pairs of distinct representatives $p,p'$. At the diagonal matrices $\mathrm{diag}(p_j,p'_j)$, the upper right entry of the differential of a polynomial is a complex linear form in the upper right entries of the variations, by the product rule. For $Q$ the coefficient of the variation in $y$, keeping $x$ fixed, is $(x(p)-x(p'))^{2b}$. Thus for
\[
 G=G_*+\gamma Q
\]
we can arrange that all these forms are nonzero, by avoiding finitely many values of $\gamma$.

Lift $p_{jk},u_{ji}$ by any real ordering, keeping $u_{j0}=c_j$ and the same letters for the lifts. Write $|v|^2=v^*v$. Consider
\[
 T_j(A)=\sum_{i\geq0}u_{ji}^* A u_{ji},\qquad
 D_j=A_j-2\delta+T_j(G)-\sum_k |p_{jk}|^2 .
\]
Each $D_j$ is self-adjoint with zero commutative image. Let $\overline D_j$ denote coefficientwise conjugation in the original letters. For a large integer $L$ put
\[
 G_0=G+L\sum_j (D_j^{2b}+\overline D_j^{2b}).
\]
Thus $G_0$ is a real lift of $F$. For each $j$ the summand $u_{j0}=c_j$ allows us to absorb the discrepancy $D_j$. Indeed in $A_j-\delta+T_j(G_0)$ the only terms requiring attention are
\[
 \delta+D_j+c_j^2 L D_j^{2b}.
\]
The real polynomial $\delta+t+c_j^2 L t^{2b}$ is $\geq0$ on the line for large $L$, as is seen by requiring $c_j^2L\delta^{2b-1}\geq1$ and considering $|t|\leq\delta$ and $|t|>\delta$ separately. It is therefore a sum of squares of real polynomials. Substituting $D_j$ gives a sum of Hermitian squares. All the remaining terms are already such squares. Hence $A_j-\delta+T_j(G_0)$ is a sum of squares for every $j$. This remains true if we add any sum of Hermitian squares to $G_0$, since each $T_j$ preserves such sums. Also $G_0-G$ has order at least $2b$ at every scalar point and has zero differential on diagonal scalar pairs, because $D_j,\overline D_j$ vanish there.

We next arrange that both $Q$ and $Y$ will be uniformly bounded on the bounded solutions of the second equation. Let $\mathcal W$ consist of the words of length at most $\deg G$, including $1$, in the original letters. Put
\[
 E=\sum_{w\in\mathcal W}|w|^2,\qquad
 B=G_0+QEQ+YEY+\sum_j T_j(Q^2+Y^2).
\]
We use 2 different degrees to study the same equation. The ordinary degree will control the local ideal test, and a larger weight on $x$ will control representations on invariant domains. Take $n\geq2$ even with $2bn>\deg B$ and put
\[
 H_2=(\mathrm{ad}_Q)^n Y,\qquad l=n\deg Q+\deg Y.
\]
This $H_2$ is self-adjoint. With $x$ above $y$ its leading word is
\[
 (x^{2b}y)^n x^{e_1}y\ldots x^{e_r}yy ,
\]
since $2b>e_1$. It has no overlap, since the only occurrence of $yy$ is at the end.

Next put $a=y+iu$, $a'=y-iu$ and take any $k\geq3$ with $m=2k>l+h$. Set
\[
 P=(\mathrm{ad}_a)^{k-1}a',\qquad H_1=PP^*+P^*P.
\]
Conjugation of the coefficients sends $P$ to $(-1)^{k-1}P^*$, so $H_1$ has real coefficients. Ordering $a$ above $a'$, its leading word is $a^{k-1}a'a(a')^{k-1}$. No proper suffix is a prefix, since a short prefix consists only of $a$'s and the initial run of $k-1$ letters $a$ occurs only once.

Take the equations
\[
 f_1=B+\lambda H_1,\qquad f_2=f_1+\mu H_2,\qquad \lambda>0,\quad 0<\mu\leq1 .
\]
Since $T_j(f_1)\in(f_1)$, the sum of squares identities for $A_j-\delta+T_j(f_1)$ give the desired certificates for the first lift. As $Y$ vanishes in sizes at most $s$, the 2 maps agree there. All additions to $G_*$ have order greater than $h$ at scalar points. All additions to $G$ have zero differential on diagonal scalar pairs, since each summand contains at least 2 factors vanishing there.

There is a constant $C\geq1$ with $G\geq-CE$ at all bounded points, by applying Cauchy-Schwarz to each word of $G$. At a bounded solution of $f_2=0$ take unit approximate eigenvectors $\xi$ for $Q$ at a spectral value of modulus $\|Q\|$. The expectation of the outer commutator of $H_2$ tends to zero. Since $E$ is bounded at this particular solution, we have
\[
 0\geq(\|Q\|^2-C)\langle E\xi,\xi\rangle+o(1).
\]
As $E\geq1$ this gives $\|Q\|^2\leq C$. Now $\|H_2\|\leq(2\sqrt C)^n\|Y\|$. Using unit approximate eigenvectors for $Y$ in the same way gives
\[
 \|Y\|^2\leq C+(2\sqrt C)^n\|Y\|.
\]
Thus $\|Q\|,\|Y\|$ are bounded by some $M\geq1$ independent of both the solution and the parameters $\lambda,\mu$.

We can now estimate the Lie polynomial as a quadratic form. Each term $Q^{n-l}YQ^l$ with $0<l<n$ has $Q$ at both ends. The 2 remaining terms have $Q$ at one end and $Y$ at the other. Bounding the $n-1$ middle factors and summing the binomial coefficients gives
\[
 |\langle H_2\eta,\eta\rangle|
 \leq 2^n M^{n-1}\big(\|Q\eta\|^2+\|Y\eta\|^2\big).
\]
Choose $\mu$ small enough that $\mu 2^n M^{n-1}\leq c_j^2$ for every $j$. Applying the estimate to $\eta=u_{ji}\xi$ and summing over $i$ gives
\[
 \mu T_j(H_2)\geq-c_j^2 T_j(Q^2+Y^2).
\]
Since $T_j$ includes the summand $c_j^2$ times the identity map, we have $T_j(f_1-G_0)\geq c_j^2 T_j(Q^2+Y^2)$. Thus on bounded solutions
\[
 A_j-\delta=A_j-\delta+T_j(f_2)\geq A_j-\delta+T_j(G_0)\geq0 .
\]
This gives the prescribed inequalities, including compactness. Here we have used the spectral values of bounded operators.

To see what happens on invariant domains, give $x$ weight $m+1$ and the remaining basis letters weight $1$. The term $H_1$ has weight $m$, while $B$ has weight at most $(m+1)\deg B$. Every word of $H_2$ contains $2bn+\sum_i e_i$ letters $x$, and hence its weight is strictly larger than both bounds. Order words by weight and then lexicographically with $x$ first. Since the leading word of $H_2$ has no overlaps, the normal words for $f_2$ and $H_2$ are the same, and the associated graded algebra for this filtration is precisely $\mathcal P/(H_2)$. This is the enveloping algebra of the free complex Lie algebra on the letters modulo the Lie ideal generated by $H_2$. The involution preserves the Lie space since $[u,v]^*=[v^*,u^*]$. Choose a complex basis fixed by this conjugate linear involution. Filtering now by the number of Lie factors, the Poincar\'e-Birkhoff-Witt theorem \cite{dix} gives the commutative polynomial algebra on that self-adjoint basis. A sum of Hermitian squares in the enveloping algebra cannot vanish with a nonzero summand. Indeed at the highest occurring degree it would give a vanishing sum of squares in the polynomial algebra, where evaluation on real scalars suffices. This proves the hypothesis of Lemma \ref{filtered} for the weighted filtration. Since all the words $x^j$ survive in weight $(m+1)j$, we can make $\|x^j\|/\|x^{j-1}\|$ tend to infinity in the inner product of that lemma. Left multiplication gives the desired faithful unbounded representation.

For the matrix tests we return to ordinary degree. Both equations now have the same highest term $\lambda H_1$, homogeneous in $y,u$ and invariant under translations by scalars. At each representative we may use the translated $y,u$ among the tangent letters and their complex combinations $a,a'$ for the reduction of words. Fix $\mu$ in the allowed range. Apply the one-parameter argument following Theorem \ref{genericsystem} to the 2 starting polynomials $B$ and $B+\mu H_2$. It gives (3) simultaneously for all but countably many $\lambda>0$. The formal series argument of Corollary \ref{liftalgebra} gives the assertions about the polynomial algebras. In particular for ordinary degree both associated graded algebras are $\mathcal P/(H_1)$ by the same normal word argument.

For rational data choose real algebraic representatives as in Theorem \ref{rational}. We can take $x,y,u,\gamma,\mu$ rational and use rational lifts throughout the construction. Set $\lambda=p_0^{1-m}$ for a sufficiently large prime $p_0$. Use a number field containing the representatives, the changes to tangent and normal coordinates and $i$, avoiding the finitely many primes dividing denominators or nonzero leading coefficients. At each representative translate to zero, take the linear part $t$ as normal coordinate and scale all letters by $p_0$. On dividing by $p_0$ both equations reduce to $t+H_1$ at a prime above $p_0$, since $H_1$ is unchanged by translation. The rank argument of Theorem \ref{rational} applies at every representative simultaneously.

Finally consider the center after completion. For either equation the upper right form is nonzero at distinct representatives by our choice of $G$, since all the later corrections have zero differential there. For any distinct $p,p'$ in $K_0$ at which this form is nonzero, the differential at the diagonal solution of size $2$ is onto the Hermitian matrices. Indeed its diagonal entries are given by the 2 nonzero scalar differentials. The kernel of the upper right form contains $p-p'$ by unitary conjugation. Since its complex dimension is $N-1\geq2$, it contains a vector $v$ independent of $p-p'$. Use $v$ as upper right entries, their conjugates as lower left entries and zero diagonal. The implicit function theorem gives a curve of solutions with this derivative. Some commutator along the curve has nonzero derivative, given in the upper right corner by a nonzero minor of the 2 vectors. Thus irreducible solutions approach the diagonal one.

A central element is scalar on these irreducible solutions. Its evaluation is continuous by uniform approximation by polynomials, so it has equal values at $p,p'$. This works for all pairs of distinct representatives. It also works locally around every scalar point, since for $p'=p$ the form is just the complexified scalar differential. The restriction is therefore locally constant and takes the same value on all components.
\end{proof}

In particular, given any $\varepsilon>0$ we can impose $\|[x_i,x_j]\|\leq\varepsilon$ for all pairs at every bounded solution, by taking the polynomials $\varepsilon^2-[x_i,x_j]^*[x_i,x_j]$. Their scalar images are the constant $\varepsilon^2$. The polynomial algebra still contains 2 free letters, and one of the 2 realizations still admits a faithful unbounded representation.

We can even fix the first equation and let the second one tend to it. Choose $\lambda$ giving the required ranks at $\mu=0$ in every degree at all the representatives. Each controlling minor stays nonzero outside a finite set of $\mu$, so the local test holds outside a countable set. For rational data the reduction above works simultaneously for every sufficiently small rational $\mu$ with denominator prime to $p_0$. Thus an arbitrarily small change in a single intermediate degree can destroy the archimedean property.

A special case gives a simple example where we can recognize the common matrix points exactly.

\begin{samepage}
\begin{cor}\label{spherepi}
Fix $N\geq3$ and $s\geq1$. There is a compact real lift $f$ of $S-1$ equal as a polynomial map to $S-1$ on all matrices of size at most $s$. All its bounded solutions satisfy $S\leq1$. It has the local ideal test at every scalar point and admits a faithful unbounded representation.
\end{cor}
\end{samepage}

\begin{proof}
Use the alternating Lie polynomial $Y$ from the proof of Theorem \ref{realize}, taking $x=x_1$, $y=x_2$. Put $Q=(\mathrm{ad}_x)^2 Y$. With $n$ even and sufficiently large take
\[
 f=S-1+Q^2+Y^2+\mu(\mathrm{ad}_Q)^n Y .
\]
Both $Q$ and $Y$ vanish in the required sizes. If $w$ is the leading word of $Y$, that of $Q$ is $x^2w$. The highest part of $f$ has leading word $(x^2w)^n w$. A proper suffix equal to a prefix would have to begin at a later copy of $x^2w$, since only these copies have a long enough initial run of $x$'s. The final $w$ would then be a prefix of $x^2w$, which is impossible. The local argument at $e_N$ and the enveloping algebra proof apply as above.

For $0<\mu\leq1$ the extremal vector argument for $Q$ gives $\|Q\|\leq1$. We then have $\|Y\|^2\leq1+2^n\|Y\|$, and the same quadratic form bound as above gives $Q^2+Y^2+\mu(\mathrm{ad}_Q)^nY\geq0$ for all sufficiently small $\mu$. This gives $S\leq1$. We can choose $\mu$ in this interval avoiding the exceptional values of the rank tests.
\end{proof}

The argument about the center in Theorem \ref{realize} applies directly to the concentric spheres in Proposition \ref{twospheres} when all the positive roots are simple and $P(0)\ne0$. The last condition excludes the origin, which would be a singular scalar point. Indeed take representatives $r e_1,r'e_1$ with $r,r'>0$. The coefficient of the variation in $y$ in the upper right entry is
\[
 \lambda(r-r')\big(r^{m-2}-(r')^{m-2}\big),
\]
since the derivative of $S$ in that direction is zero there. This is nonzero for different radii. Thus elements of the center of the universal $C^*$-algebra also have constant restriction to the union of the spheres. The argument says nothing about a central element vanishing on the whole scalar locus.

There is also a way of seeing the entire polynomial algebra in a single bounded point near any prescribed regular scalar point.

\begin{samepage}
\begin{prop}\label{freepoint}
Consider a system of self-adjoint polynomial equations with a regular real point. Suppose that formal substitution there in $l\geq2$ tangent letters is injective on the polynomial algebra. Arbitrarily close to that point there are bounded solutions faithful on the polynomial algebra and generating the free group factor $L(F_l)$ as a von Neumann algebra.
\end{prop}
\end{samepage}

\begin{proof}
Take $l$ free standard semicircular variables $s_j$ generating $L(F_l)$, see \cite{vdn}. They satisfy no polynomial relation in the letters, as is seen by applying a polynomial to the vacuum in full Fock space and taking its highest tensor component. After translation put $y_j=\varepsilon s_j$ in the implicit equations. The real analytic implicit function theorem in the self-adjoint part of the factor gives the normal coordinates for all small real $\varepsilon$, with the prescribed formal expansion.

In a finite dimensional filtered piece of the polynomial algebra take a basis adapted to the decreasing filtration by order of the substituted series. This filtration ends at zero by injectivity. The first homogeneous parts of the basis elements are therefore linearly independent, and so are their evaluations on the $s_j$. Divide each evaluated basis element by $\varepsilon$ raised to its order. The resulting vectors extend analytically to zero and their Gram determinant for the trace inner product is nonzero there. Its zeros on the common interval of definition form a countable set. Avoiding these sets for every degree and taking $\varepsilon\ne0$ proves faithfulness. The tangent coordinates recover the $s_j$, giving the generation assertion.
\end{proof}

\section{Matrix ideals of free quadrics}

We want to remove the hypotheses on the scalar point in Theorem \ref{thm:quadgerm}. We first consider a relation whose scalar equation is identically zero. Write $B$ for a real antisymmetric form and put $f=i\sum B_{ij}x_i x_j$. Then the scalar points fill the whole space and there is no smooth point of the equation in the sense used above.

\begin{samepage}
\begin{prop}\label{skew}
For a sum of commutators $f$ as above we have $I_{\rm mat}=(f)$. Every polynomial of degree at most $d$ outside this ideal can be detected by real symmetric matrices of size at most $d+1$.
\end{prop}
\end{samepage}

\begin{proof}
The zero form gives the free algebra, for which a path labeled by any word of top degree suffices. Otherwise make a real linear change so that the first 2 coordinates $x,y$ give a standard symplectic pair orthogonal to the others for $B$. The words avoiding $xy$ form a basis, since $xy$ can be taken as leading word and has no overlap with itself.

Take the top part $G$ of a nonzero reduced polynomial and write $m=\deg G$. We can assume $m>0$. Put real vectors $v_1,\ldots,v_m$ on the edges of the path $0,\ldots,m$. For the $j$-th matrix take the symmetric tridiagonal matrix with zero diagonal and entries $(v_l)_j$ on edge $l$. The diagonal entries of $f$ vanish by antisymmetry, and the distance 2 entries vanish precisely when
\[
 B(v_l,v_{l+1})=0\qquad (1\leq l<m).
\]
The $(0,m)$ entry of our polynomial is the multilinear polynomial $G(v_1,\ldots,v_m)$ obtained by using the coordinates of $v_l$ in position $l$.

Write $X_l,Y_l$ for the first 2 coordinates of $v_l$. Give them respective weights $2(m-l+1),2l$, and give all remaining coordinates weight zero. In each bilinear equation the unique term of highest weight is $X_lY_{l+1}$. These pairs of coordinates are disjoint. Replace each coordinate of weight $w$ by $\varepsilon^{-w}$ times that coordinate and multiply each equation by $\varepsilon$ to the power of its highest weight. Do the same for $G$.

At $\varepsilon=0$ we have $X_lY_{l+1}=0$ and the top weight part of $G$. Choose a monomial of this part and give its coordinates value $1$, with the others $0$. This detects the monomial alone and solves all the equations since the word avoids $xy$. In any pair of zeros change one zero slightly, keeping the other zero. The value stays nonzero and the equations now have independent differentials. The implicit function theorem supplies real solutions for small $\varepsilon>0$. Undoing the scaling proves the assertion.
\end{proof}

The other case we need is the ordinary indefinite cone of rank $3$. At its smooth points the restriction of the symmetric form to the tangent space has rank $1$. A diagonal matrix and a tridiagonal matrix will play different roles in the proof.

\begin{samepage}
\begin{prop}\label{cone}
For $f=ba+ab-c^2$ in self-adjoint letters, with any number of extra free self-adjoint letters, we have $I_{\rm mat}=(f)$. A polynomial of degree at most $d$ outside $(f)$ is detected by real symmetric matrices of size at most $d+1$.
\end{prop}
\end{samepage}

\begin{proof}
Use normal words avoiding $ba$. In a nonzero normal polynomial choose a word with the largest possible number $r$ of letters $b$, and among these words the largest number $s$ of letters other than $a,b$. Write $m=r+s$. In size $m+1$ take $a$ diagonal with entries $d_0,\ldots,d_m$, take $c$ and the extra letters real symmetric tridiagonal, and set
\[
 b_{ij}=\frac{(c^2)_{ij}}{d_i+d_j}.
\]
This gives a solution whenever the denominators are nonzero. We show that the $(0,m)$ entry is a nonzero rational function. When $m=0$ this is just a polynomial in $d_0$.

Erase the $a$'s in our chosen word and mark the $r$ edges of the path $0,\ldots,m$ corresponding to $b$. Let $C(i)$ be the component of $i$ using only marked edges, with isolated vertices included. Use independent real parameters $\lambda_C$ and put
\[
 d_i=(-1)^i(\lambda_{C(i)}+\varepsilon i).
\]
As $\varepsilon$ tends to zero, the only entries of $b$ with poles are on the marked edges, since $b$ has bandwidth 2 and indices at distance 2 have the same parity. The poles are simple, with coefficients up to sign
$c_{i,i+1}(c_{ii}+c_{i+1,i+1})$ on the marked edges.

Multiply the entry by $\varepsilon^r$ and pass to the limit. Each surviving word must use $r$ poles, and has at most $s$ other moves. To reach $m$ it must therefore use exactly $s$ other moves and advance one step on every move. This fixes the positions of all the $b$'s. Their contribution is a common nonzero factor. The unmarked edges give independent entry variables recording their letters. Finally an $a$ can occur only at the first vertex of each component, since $ba$ is forbidden. The powers of the independent $\lambda_C$ therefore record all the runs of $a$'s. Distinct surviving words give distinct monomials up to the common factor and signs. This proves nonvanishing, and generic real choices give the required point.
\end{proof}

We first explain how to handle a cylinder over a plane curve. In this argument scalar points will be useful even when they fail to recover the algebra.

\begin{samepage}
\begin{lem}\label{cylinder}
Suppose that an algebra generated by self-adjoint letters admits a character $\chi$ respecting $*$ and is separated by matrix $*$-representations of size at most $2$. After adjoining extra free self-adjoint letters, every nonzero element represented by a polynomial of degree $d$ can be detected by a matrix $*$-representation of size at most $d+1$.
\end{lem}
\end{samepage}

\begin{proof}
Write the new letters as $y_j$. For each sequence of new letters, the sums of words
\[
 a_0 y_{j_1}a_1\ldots y_{j_m}a_m
\]
have coefficients in the tensor power of the old algebra with $m+1$ factors. This follows by constructing the free extension on the direct sum of these spaces, multiplying adjacent end coefficients. Choose a nonzero coefficient with $m$ maximal. Split each factor as $\mathbb C1\oplus\ker\chi$ and choose a nonzero component with the kernel in the positions $S$. We have $\#S\leq d-m$ since each such position needs at least one old letter.

Apply $\chi$ outside $S$. The remaining tensor is nonzero, as its component centered in all remaining positions is nonzero. At the positions of $S$ choose representations of size at most $2$ whose tensor product still detects it. This is possible because on any finite dimensional subspace the matrix entry functionals span its dual by separation.

Use the direct sum of these $m+1$ representations, including the characters. Give the new letters arbitrary rectangular blocks between successive summands for the chosen labels and the adjoint blocks in reverse, with the other blocks zero. In the corner from $0$ to $m$ only forward moves of the prescribed labels contribute. Choosing matrix units in the connecting blocks reads off any entry of the image tensor. The total size is at most $m+1+\#S\leq d+1$.
\end{proof}

For the real conics without a commutator term we recall a useful calculation. After affine changes the only cases with a smooth scalar point needing 2 essential variables are the parabola and the equations $x^2\pm y^2=c$. The parabola reduces to one variable. For the other equations $u=x^2$ and $v=y^2$ are central, with $u\pm v=c$. Whenever $u,v>0$ run over an interval on this line, the equation ideal is detected in size $2$. Indeed the algebra is free on alternating words in $x,y$ over the polynomial algebra in $u$, by reduction of the squares. For fixed $u,v$ in the interval use the 2 symmetries
\[
 \frac{x}{\sqrt u}=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 \frac{y}{\sqrt v}=\begin{pmatrix}\cos\theta&\sin\theta\\
 \sin\theta&-\cos\theta\end{pmatrix}.
\]
Their product is a rotation. In its fixed complex diagonalizing basis the first symmetry interchanges the eigenlines. The alternating words are separated by varying $\theta$, by uniqueness of Laurent coefficients, and variation of $u$ then separates all polynomial coefficients. This covers also 2 crossing lines. A one-variable quadratic with smooth real zeros reduces to the usual scalar test.

For conics with commutators we will need the following trace observation from \cite{curves}. In 2 self-adjoint variables $x,y$, put $D=i[x,y]$. Cyclicity gives
\[
 Tr(DB)=0,\qquad
 B=1,x,y,x^2,xy+yx,y^2.
\]
Thus multiplying a conic equation with a nonzero coefficient of $D$ by $D$ and taking the trace gives $Tr(D^2)=0$, whence $D=0$. All its matrix points are commuting. In a cylinder this conclusion applies to the 2 indicated variables alone.

We can now give the complete rule. Write $F$ for the scalar polynomial as before. A change of sign of the whole equation will be understood when we normalize a definite or semidefinite form.

\begin{samepage}
\begin{thm}\label{allquad}
Let $f=f^*$ have degree $2$ and let $I=(f)$. Then $I_{\rm mat}$ is given by the following list.
\begin{enumerate}
\item If $F$ has no real zero, we have $I_{\rm mat}=\mathcal P$.
\item If $F$ has real zeros but no smooth one, put $F=x_1^2+\ldots+x_r^2$ in affine coordinates, allowing $r=0$. Then $I_{\rm mat}=(f,x_1,\ldots,x_r)$.
\item If $F$ has a smooth real zero and $P=0$, we have $I_{\rm mat}=I$.
\item If $F$ has a smooth real zero and $P\ne0$, we have $I_{\rm mat}=I$ unless $f$ involves only $2$ variables $x,y$ after a real affine change. In this last case $I_{\rm mat}=(f,[x,y])$.
\end{enumerate}
In all cases, any polynomial of degree at most $d$ outside $I_{\rm mat}$ can be detected by a matrix point of size at most $d+1$.
\end{thm}
\end{samepage}

\begin{proof}
If $F$ has no real zero, it has constant strict sign. Completing squares gives up to sign a sum of squares plus a positive constant, since a linear term in the kernel of the quadratic form would give a zero. The trace of the equation is then impossible. If there are zeros but all are singular, translate one to zero. An indefinite quadratic form would have a smooth zero. This proves the claimed normal form. Trace forces $x_1=\ldots=x_r=0$ in every matrix solution, and the residual equation is a sum of commutators. Apply Proposition \ref{skew}.

Suppose now that $P=0$ and there is a smooth zero. If the linear part does not vanish on $\ker Q$, we can eliminate the variable in that direction. The quotient is the free algebra on the remaining letters. Substitution raises the degree to at most $2d$, so matrices of size $d+1$ suffice by the Amitsur-Levitzki theorem \cite{al} and the density of self-adjoint tuples in the complex Zariski topology. Otherwise center the equation to obtain a nonsingular form in $r=\operatorname{rank}Q$ variables equal to a constant, together with free variables. For a nonzero constant the tangent rank is $r-1$. For a zero constant the form is indefinite and the tangent rank at a smooth point is $r-2$, since the orthogonal complement of a null vector has that vector as its radical in the nonsingular part. Where the tangent rank is at least $2$ apply Theorem \ref{thm:quadgerm}. The cone of rank $3$ is Proposition \ref{cone}, and ranks at most $2$ follow from the preceding conic calculation and Lemma \ref{cylinder}.

Finally take $P\ne0$. If $P$ restricts nontrivially to any smooth real tangent space we are done by Theorem \ref{thm:quadgerm}. Otherwise at each such point with gradient $g$ we have $P=gw^t-wg^t$ for some $w$, by writing the form in a basis adapted to the hyperplane. In particular $P$ has rank $2$ and all gradients lie in the same plane $\mathrm{im}\,P$.

For a genuinely quadratic $F$ its smooth real zeros affinely span the ambient space. Indeed if they lay in a hyperplane, a smooth open patch would be relatively open in that hyperplane. Its linear equation would divide $F$, and the second affine factor would give smooth zeros outside the hyperplane, or a repeated factor with no smooth zeros. The affine map $x\to 2Qx+b$ therefore takes all its values in $\mathrm{im}\,P$. The conclusion is immediate also for a linear $F$. By symmetry of $Q$ the whole equation now uses just this plane.

In these 2 variables the scalar polynomial is square-free, and the real zeros are Zariski dense on each component. For an irreducible conic this follows from a smooth real arc, and in the reducible case the 2 lines are real since there is a smooth real point. Thus the scalar ideal in the 2 letters is $(f,[x,y])$. The trace calculation and Lemma \ref{cylinder} give exactly the asserted ideal and bound with all the extra letters included.
\end{proof}

In the last case the commutator is indeed an extra equation. In a complex basis in the plane we can arrange for the leading word of $f$ to be a product of distinct letters, by the isotropic vector argument of Lemma \ref{lem:quadnormal} applied to the full form. Hence the only relations of degree at most $2$ are multiples by scalars of $f$, and its scalar polynomial is nonzero.

\section{Free quadrics on a dense domain}

Let us now compute $I_u$ for the same quadrics. The relevant form is the full Hermitian matrix $H$, including its imaginary part. Recall that for $L^*L=H$ the quadratic part is the sum of the squares $(Lx)_j^*(Lx)_j$.

\begin{samepage}
\begin{lem}\label{indefinite}
Suppose that $H$ has eigenvalues of both signs. Then the quotient by $f$ admits a faithful representation on a common invariant dense domain, with at least one unbounded coordinate.
\end{lem}
\end{samepage}

\begin{proof}
First restrict to a real plane on which the Hermitian form is indefinite. Indeed, changing sign if necessary, take $Q$ positive semidefinite if it is semidefinite. In that case the real and imaginary parts of a complex vector of negative value span such a plane, since its diagonal values on real vectors are positive or zero and the restriction cannot be negative semidefinite with all diagonal entries zero. For indefinite $Q$ take a positive and a negative direction.

Give the 2 corresponding letters weight $2$ and all others weight $1$. The top part $h$ is the homogeneous conic on this plane. A complex linear change in the plane gives a leading word of 2 different letters, as in Lemma \ref{lem:quadnormal}. Ordering by weight and then lexicographically shows by the same normal words that the associated graded algebra is the quotient by $h$, with the other letters free. We show that the conic algebra has a faithful positive functional.

If $Q$ on the plane is indefinite the equation has the form $uv=\omega vu$ with $u,v$ self-adjoint and $|\omega|=1$, by taking real null directions. For $Q=0$ this holds with $\omega=1$. The words $u^i v^j$ give a basis. For a finite family take the largest exponent pair in lexicographic order among their supports. In the sum of squares the doubled pair has coefficient a common nonzero phase times a sum of absolute squares. Thus Lemma \ref{filtered} applies with the ordinary grading.

For rank $1$ of the symmetric part, the relation becomes $i[y,x]=x^2$ up to rescaling. With weights $1,2$ on $x,y$ the associated graded algebra is the ordinary polynomial algebra on 2 real letters, by reduction of $yx$. It satisfies the condition of Lemma \ref{filtered} by evaluation on real scalars.

For definite symmetric part, change sign if necessary and use $z=x+iy$. The equation is $z^*z=qzz^*$ with $0<q<1$, since after normalizing the real form to the identity the absolute commutator coefficient exceeds $1$. On the finitely supported vectors of $l^2(\mathbb Z)$ set
\[
 ze_j=q^{j/2}e_{j+1}.
\]
This is a faithful representation. The normal words $z^a(z^*)^b$ shift by $a-b$ with weights a nonzero constant times $q^{(a+b)j/2}$. At a fixed shift the exponents are distinct. Hence a vanishing sum of squares forces all summands to vanish, and Lemma \ref{filtered} applies again with the ordinary grading.

The free product with the remaining letters still has a faithful positive functional. To see this, normalize the 2 functionals and give the alternating products of their centered spaces the tensor product inner products, different patterns being orthogonal and orthogonal to the scalars. For either factor the resulting space groups as that factor tensored with the scalars and words starting in the other factor. Left multiplication therefore respects the involution, and evaluation at the vector $1$ is faithful. For the free letters alone one can use Lemma \ref{filtered}, by inspecting a word of maximal length in a sum of squares.

Apply Lemma \ref{filtered} to the original filtered quotient. A real direction in the plane with all powers nonzero in the graded algebra exists, for instance by the normal words above in the first 2 cases and by the shift in the last case. At the steps corresponding to successive powers make their norm ratios tend to infinity. This gives the unbounded coordinate after a real change of basis.
\end{proof}

When $H$ is semidefinite we take the sign making $H\geq0$. The kernel of $Q$ over the reals is then annihilated by $H$, since $v^tQv=\|Lv\|^2$ for real $v$. In particular these directions only occur in the linear part of the equation.

\begin{samepage}
\begin{thm}\label{quadunb}
For any free quadric $I_u=I$ if $H$ is indefinite. For $H\geq0$ we have the following rule.
\begin{enumerate}
\item If $b$ does not vanish on $\ker Q$, then $I_u=I$.
\item Otherwise write the equation after translation as $(Lx)^*(Lx)=c_0$ with $L^*L=H$. We have $I_u=\mathcal P$ for $c_0<0$, and $I_u=I$ for $c_0>0$. For $c_0=0$ the ideal $I_u$ is generated by the real linear coordinates on $(\ker Q)^\perp$ in these translated coordinates.
\end{enumerate}
The negative semidefinite case follows by changing the sign of the equation.
\end{thm}
\end{samepage}

\begin{proof}
The indefinite case is Lemma \ref{indefinite}. In the first semidefinite case we can eliminate a self-adjoint variable by a polynomial in the others, leaving a free algebra. For $c_0\leq0$ take inner products with domain vectors. A negative value is impossible, and zero forces $Lx=0$ and its adjoint on the domain. The real and imaginary parts span precisely the indicated real linear forms, leaving the other variables free.

For $c_0>0$ Theorem \ref{allquad} suffices except for a conic with nonzero commutator term and extra free variables. In the essential 2 variables we then have
\[
 z^*z-qzz^*=1-q,\qquad -1<q\leq0.
\]
Use the faithful bounded representation of the next proposition, hence a faithful positive functional by taking a weighted sum of vector states over a basis. Adjoin the free letters by the free product construction of Lemma \ref{indefinite}.
\end{proof}

The quantum discs of \cite{curves} belong to the theory of relations admitting Wick ordering, see J{\o}rgensen, Schmitt and Werner \cite{jsw}. For $0<q<1$ the relation below is a special case of the 2-parameter deformation of Klimek and Le\'sniewski \cite{kl2}. Its universal $C^*$-algebra is the Toeplitz algebra. See also their earlier disc \cite{kl1}. We compare the ideals for the entire range $-1<q<1$, including the isometry at $q=0$.

\begin{samepage}
\begin{prop}\label{disc}
For $f=z^*z-qzz^*-(1-q)$ with $-1<q<1$, we have
\[
 I=I_u=I_b\subsetneq I_{\rm mat}=(f,[z,z^*]).
\]
In particular the extra polynomial in the matrix ideal persists throughout the family.
\end{prop}
\end{samepage}

\begin{proof}
On $l^2(\mathbb N_0)$ put $ze_j=\sqrt{1-q^{j+1}}e_{j+1}$. These weights are bounded and strictly positive, and $f=0$. In a linear combination of the normal words $z^a(z^*)^b$, fix $a-b$ and take the smallest $b$ with nonzero coefficient at that shift. Acting on $e_b$ detects this coefficient in the component at $e_a$. This proves faithfulness, while the commutator is nonzero already on $e_0$. Theorem \ref{allquad} gives the matrix ideal.
\end{proof}

We can now fill in the bounded ideal for all quadrics having a smooth real scalar point. In the following statement an equation in a smaller set of letters can have any number of extra free self-adjoint letters.

\begin{samepage}
\begin{thm}\label{smoothbounded}
Suppose that the scalar equation of a free quadric has a smooth real point. We have $I_b=I_{\rm mat}$ except for the cylinders over quantum discs
\[
 z^*z-qzz^*=1-q,\qquad -1<q<1,
\]
up to real affine changes of variables and rescaling of the equation. For these exceptions $I_b=I$ and $I_b\subsetneq I_{\rm mat}$.
\end{thm}
\end{samepage}

\begin{proof}
By Theorem \ref{allquad} only conics with a nonzero commutator coefficient need examination. We use the affine list of \cite{curves}, obtained from the classification of Ostrovsky\u\i\ and Samo\u\i lenko \cite{os1}. On retaining only the conics with a smooth scalar point and such a coefficient, the elliptic case gives the preceding proposition. For clarity we verify what happens in the other cases.

For a hyperbolic conic, using the 2 null directions of its real part, the relation becomes
\[
 uv=\omega vu+(1-\omega)\varepsilon,\qquad
 |\omega|=1,\quad \omega\notin\mathbb R,\quad \varepsilon\in\{0,1\}.
\]
Put $B=vu-\varepsilon$. Then $uB=\omega Bu$. For bounded operators the Fuglede-Putnam theorem \cite{fug,put} gives $uB=\bar\omega Bu$ as well, so $Bu=0$. Indeed the entire function
\[
 e^{zu^*}B e^{-z(\omega u)^*}
 = e^{zu^*-\bar z u}B e^{\bar z\omega u-z(\omega u)^*}
\]
is bounded by $\|B\|$, since the 2 outside factors on the right are unitary. Its derivative at zero vanishes. On $\ker u$ the original equation gives $(1-\omega)\varepsilon\|\xi\|^2=0$ by taking the inner product with $\xi$. Hence $B$ vanishes there too, and $uv=vu=\varepsilon$.

For a parabolic conic with linear term in the null direction, the equation is $x^2+i[x,y]+y=0$. With $Y=y+x^2$ this gives $[x,Y]=iY$, the same relation as in the flat case with smooth scalar locus. Then $e^{itx}Y e^{-itx}=e^{-t}Y$, forcing $Y=0$ by the norm. In the other parabolic case we have $i[y,x]=x^2-1$. Taking approximate eigenvectors for each spectral value of $x$ gives $x^2=1$ and then commutation. This proves that in all these cases the bounded points satisfy the extra equation of Theorem \ref{allquad}.

Finally, the faithful bounded model of Proposition \ref{disc} still separates the polynomial algebra after freely adjoining variables. Indeed use the block argument of Lemma \ref{cylinder} with a copy of this same representation at every vertex. Its matrix entries span the dual of any fixed finite dimensional coefficient space. Rank one connecting blocks therefore suffice to detect a nonzero tensor, with all the operators bounded.
\end{proof}

Here is a summary for a smooth real scalar point. In the table $J$ denotes the ideal obtained by adding commutation of the 2 essential variables, only used for the indicated conics and their cylinders. In particular $I_u=I$ in all rows, by Theorem \ref{quadunb}.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|c|c|c|}
\hline
Equation up to real affine changes & $I_u$ & $I_b$ & $I_{\rm mat}$\\
\hline
Quantum disc, possibly with free variables & $I$ & $I$ & $J$\\
Other equations in 2 variables with $P\ne0$, and cylinders & $I$ & $J$ & $J$\\
All remaining quadrics & $I$ & $I$ & $I$\\
\hline
\end{tabular}
\end{center}

The smooth point hypothesis matters. For instance $z^*z=qzz^*$ with $0<q<1$ has a faithful point on an invariant domain by Lemma \ref{indefinite}, while taking norms gives $z=0$ in every bounded point. For an example with no scalar points take the equation
\[
 [z_1^*,z_1]+[z_2^*,z_2]=1.
\]
There are no matrix points by the trace. Yet 2 isometries with complementary ranges give a bounded point, as seen by sending the basis vector $e_j$ to $e_{2j}$ and $e_{2j+1}$ respectively on $l^2(\mathbb N_0)$. Thus even existence is sensitive to the class of points in these degenerate cases.

\section{Ellipsoids and their matrix norms}

Recovering the ideal leaves open a norm question. Can a polynomial be large on a bounded point and small on every matrix point? We will see that for the ellipsoids in at least $3$ real coordinates, matrices recover the norm as well. However, the size needed for approximating a norm can tend to infinity even for a linear polynomial.

Ordinary compression can introduce a large error in a product. We use an explicit quasicentral approximate unit for the compact operators on the space generated by the test vectors. For the general existence theorem see Arveson \cite{arv}.

\begin{samepage}
\begin{lem}\label{cutoff}
Let $\mathcal F$ be a finite family of bounded operators on a Hilbert space, closed under taking adjoints, and $E$ a finite dimensional subspace. Put $E_j$ equal to the span of the images of $E$ by words of length at most $j$ in $\mathcal F$. For any integer $L\geq1$ there is a positive contraction $D$ which fixes $E$, has range in $E_{L-1}$, and satisfies
\[
 \|[D,a]\|\leq 2\|a\|/L
\]
for each $a\in\mathcal F$. As $L$ tends to infinity these contractions converge strongly to the identity on the closed span of the $E_j$.
\end{lem}
\end{samepage}

\begin{proof}
Take $D=L^{-1}\sum_{j=0}^{L-1}P_{E_j}$, where $P_{E_j}$ is the orthogonal projection. On the successive orthogonal differences, starting with $E_0=E$, the eigenvalues are $1,1-1/L,\ldots,1/L,0,\ldots$. Each $a$ is block tridiagonal since both $a$ and $a^*$ take $E_j$ into $E_{j+1}$. Each of its 2 off-diagonals has norm at most $\|a\|$, and in the commutator each is multiplied by $1/L$ up to sign.
\end{proof}

We give the result also in the noncompact range, where the comparison of norms can be made one bounded point at a time. In the compact case it gives residual finite dimensionality, meaning that the finite dimensional $*$-representations separate the elements of the universal $C^*$-algebra.

\begin{samepage}
\begin{thm}\label{ellnorm}
Let $X$ be given in $N=2n$ or $2n+1$ real coordinates, $N\geq3$, by
\[
 \sum_{j=1}^n(w_j^*w_j-q_jw_jw_j^*)=1,\qquad -1\leq q_j<1,
\]
with an extra square of a self-adjoint coordinate on the left in odd dimension. For every polynomial $p$ and every bounded point $\pi$ we have
\[
 \|\pi(p)\|\leq\sup_{\rho}\|\rho(p)\|
\]
where $\rho$ ranges over the matrix points. In particular $C(X)$ is residually finite dimensional whenever $\sum_j\max(q_j,0)<1$.
\end{thm}
\end{samepage}

\begin{proof}
Choose one pair $z=w_j$, taking $q=q_j>-1$ if possible, and write the equation as
\[
 z^*z-qzz^*+R(y)=1
\]
with $R$ homogeneous quadratic in the remaining real coordinates $y_i$. We work at the given bounded point, keeping the same letters for the operators. Since $N\geq3$, we can add an infinite direct sum of a scalar point with $z=0$ and $R(y)=1$. Taking enough copies makes $\ker z$ and $\ker z^*$ of the same Hilbert space dimension, so we can write
\[
 z=U\sqrt A,\qquad U\ \text{unitary},\qquad A=z^*z,\qquad A-qUAU^*+R(y)=1 .
\]
This enlargement can only increase the norm to be estimated.

Fix a unit vector on which to test $p$. Use Lemma \ref{cutoff} with its span and the family $U,U^*,A,y_i$. We can restrict to the closed span of the $E_j$, which reduces all these operators. On $H_L=E_{2L+2}$ extend the isometry $U|_{E_{2L+1}}$ to a unitary $V$ of $H_L$, acting by the identity on $H_L^\perp$ for comparisons. Then $V,V^*$ converge strongly to $U,U^*$, and $V^kD=U^kD$ for $0\leq k\leq L$.

Suppose first $|q|<1$. Put $c=(1-q)^{-1}$. Iterating the equation gives the norm convergent series
\[
 A=c1-S,\qquad S=\sum_{k\geq0}q^k U^kR(y)U^{-k}.
\]
In particular $S\leq c1$, regardless of the signs in $R$. Take $Y_i=Dy_iD$ and form
\[
 S_L=\sum_{k\geq0}q^kV^kR(Y)V^{-k}.
\]
We claim that $\eta_L=\|S_L-D^2 S D^2\|$ tends to zero. Indeed $R(Y)=D^2 R(y)D^2+O(1/L)$ in norm by moving the factors $D$ past the letters. For each fixed $k$ we can use $V^kD=U^kD$ for large $L$, and moving $D$ past $U^k$ costs at most $2k/L$. The tails of both series are uniformly small by geometric convergence.

We now have $S_L\leq(c+\eta_L)1$. Set
\[
 s_L=\sqrt{\frac{c}{c+\eta_L}},\qquad B=c1-s_L^2 S_L .
\]
Then $B\geq0$ and the series gives $B-qVBV^*+R(s_LY)=1$ exactly. Thus $V\sqrt B,s_LY_i$ restricted to $H_L$ are matrix solutions. On the full space $B$ tends strongly to $A$, since $D$ tends strongly to $1$. All operators involved are uniformly bounded, so polynomial approximation of the square root gives strong convergence of the new coordinates and their adjoints to the original ones. As $H_L$ reduces the new coordinates and contains the test vector, this proves the inequality.

Suppose next that all $q_j=-1$. We have $R(y)=\sum_i y_i^2$, with at least one summand. The preceding series is no longer available. We first construct matrices satisfying the equation up to a small norm error. On $H_L$ take
\[
 B_0=DAD+(1-D^2)/2,\qquad T_i=(Dy_i+y_iD)/2 .
\]
These formulas on the full space preserve $H_L$. Since $0\leq A\leq1$, we have $0\leq B_0\leq1$. Also
\[
 \left\|B_0+VB_0V^*+\sum_i T_i^2-1\right\|=O(1/L).
\]
Indeed $T_i^2=Dy_i^2 D+O(1/L)$, and $VD=UD$ gives $VB_0V^*=DUAU^*D+(1-D^2)/2+O(1/L)$. We can leave a little room at both ends of the spectrum by putting
\[
 \varepsilon=L^{-1/4}/4,\qquad
 B=(1-2\varepsilon)B_0+\varepsilon1,\qquad Y_i=\sqrt{1-2\varepsilon}\,T_i .
\]
We have $\varepsilon1\leq B\leq(1-\varepsilon)1$ and the new error $\delta=\|B+VBV^*+\sum_iY_i^2-1\|$ is still $O(1/L)$.

Take $m=[\sqrt L]$ and $m+2$ copies of $H_L$ numbered from $0$ to $m+1$, cyclically. Set $A_0=B$, $A_{m+1}=0$ and
\[
 A_j=1-\sum_iY_i^2-VA_{j-1}V^*,\qquad 1\leq j\leq m .
\]
By induction $\|A_j-B\|\leq j\delta$ for $1\leq j\leq m$. Since $m\delta<\varepsilon$ for large $L$, all the $A_j$ are positive contractions. Send copy $j$ to copy $j+1$ by $Z=V\sqrt{A_j}$, and let the other coordinates act diagonally in the copies. On copies $1,\ldots,m$ take them equal to $Y_i$. On copies $0,m+1$ use only the first of them, taking respectively
\[
 \sqrt{1-B},\qquad \sqrt{1-VA_m V^*}.
\]
This solves the equation on every copy because $Z^*Z$ and $ZZ^*$ there are $A_j$ and $VA_{j-1}V^*$.

Finally embed $H_L$ by the isometry $J\xi=(\xi,\ldots,\xi)/\sqrt{m+2}$. Then $\|ZJ-JV\sqrt B\|\to0$, and the corresponding assertions hold for the adjoint and the other coordinates. Indeed the square roots converge uniformly to $\sqrt B$ on the first $m+1$ edges by polynomial approximation, and the exceptional copies contribute $O(1/\sqrt m)$. These estimates pass to every fixed polynomial by multiplying out one letter at a time. The matrices $V\sqrt B,Y_i$ on the original test vector approximate $z,y_i$ also for products and adjoints, by strong convergence as before. This proves the claimed inequality in the remaining case.

In the compact range the direct sum of matrix representations is therefore isometric on the polynomial algebra in the universal norm. It stays isometric on the completion.
\end{proof}

At the endpoint $q_j=-1$ this gives a useful consequence for several familiar free manifolds. We use universal completions throughout.

\begin{samepage}
\begin{cor}\label{spheres}
The universal $C^*$-algebras of the free real sphere, the free complex sphere and the free projective space are residually finite dimensional in every dimension. The respective relations on the coordinates are
\[
 \sum_i x_i^2=1,\quad x_i=x_i^*,\qquad
 \sum_i z_i^*z_i=\sum_i z_iz_i^*=1,\qquad
 p=p^*=p^2,\quad \sum_i p_{ii}=1 ,
\]
where $p$ in the last presentation is an $N\times N$ matrix.
\end{cor}
\end{samepage}

\begin{proof}
For the real sphere and $N\geq3$ apply Theorem \ref{ellnorm} with all $q_j=-1$. For $N=2$ both squares are central. In an irreducible representation they are scalars and the nonzero generators are multiples of symmetries. For symmetries $u,v$ the element $uv+vu$ is central in the algebra they generate. If this is scalar the words reduce to the span of $1,u,v,uv$, giving finite dimensionality. The case $N=1$ is immediate.

Write $B$ for the universal algebra of the real sphere. In the full unital free product $B*\mathbb C^2$ let $s$ be the symmetry generating the second factor. The map $z_i\to x_i s$ embeds the complex sphere algebra. Indeed, given any solution $Z_i$ of the complex relations, set
\[
 X_i=\begin{pmatrix}0&Z_i\\ Z_i^*&0\end{pmatrix},\qquad
 U=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Then $\sum_i X_i^2=1$ and $X_i U=\mathrm{diag}(Z_i,Z_i^*)$, which proves injectivity. Apply the free product theorem of Exel and Loring \cite{el} and restrict the separating representations to this subalgebra.

Finally the projective algebra embeds in $B$ by $p_{ij}\to x_i x_j$, see also \cite{projective}. To see this directly, take a projection $P$ on $\mathcal H^N$ satisfying the diagonal sum condition. Put $\mathcal K=P\mathcal H^N$ and let $T_i:\mathcal H\to\mathcal K$ be the $i$-th coordinate inclusion followed by $P$. Then $T_i^*T_j=P_{ij}$ and $\sum_i T_iT_i^*=1_{\mathcal K}$. On $\mathcal H\oplus\mathcal K$ take the self-adjoint matrices with zero diagonal and lower left entries $T_i$. They solve the real sphere relation and the upper left corners of their products give $P_{ij}$. This proves the embedding and the result.
\end{proof}

In the notation of \cite{bb}, the space $X^{(k)}$ records all matrix points up to size $k$. The algebra of $X^{(\infty)}$ is the quotient of $C(X)$ by the intersection of the kernels of all matrix representations. Thus the corollary gives $X^{(\infty)}=X$ for all 3 spaces. In the projective case the entries of $p$ are coordinates on a complex sphere since both sums of squares are $\sum_i p_{ii}=1$.

Here is a local counterpart of Corollary \ref{spheres}. There is a difficulty with the complex sphere. At a scalar point the 2 equations have the same differential, so the regularity hypothesis of Theorem \ref{genericsystem} fails. We will use the normal words of \cite{arf} and produce points respecting the involution.

\begin{samepage}
\begin{thm}\label{cxlocal}
For the free complex sphere and the free projective space, in every dimension, the matrix solutions of size $2d+1$ arbitrarily close to any one scalar point test membership in the defining $*$-ideal through degree $d$. For the sphere we count the letters $z_i,z_i^*$, and for projective space we count the entries $p_{ij}$ with $p_{ij}^*=p_{ji}$.
\end{thm}
\end{samepage}

\begin{proof}
A unitary change takes the scalar point of the sphere to $e_1$. For $N=1$ the Laurent polynomial assertion follows from an arc of the unit circle. For $N\geq2$ write $x_i=z_i$, $y_i=z_i^*$ as independent algebraic letters. As in \cite{arf}, put
\[
 a=x_1-1,\qquad s=x_1+y_1-2,\qquad b=x_2-a,\qquad c=y_2-a.
\]
The 2 relations become
\[
 s+as+ac+ba+bc+\sum_{j\geq3}x_jy_j=0,\qquad
 s+sa+ab+ca+cb+\sum_{j\geq3}y_jx_j=0 .
\]
In degree lexicographic order with $a$ first and $s$ last, the leading words $ac,ab$ do not overlap. Give $s$ weight 2 and the other letters weight one. Reduction does not decrease weight, and the same normal words give a basis for the 2 equations of lowest weight obtained by dropping $as,sa$. Consequently a polynomial of degree at most $d$ outside the ideal has a nonzero normal form whose lowest weight part of weight $l\leq2d$ survives modulo these lowest weight equations.

To see the latter equations in self-adjoint coordinates put $a=iH$, $x_j=C_j$, $y_j=C_j^*$ for $j\geq2$ in weight one, with $H=H^*$. Eliminating $s$ gives exactly
\[
 s=-H^2-\sum_{j\geq2}C_jC_j^*,\qquad
 \sum_{j\geq2}[C_j,C_j^*]=0.
\]
The substitution of $iH,C_2-iH,C_2^*-iH$ for $a,b,c$ is an invertible linear change in the complexified letters. In the real and imaginary parts of the $C_j$ the remaining relation is a sum of commutators, with $H$ free. Proposition \ref{skew} therefore gives matrices of size at most $l+1$ detecting the surviving polynomial. Pad with zeros in the tangent letters to size $2d+1$.

We now lift these matrices exactly. For small real $\varepsilon$ put
\[
 U=e^{i\varepsilon H},\qquad D=\sum_{j\geq2}C_jC_j^*=\sum_{j\geq2}C_j^*C_j,\qquad
 Z_1=(1-\varepsilon^2D)^{1/2}U,\qquad Z_j=\varepsilon C_jU\quad(j\geq2).
\]
Both sphere sums are $1$, since the common right factor cancels in one and acts by conjugation in the other. We have
\[
 Z_1-1=i\varepsilon H+O(\varepsilon^2),\qquad
 Z_1+Z_1^*-2=-\varepsilon^2(H^2+D)+O(\varepsilon^3).
\]
Thus the coefficient of order $l$ in the evaluated normal form is the nonzero matrix just obtained. This proves the assertion at the pole.

For projective space consider the homomorphism of polynomial algebras given by $p_{ij}\to z_i z_j^*$. It is injective even after composing with $z_i\to x_i$ on the free real sphere. Indeed let $P$ act on $V^N$ by left multiplication, with $V$ the polynomial projective algebra itself, and put $W=P V^N$. Using the coordinate inclusions $E_i$ and projections $E_i^t$, set
\[
 T_i=P E_i:V\to W,\qquad R_i=E_i^t|_W:W\to V,\qquad
 X_i=\begin{pmatrix}0&R_i\\T_i&0\end{pmatrix}.
\]
Then $\sum_i X_i^2=1$ and the upper left corner of $X_iX_j$ acts by $p_{ij}$. This algebraic representation suffices for injectivity, since left multiplication is faithful. Using the complex sphere result directly on the image of a projective polynomial would double the degree. Instead, for $N\geq3$ apply Theorem \ref{thm:quadgerm} to the real sphere at $e_1$ in degree $2d$. Taking products gives the required projective matrices near $e_{11}$, and unitary conjugation gives every other scalar point.

For $N=2$ write $p_{11}=u$, $p_{22}=1-u$, $p_{12}=v$. The equations give $uv=vu$ and $vv^*=v^*v=u(1-u)$. Thus the algebra is the commutative coordinate ring of the ordinary $2$-sphere in the coordinates $2u-1,v+v^*,i(v-v^*)$. Any open patch detects its polynomials, by stereographic parametrization. The case $N=1$ is immediate.
\end{proof}

\medskip

The trees of \cite{curves} produce points of large norm. We now determine the exact extremum, including for different parameters on the same quadric. Put
\[
 A=\sum_i w_i^*w_i,\qquad A-\sum_i q_i w_iw_i^*+t^2=1,\qquad -1\leq q_i<1,
\]
where $t=t^*$ in odd dimension and $t$ is omitted in even dimension. Use only the indices with $q_i>0$ to form words. Give a word $i_1\ldots i_l$ weight $q_{i_1}\ldots q_{i_l}$, including weight $1$ for the empty word. Write the weights in decreasing order with multiplicities as $u_1,u_2,\ldots$, padding with zeros if necessary. Only finitely many are above any given positive threshold.

\begin{samepage}
\begin{thm}\label{treenorm}
In odd dimension the exact bound at size $k$ is
\[
 \max_{\dim\rho=k}\|\rho(t)\|^2=\sum_{j=1}^k u_j .
\]
An extremizer can be taken on the tree of the $k$ heaviest words when at least one $q_i$ is positive.
\end{thm}
\end{samepage}

\begin{proof}
Take a matrix solution and a unit eigenvector $\xi$ for the largest eigenvalue of $t^2$. For $s>0$ let $E_s$ be the span of the vectors
\[
 w_{i_l}^*\ldots w_{i_1}^*\xi,\qquad q_{i_1}\ldots q_{i_l}\geq s
\]
using the indicated alphabet, and let $P_s$ be the orthogonal projection onto $E_s$. We have $\xi\in E_s$ for $0<s\leq1$ and $E_s=0$ for $s>1$. For $q_i>0$ the inclusion $w_i^* E_{s/q_i}\subset E_s$ gives
\[
 Tr(P_{s/q_i}w_iw_i^*)=\|w_i^*P_{s/q_i}\|_{\rm HS}^2
 \leq Tr(P_s w_i^*w_i).
\]
Integrating from $0$ to $1$ and changing variables on the left gives
\[
 q_i\int_0^1Tr(P_s w_iw_i^*)\,ds
 \leq\int_0^1Tr(P_s w_i^*w_i)\,ds .
\]
The inequality is automatic for $q_i\leq0$. Trace the equation against $P_s$ and integrate. The terms in the $w_i$ contribute a sum $\geq0$, so
\[
 \|t\|^2\leq\int_0^1\dim E_s\,ds
 \leq\int_0^1\min(k,\#\{j:u_j\geq s\})\,ds=\sum_{j=1}^k u_j .
\]

If some $q_i>0$, take the $k$ heaviest words with any choice at a tie. Every prefix is retained since removing a letter strictly increases the weight. On this tree with root $o$ define, starting at the leaves,
\[
 h(v)=1+\sum_{i:\,vi\ {\rm retained}}q_i h(vi).
\]
Take $w_i e_{vi}=\sqrt{h(vi)}e_v$ with every unspecified image zero, and $t=\sqrt{h(o)}e_{oo}$. The equation on each basis vector is just the recursion, and expanding it at the root gives the desired sum. With no positive parameter take $t=1$ and all $w_i=0$.
\end{proof}

For the other coordinates the optimal tree changes at exactly one place. Choose $i_*$ with $q_{i_*}=q_*=\max_i q_i>0$. Give the root weight $1/(1-q_*)$. At the root replace the edge with label $i_*$ by a loop. The other children, and all their descendants, receive their parent's weight times $q_i$ for the corresponding label. Each vertex is counted once, with the loop giving no new vertex. Denote the resulting decreasing list by $v_1,v_2,\ldots$, again padding with zeros.

\begin{samepage}
\begin{thm}\label{looptree}
In both even and odd dimensions, if $q_*>0$ we have
\[
 \max_{\dim\rho=k}\|\rho(A)\|
 =\max_{\dim\rho=k}\|\rho(w_{i_*})\|^2=\sum_{j=1}^k v_j .
\]
In odd dimension equality can be attained with $t=0$.
\end{thm}
\end{samepage}

\begin{proof}
Write $a_1\geq\ldots\geq a_k$ for the eigenvalues of $A$ and put $D=\mathrm{diag}(v_1,\ldots,v_k)$ in the corresponding eigenbasis. For the column $W$ of the $w_i$ we have $W^*W=A$. Taking the trace against $D$ gives
\[
 \sum_j v_j a_j\leq \sum_j v_j+Tr(CWW^*),\qquad
 C=\bigoplus_i\max(q_i,0)D ,
\]
where the sums run from $1$ to $k$. The largest $k$ eigenvalues of $C$ in order are
\[
 v_1-1,\ v_2,\ldots,v_k .
\]
Indeed the loop gives $q_*v_1=v_1-1$, at least as large as any child weight. Every retained nonroot vertex has a retained parent and all omitted children weigh at most $v_k$. If only one parameter is positive the list after the first entry consists of zeros.

By trace rearrangement we obtain $Tr(CWW^*)\leq\sum_j v_j a_j-a_1$. To see this, write $WW^*$ as the sum of $a_j-a_{j+1}$ times its nested top rank $j$ projections, with $a_{k+1}=0$. The trace of $C$ against each projection is at most the sum of its first $j$ eigenvalues. Substituting gives $a_1\leq\sum_j v_j$.

For equality use the preceding construction on the retained tree away from the root, and set
\[
 h(o)=\frac{1+\sum_{i:\,oi\ {\rm child}}q_i h(oi)}{1-q_*},
 \qquad w_{i_*}e_o=\sqrt{h(o)}e_o .
\]
The missing child makes the loop compatible with the other matrix entries. The equation holds with $t=0$ and the root gives $h(o)=\sum_{j=1}^k v_j$ for both $A$ and $w_{i_*}^*w_{i_*}$. If only one parameter is positive use $k$ copies of the scalar solution at the root.
\end{proof}

For completeness, when all parameters are nonpositive we have $A\leq1$. In size $1$ the maximum of $A$ is $1/(1-\max_i q_i)$. For $N\geq3$ and $k\geq2$ the bound $1$ is attained. In size $2$ take $w_1=e_{21}$ and fill the remaining entry with $t=\sqrt{1+q_1}\,e_{22}$ in odd dimension or $w_2=\sqrt{(1+q_1)/(1-q_2)}\,e_{22}$ in even dimension. All other coordinates vanish. Use a direct sum with scalar points for larger sizes.

Write $\kappa=\sum_i\max(q_i,0)$. For $0<\kappa<1$ the total weight of the first tree is $(1-\kappa)^{-1}$ by summing the levels. Thus by Theorem \ref{ellnorm} in odd dimension we have
\[
 \|t\|_{C(X)}^2=\frac{1}{1-\kappa}.
\]
No finite size attains this value. In particular for each $k$ there is a quadratic polynomial $c-t^2$ strictly positive at all matrix points of sizes at most $k$ and negative on a vector at some larger size. This contrasts with the uniform size bound for testing polynomial identities.

For $n=1$ and $q=q_1>0$ the answer for $t^2$ is $1+q+\ldots+q^{k-1}$. More generally for $n$ equal positive parameters $q$, the complete levels have weights $(nq)^j$. At $nq=1$ the maximum grows as $\log_n k+O(1)$, and for $nq>1$ it is bounded above and below by positive multiples of $k^{\log_n(nq)}$. These estimates follow by summing the complete levels and bounding the last, possibly incomplete, level by a complete one.

Even a uniform strict bound on all bounded points need not come from sums of squares. For $0<\kappa<1$ and $R>(1-\kappa)^{-1}$ the polynomial $R-t^2$ is strictly positive on all bounded points, yet it is never a sum of squares modulo the equation. Indeed choose $q=q_1>0$ after renumbering. On the finitely supported vectors of $l^2(\mathbb N_0)$ let all $w_i$ except $w_1$ vanish, put $w_1e_0=0$ and take
\[
 w_1e_j=\sqrt{(1-q)^{-1}+c q^{-j}}\,e_{j-1}\quad(j\geq1),\qquad
 t=\sqrt{(1-q)^{-1}+c}\,e_{00}.
\]
The equation holds for every $c>0$, and taking $c$ large contradicts positivity at $e_0$.

\section{Lifts of concentric spheres}

Let us now prescribe the classical equation of a union of concentric spheres. We would like to recover both the ideal from a single germ and the universal norm from the full collection of matrices. There is a choice of ordering for which we can do both, in the original coordinates and degree. We use complex coefficients in the self-adjoint letters, as in Theorem \ref{genericlift}.

\begin{samepage}
\begin{thm}\label{radialvariant}
Let $P$ be monic of degree $k\geq2$ with $k$ distinct positive roots $a_1,\ldots,a_k$. In $N\geq3$ real coordinates write $z=u+iv$, leaving $x$ and $N-3$ coordinates $y_j$ self-adjoint. Put
\[
 R=z^*z,\qquad R'=zz^*,\qquad T=x^2+\sum_j y_j^2+R.
\]
For sufficiently small $c>0$ and then sufficiently small $|\lambda|$, the equation
\[
 f=P(T)+ic[T,x]+\lambda i[R^{k-1},R']=0
\]
defines a compact free hypersurface with residually finite dimensional universal $C^*$-algebra. For each such $c$, outside a countable set of real $\lambda$, matrices of size $kd+1$ near any one scalar point recover $(f)$ through degree $d$. When $P$ has rational coefficients one can choose both $c$ and $\lambda$ rational.
\end{thm}
\end{samepage}

\begin{proof}
The scalar equation is $P(x^2+\sum_j y_j^2+u^2+v^2)=0$. Consider the poles $x=\sqrt{a_j}$ with all other coordinates zero. The letters $u,v$ are tangent there. The last commutator is homogeneous of degree $2k$ and has leading word $u^{2k-1}v$ for $u$ above $v$. Indeed
\[
 i[R^{k-1},R']=2[R^{k-1},[u,v]]
\]
since $R'=R-2i[u,v]$. The coefficient of the indicated word is $2$, and the pure power of $u$ is absent. Thus the leading word has no overlap. The one-parameter argument following Theorem \ref{genericsystem} gives the local assertion on every sphere. For rational $P,c$, take $\lambda=p_0^{1-2k}$ with $p_0$ a large prime. In a common number field containing the poles and $i$, avoid the finitely many primes dividing $2$ or occurring in denominators of the translated equations and the changes to linear normal coordinates. Scaling the translated coordinates by $p_0$ and dividing the equation by $p_0$ gives, modulo a prime above $p_0$, the linear normal letter plus the displayed commutator. The rank argument of Theorem \ref{rational} applies at all poles at once.

We turn to bounded representations. The term $ic[T,x]$ will allow us to solve for the parts of $x$ between different spectral subspaces of $T$. To locate these subspaces, take unit approximate eigenvectors of $T$ at $t\in\operatorname{spec}(T)$. The expectation of $[T,x]$ tends to zero, and $\|R'\|=\|R\|\leq\|T\|$. Thus
\[
 |P(t)|\leq 2|\lambda|\|T\|^k .
\]
Taking $t=\|T\|$ first gives $\|T\|\leq M^2$ for some fixed $M$ and all sufficiently small $|\lambda|$. This proves compactness. Simplicity of the roots then puts the spectrum in disjoint intervals of radius $O(|\lambda|)$ around them. Write $p_j$ for the corresponding spectral projections, allowing zero projections, and put
\[
 A=\sum_j a_jp_j,\qquad T=A+D,\qquad
 X=\sum_j p_jxp_j,\qquad x=X+Y.
\]
Here $D$ is block diagonal, $Y$ is off the diagonal, and $\|D\|=O(|\lambda|)$. Also $\|Y\|=O_c(|\lambda|)$, since in block $jl$ with $j\ne l$ the term $ic[A,Y]$ is $ic(a_j-a_l)p_j Y p_l$ and the remaining terms there have norm $O(|\lambda|)$ for fixed $c$.

By adding sufficiently many scalar summands with $z=0$, we may assume that $z=U\sqrt R$ with $U$ unitary. This can only increase the norms under consideration. We now take as independent data any orthogonal projections $p_j$ summing to $1$, any unitary $U$, and a family $w=(X,y_1,\ldots,y_{N-3})$ of self-adjoint operators of norm at most $M$, with $X$ block diagonal. In terms of the 2 unknowns $D,Y$ put
\[
 B_0=A+D-(X+Y)^2-\sum_j y_j^2,\qquad
 H=i[B_0^{k-1},UB_0U^*].
\]
These expressions make sense before imposing $B_0\geq0$. The linear map
\[
 L(D,Y)=P'(A)D+ic[A,Y]
\]
is invertible onto the self-adjoint operators, by division by $P'(a_j)$ on diagonal blocks and by $ic(a_j-a_l)$ on the others. Solve the equation by iteration of
\[
 (D,Y)\to
 -L^{-1}\big(P(A+D)-P'(A)D+ic[D,X+Y]+\lambda H\big).
\]

Here are details on uniformity of the iteration. Use the maximum of the 2 norms. The term $ic[D,X]$ is block diagonal, so after applying $L^{-1}$ its Lipschitz constant is at most $2cM/\min_j|P'(a_j)|$. Choose $c$ making this less than $1/4$. For this fixed $c$, the terms independent of $\lambda$ which remain are at least quadratic in the unknowns, with Lipschitz constant less than $1/4$ on a sufficiently small fixed ball about zero. The last term has norm and Lipschitz constant bounded by $C_c|\lambda|$ on this ball, since it is polynomial in bounded operators and there are only $k$ blocks. For sufficiently small $|\lambda|$ we have a contraction of the ball into itself. Its fixed point has norm at most $C'_c|\lambda|$, and every original bounded solution is in this ball by the spectral estimates.

Starting at zero gives uniform polynomial approximations to the fixed point in the independent data and their adjoints. Moreover, for fixed $p_j,U$ the fixed point is Lipschitz in $w$ with constant $O_c(|\lambda|)$. Indeed at the fixed point the only terms involving $w$ in the iteration are multiplied by $D$ or by $\lambda$. Comparing 2 fixed points and absorbing the contraction constant gives the estimate. Denote the resulting $B_0$ by $B(w,U)$. We have
\[
 B(w,U)=A-\sum_i w_i^2+E(w,U),
 \qquad \|E\|+\operatorname{Lip}_w(E)\leq C_c|\lambda|.
\]
When $B(w,U)\geq0$ we recover an exact solution by taking $x=X+Y$ and $z=U\sqrt{B(w,U)}$. At data giving such a solution the estimate implies, for $0\leq s\leq1$,
\[
 B(sw,U)\geq s^2 B(w,U)+(1-s^2)A-C'_c|\lambda|(1-s)1
 \ \geq\ \delta(1-s)1
\]
with $\delta=\min_j a_j/2$ after decreasing the allowed $|\lambda|$. We also have $B(0,V)\geq\delta1$ for every unitary $V$.

Fix a test vector and form the spaces of Lemma \ref{cutoff} for the family consisting of the $w_i,U,U^*$, closing each space under the $p_j$. More precisely take $E_0$ spanned by the projections of the vector and $E_{l+1}$ spanned by $p_j b E_l$ for $b=1,w_i,U,U^*$. Their closed union reduces all the data, so we restrict to it. The same tridiagonal proof gives finite rank contractions $Q_L$ converging strongly to $1$, with range in $E_{L-1}$, commuting with the $p_j$ and asymptotically commuting in norm with the other data. Extend $U|_{E_{2L-1}}$ to a unitary $V_L$ of $E_{2L}$, and then by the identity on the complement. We have
\[
 (V_L-U)Q_L=0,\qquad Q_L(V_L-U)=0 .
\]
Indeed $V_L^*$ agrees with $U^*$ on $E_{L-1}$. Put $w_L=Q_L w Q_L$ entrywise.

For fixed $0<s<1$ we claim $B(sw_L,V_L)\geq\delta(1-s)1/2$ for large $L$. Work in the quotient of bounded operator sequences by those tending to zero in norm. In the $C^*$-algebra generated by the constant data and the classes $Q,V$ of $Q_L,V_L$, the element $Q$ is central. In an irreducible representation it is $t1$ for some $0\leq t\leq1$. For $t>0$ the 2 identities above give $V=U$ in this representation, so the class of $B(sw_L,V_L)$ becomes the image of $B(st^2w,U)$, bounded below by $\delta(1-s)1$. For $t=0$ use the bound for $B(0,V)$. Uniform polynomial approximation justifies these evaluations. The lower bound therefore holds in the quotient, proving the claim by applying the continuous negative part to the difference.

All the new data reduce $E_{2L}$, where we now have exact matrix solutions. On the full space $V_L,V_L^*$ converge strongly to $U,U^*$, and $w_L$ converges strongly to $w$. The fixed point formulas and the positive square roots pass to these strong limits by uniform polynomial approximation. Thus the matrix solutions on the test vector recover the value of every polynomial at the solution for $sw,U$ in the limit. Letting $s$ increase to $1$ recovers the original point. It follows that the matrix norms give the universal norm and the matrix representations separate the completion.
\end{proof}

We can also prescribe the behavior on invariant dense domains. We keep the same classical equation and allow a higher degree for the 2 lifts. We can require the equations to agree on all matrices up to an arbitrarily large prescribed size. They will agree as polynomial maps, including away from their zeros. We can also make their expansions at every scalar point agree to arbitrarily high finite order.

\begin{samepage}
\begin{thm}\label{bothradial}
With $P$ and $N$ as in Theorem \ref{radialvariant}, put $S=x^2+u^2+v^2+\sum_j y_j^2$. Given integers $s,b\geq1$ there are $2$ self-adjoint lifts of $P(S)$ of the same degree $m$ in the original coordinates with the following properties.
\begin{enumerate}
\item They differ by a homogeneous polynomial of degree strictly between $b$ and $m-b$ and agree on all matrices of sizes at most $s$. After translation by any scalar point their terms through degree $b$ agree as free polynomials.
\item Both are compact and have residually finite dimensional universal $C^*$-algebras.
\item Near every scalar point matrices of size $[md/2]+1$ test membership in the respective defining ideal through degree $d$.
\item The first lift is archimedean. The second admits a faithful representation with an unbounded coordinate on an invariant dense domain.
\end{enumerate}
If $P$ is rational both lifts can have rational real and imaginary parts of their coefficients.
\end{thm}
\end{samepage}

\begin{proof}
We use $z=u+iv$, $R=z^*z$, $R'=zz^*$ and $T=x^2+\sum_j y_j^2+R$. We first need a Lie polynomial in $x$ and $B=R-R'=2i[u,v]$ that vanishes in the prescribed sizes. Take $h$ even with $h>s^2$ and $2(h+1)>b$, choose strictly decreasing positive even integers $a_1,\ldots,a_h$ and put
\[
 A_j=(\mathrm{ad}_x)^{a_j}B,\qquad
 L=\sum_{\pi\in S_h}\mathrm{sgn}(\pi)
       \mathrm{ad}_{A_{\pi(1)}}\ldots\mathrm{ad}_{A_{\pi(h)}} B .
\]
This vanishes in each size $j\leq s$ by multilinear alternation in the $h$ matrices $A_i$, since $h>j^2$. The polynomial is self-adjoint because all the $A_i$ are self-adjoint and $h$ is even. By increasing $a_1$ we may take $l=\sum_i a_i+2(h+1)$ larger than $b$. Put $L_1=(\mathrm{ad}_x)^2L$.

Order $x$ above $u$ above $v$. The leading word of $L$ is
\[
 w=(x^{a_1}uv)\ldots(x^{a_h}uv)uv .
\]
Indeed each adjoint action is a difference of left and right multiplications. In the expansion every factor $A_i$ has leading word $x^{a_i}uv$, while $B$ has leading word $uv$. The uniquely largest product has every $A_i$ to the left of $B$ with the initial runs of $x$ in decreasing order. Thus $L$ has degree $l$. The leading word of $L_1$ is $x^2w$. For a large even integer $r$ put
\[
 H=(\mathrm{ad}_{L_1})^r L,\qquad d_0=r(l+2)+l.
\]
The leading word of $H$ is $(x^2w)^r w$. A proper suffix equal to a prefix would have to start at a later copy of $x^2w$, and then $w$ would have to be a prefix of $x^2w$, which the different initial runs exclude. Take $r$ so large that the number of occurrences of $x$ in each word of $H$ exceeds $\max(2k,2l+4)$.

We need a second polynomial, this time in $R,R'$ alone. Put $A=(R+R')/2=u^2+v^2$, and write $C_0$ for the result of replacing $x$ by $A$ in $L$. This is self-adjoint and still vanishes on all matrices of sizes at most $s$. Ordering $u$ above $v$, the same argument gives the leading word
\[
 w'=(u^{2a_1+1}v)\ldots(u^{2a_h+1}v)uv .
\]
Take $p>a_1+1$ so large that
\[
 K=C_0 A^p+A^{p-1} B C_0,\qquad m=2\deg K=2\deg C_0+4p>d_0+b .
\]
The leading words of $K^*$ and $K$ are $u^{2p}w'$ and $u^{2p-1}vw'$, respectively. Their product ends in $v$ and has a strictly longer initial run of $u$ than any later run. This gives a leading word without overlaps for $K^*K$.

With $G=P(T)+ic[T,x]$, take the family
\[
 f_\mu=G+\eta(L_1^2+L^2)+\lambda K^*K+\mu H
\]
with $\lambda,\eta>0$ and $\mu\geq0$. The pair in the statement will be $f_0,f_\mu$ with $\mu>0$. All the corrections vanish on matrices of size at most $s$. The Lie polynomials $L,L_1,H$ are unchanged by translating any letter by a scalar, since $B$ and the commutator with $x$ have this property. In $C_0$ the letter $A$ can change, but each of the $h+1$ copies of $B$ still has order 2 at every scalar point. By the choice of $h$ all corrections have order greater than $b$ there. This proves (1).

We give a sum of squares estimate for the common part. Choose $0<e<1$ and $C>0$ such that
\[
 Q(t)=P(t)-et^2-(1+c^2/e)t+C
\]
is $\geq0$ for $t\geq0$. Such $C$ exists since $k\geq2$, and the same $C$ works for $0<c\leq1$. Then $Q(T)$ is a sum of squares. Indeed $Q(t^2)$ is a univariate polynomial with $Q(t^2)\geq0$ on the line and therefore a sum of squares by factorization. Averaging at $t$ and $-t$ gives a sum of squares in $t^2$ plus $t^2$ times another such sum, and $T$ itself is a sum of squares. Put $W=\sqrt e\,T+icx/\sqrt e$. Then
\[
 C-T+G=Q(T)+W^*W+(c^2/e)(T-x^2).
\]
In particular $G\geq T-C$ at every bounded point. In the quotient by $f_0$ the element $C-T$ is a sum of squares since $-G=\eta(L_1^2+L^2)+\lambda K^*K$. This also bounds $R$ by $C$ in the sum of squares order. For the other product use
\[
 C-R'=C^{-1}\big((C-R')^2+z(C-R)z^*\big).
\]
Since $2C-S=(C-T)+(C-R')/2+(C+R)/2$, this proves the archimedean property, with a bound independent of $\lambda$.

For $f_\mu$ we first take $\eta$ small and then $\mu$ much smaller. At a bounded solution, on unit approximate eigenvectors at a spectral value of $L_1$ of modulus $\|L_1\|$, the expectation of the outer commutator in $H$ tends to zero. Consequently
\[
 \eta\|L_1\|^2\leq C,\qquad
 \eta\|L\|^2\leq C+\mu(2\sqrt{C/\eta})^r\|L\|,
\]
where the second inequality uses the first bound in estimating $\|H\|$. For $\mu\leq1$ this bounds both norms by a number $M_\eta$ independent of the solution and of $\mu$. In each term of $H$, bound the middle $r-1$ factors in norm, leaving either $L_1$ or $L$ at each end. Cauchy-Schwarz gives
\[
 |\langle H\xi,\xi\rangle|\leq
 2^r M_\eta^{r-1}\big(\|L_1\xi\|^2+\|L\xi\|^2\big).
\]
Choose $\mu$ with $\mu 2^r M_\eta^{r-1}\leq\eta$. Then the total correction to $G$ is $\geq0$ on bounded solutions and $T\leq C$. This last bound is independent of all the small parameters.

For $\mu>0$ give $x$ weight $m+1$ and the remaining letters weight $1$. Then $K^*K$ has weight $m$, and the choice of $r$ makes $H$ the highest part of $f_\mu$ for this weight. Since $H$ is a Lie polynomial with a leading word without overlaps, the associated graded algebra is the enveloping algebra of the free Lie algebra modulo the Lie relation $H$. As in Theorem \ref{realize}, the filtration by Lie factors and the Poincar\'e-Birkhoff-Witt theorem give the hypothesis of Lemma \ref{filtered}. All words $x^j$ survive in weight $(m+1)j$, so that lemma gives a faithful representation with $x$ unbounded.

We can now apply the norm approximation of Theorem \ref{radialvariant} to both equations. Indeed the corrections are polynomials in $x,R,R'$ with arbitrarily small coefficients. On the common bounded set their norms tend to zero, so taking approximate eigenvectors of $T$ gives $|P(t)|\leq C_1(\lambda+\eta+\mu)$ on the spectrum. This gives the same spectral decomposition and block estimates as before. After replacing $x,R,R'$ in the iteration by $X+Y,B_0,UB_0U^*$, the norms and Lipschitz constants of the corrections on the fixed ball are $O_c(\lambda+\eta+\mu)$. Thus first take $c$ small, then $\lambda,\eta$ small and finally $\mu$ small as above. The contraction, the strict bound after scaling the independent data and the finite dimensional approximation apply unchanged. This proves residual finite dimensionality in both cases.

For the local tests take the poles $x=\sqrt{a_j}$ with all other coordinates zero. For ordinary degree the highest term of both equations is $\lambda K^*K$ in the tangent letters $u,v$ alone. The argument in Theorem \ref{radialvariant} applies to both, keeping $c,\eta,\mu$ fixed and choosing a common sufficiently small $\lambda$ outside a countable set. In particular both quotients have the same associated graded algebra for ordinary degree. For rational $P$ take $c,\eta,\mu$ rational and $\lambda=p_0^{1-m}$ for a sufficiently large prime $p_0$. As before both equations reduce after scaling to the same model with one linear normal letter and $K^*K$ on the tangent letters.
\end{proof}

Let us vary $\mu$ alone. The behavior on invariant domains changes immediately, while the norms vary continuously. Write $\|p\|_g$ for the universal norm on the hypersurface $g=0$.

\begin{samepage}
\begin{cor}\label{deform}
For the family $f_\mu$ above we can choose $\lambda,\eta,c$ and $\mu_0>0$ so that for $0\leq\mu\leq\mu_0$ all the universal $C^*$-algebras are residually finite dimensional and
\[
 \big|\|p\|_{f_\mu}-\|p\|_{f_\nu}\big|\leq C_p\sqrt{|\mu-\nu|}
\]
for every polynomial $p$ and all $\mu,\nu$ in the interval. The same estimate holds for the suprema in each matrix size, with a constant independent of the size. These suprema converge to the universal norm uniformly on the interval. The equation is archimedean precisely at $\mu=0$. The local ideal tests hold there and outside a countable set of positive parameters.
\end{cor}
\end{samepage}

\begin{proof}
The parameter bounds in Theorem \ref{bothradial} are uniform for all sufficiently small $\lambda,\mu$. Fix a $\lambda$ giving the required ranks at $\mu=0$. As in Section 3 each controlling minor then excludes only finitely many $\mu$. The same theorem gives a faithful unbounded representation for every $\mu>0$ in the interval.

Take any bounded solution for $\mu$ and write it in terms of the data $p_j,U,w$ of Theorem \ref{radialvariant}, adding scalar summands if necessary. Denote the fixed point by $(D_\mu,Y_\mu)$ and the corresponding remaining square by $B_\mu(w,U)$. On the fixed balls the iteration has a common contraction constant less than one and is Lipschitz in $\mu$ with uniform constant. Comparing 2 fixed points as before, we see that $D_\mu,Y_\mu,B_\mu$ are uniformly Lipschitz in $(w,\mu)$ for fixed projections and unitary. By the strict bound after scaling we have
\[
 B_\nu(sw,U)\geq\big(\delta(1-s)-C|\mu-\nu|\big)1,\qquad 0\leq s\leq1,
\]
with $\delta>0$ independent of the solution and the parameters. After reducing $\mu_0$ take $s=1-(C/\delta)|\mu-\nu|$. This gives an exact solution for $\nu$ on the enlarged space. The changes in $x,y_j$ and the remaining square are $O(|\mu-\nu|)$. For $z$ we keep $U$ fixed and use $\|\sqrt A-\sqrt B\|\leq\sqrt{\|A-B\|}$ for positive operators. Telescoping products on the common bounded set gives the estimate for $p$ in one direction. Interchanging the parameters gives the assertion for the universal norms.

In finite dimension the polar isometry of $z$ extends to a unitary in the same dimension, so no extra summands are needed. The estimates are independent of dimension and give the same bound at every matrix size. For each fixed $p$ the suprema increase with size by adjoining a scalar point. They tend pointwise to the universal norm by residual finite dimensionality, hence uniformly by continuity on the compact parameter interval and Dini's theorem.
\end{proof}

We can also let the cutoff in matrix size tend to infinity, keeping $G=P(T)+ic[T,x]$ fixed.

\begin{samepage}
\begin{cor}\label{normlimit}
We can choose the pairs $f_{1s},f_{2s}$ in Theorem \ref{bothradial}, with $s=b$ tending to infinity, so that for every polynomial $p$ we have
\[
 \lim_{s\to\infty}\|p\|_{f_{1s}}=\lim_{s\to\infty}\|p\|_{f_{2s}}=\|p\|_G .
\]
Thus the $2$ behaviors on invariant domains occur with the same limiting universal norms.
\end{cor}
\end{samepage}

\begin{proof}
For both equations we have $T\leq C$ at every bounded solution, with $C$ independent of $s$. Choose the parameters in each construction so small that each correction to $G$ has norm less than $1/s$ on this fixed ball. This is possible even though the degrees increase, since at each step only finitely many polynomials are involved. Every matrix solution of $G=0$ of size at most $s$ is a solution of both equations. Theorem \ref{radialvariant} at $\lambda=0$ gives the required lower bound on both lower limits.

Conversely, at each $s$ choose a bounded solution giving the norm of $p$ up to $1/s$. In the product of the corresponding operator algebras modulo the sequences tending to zero in norm, the coordinate classes solve $G=0$. The norm of the class of $p$ is the upper limit of the norms. This gives the reverse bound.
\end{proof}

We mention that the agreement in low matrix sizes can be strengthened. In $L$ and hence also in $C_0$ one can take an even number $h>(b+1)s^2+b$ of entries. At any direct sum of matrices of sizes at most $s$, all the maps $f_\mu$ and $G$ then have identical Taylor terms through order $b$, even in directions mixing the summands. Indeed on at most $b+1$ blocks the unperturbed $A_i$ span a space of dimension at most $(b+1)s^2$. A term through order $b$ in the multilinear expansion has at least $h-b$ unperturbed entries and vanishes by alternation. In a larger direct sum, the coefficient of a given monomial of degree at most $b$ in the perturbation entries uses at most $b+1$ blocks, since only these entries move between blocks. Restriction to those blocks gives the same conclusion.

\section{Square roots with prescribed signs}

Taking a positive square root commutes with strong approximation on bounded sets. The corresponding assertion with prescribed signs is more delicate. An eigenvalue of even multiplicity can split into simple eigenvalues, and the symmetries commuting with the resulting matrix may no longer approximate the desired sign. We give an elementary way to put the eigenvalues back together using direct sums.

Here is how the arguments fit together. Write $T=z^2$, reserving the last square until the end. When $T$ is invertible we can subtract a small scalar from it. We do this on many copies to make eigenvalues coincide, and then choose the sign on each common eigenspace. When $T$ is singular the available interval of shifts can be much smaller than the errors in the approximation. We will first open a gap of order $t$ at zero and then correct the movement of the spectrum on this same scale. The correction will be needed only on sets of Lebesgue measure zero.

\begin{samepage}
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|l|}
\hline
Results & Role in the proof\\
\hline
\ref{signglue}-\ref{mixsign} & From signs of square roots to spectral measures\\
\ref{rowslack}-\ref{exactmany} & Direct matrix construction with at least 2 squares left\\
\ref{sharpdc}-\ref{obstruct} & A sharp commutator bound and a gap at zero\\
\ref{movepole}-\ref{cancel} & Prescribing the change on a compact null set\\
\ref{monster}-\ref{limitnorm} & Universal norms and the limit at coefficient zero\\
\hline
\end{tabular}
\end{center}
\end{samepage}

The direct construction in the second row is independent of the measure argument. For the latter one can pass from Lemma \ref{mixsign} directly to Section 9. We begin with the sign of a square root on a finite test space.

\begin{samepage}
\begin{lem}\label{signglue}
Let $X_1,\ldots,X_b,W$ be bounded self-adjoint operators with $W^2=T\geq0$. Suppose that $X_i,T$ are strong limits of uniformly bounded matrices $X_{in},T_n$ on finite dimensional subspaces with projections tending strongly to $1$, and $T_n\geq h_0 1$ with $h_0>0$. Allow direct sums of the following matrix points, for $0\leq u\leq h_0$,
\[
 X_{in}(u),\qquad T_n-u1,\qquad
 \max_i\|X_{in}(u)-X_{in}\|\leq\omega(u),
 \qquad \lim_{u\to0}\omega(u)=\omega(0)=0 .
\]
Then the norms of all polynomials at $X_i,W$ are bounded by the suprema at the resulting direct sums of the $X_{in}(u)$ equipped with arbitrary self-adjoint square roots of the direct sums of $T_n-u1$. The root may mix equal eigenvalues in different summands. One may also replace $-u$ throughout by $+u$, in which case $T_n\geq0$ suffices.
\end{lem}
\end{samepage}

\begin{proof}
Put $J=\operatorname{sgn}W$, taking sign $1$ on the kernel. Fix a finite dimensional $J$-invariant test space $E$, of dimension $d$, and let $V_n$ be the orthogonal projection to the matrix space restricted to $E$. Use a continuous density $w\geq0$ of integral one supported in $(0,h)$, with $0<h<h_0$. Write $T_n=\sum_j\lambda_j P_j$ with distinct eigenvalues. The matrices on $E$
\[
 G_n(s)=\sum_j w(\lambda_j-s)V_n^*P_jV_n
\]
converge for every $s$ to the compression of $w(T-s1)$ to $E$. The latter commutes with $J|_E$, which we denote again by $J$. By bounded convergence on a fixed compact interval,
\[
 \eta_n=\int_{\mathbb R}\|G_n(s)-JG_n(s)J\|\,ds\ \longrightarrow\ 0.
\]

Fix $n$. Write $\lambda_j-\lambda_1=m_j\cdot\alpha$ with $m_j\in\mathbb Z^q$ and the entries of $\alpha$ independent over $\mathbb Q$. This is possible by taking a rational basis of the span of the differences and clearing denominators. In the one eigenvalue case take $m_1=0$ and $q=1$. For a real offset $v$ and $r\in B_L=\{1,\ldots,L\}^q$, set $u_r=v+r\cdot\alpha$. Use a copy of the matrix point for $u_r$ whenever $w(u_r)>0$, and embed the original matrix space in their direct sum by
\[
 \xi\to M_v^{-1/2}\bigoplus_{r\in B_L}\sqrt{w(u_r)}\,\xi,\qquad
 M_v=\sum_{r\in B_L}w(u_r),
\]
omitting zero terms and taking only $M_v>0$. We denote this isometry by $K_v$. We may take $d$ copies of the whole construction and use the first for this embedding.

The eigenvalue $s=\lambda_1-v-r\cdot\alpha$ receives exactly the contributions from $P_j$ in the copies $r+m_j\in B_L$, allowing now $r$ in the union of the translated boxes $B_L-m_j$. Write $D_r$ for the projection of $\sqrt{M_v}K_vV_n$ to that eigenspace and $G_r=D_r^*D_r$. Thus $G_r=G_n(s)$ if all the translates $r+m_j$ belong to the box, with the missing terms omitted otherwise. On each nonempty eigenspace write $D_r=U_r\sqrt{G_r}$, extending the polar isometry to an isometry on $E$ by the extra copies. Choose the symmetry $Q_r$ there equal to $U_r J U_r^*$ on the range and the identity on its complement. We have
\[
 \|Q_rD_r-D_rJ\|^2
 \leq\|\sqrt{G_r}-\sqrt{JG_rJ}\|^2
 \leq\|G_r-JG_rJ\|,
\]
by operator monotonicity of the square root. Put $Q=\bigoplus Q_r$. For the interior indices, integration of the last bound in $v$ gives $\eta_n$ per index. For every other index it gives at most $2d$ since $\int Tr(G_r)\,dv\leq d$. There are $O_n(L^{q-1})$ such boundary indices. Since $\int M_v\,dv=L^q$, some $v$ with $M_v>0$ satisfies
\[
 \|QK_vV_n-K_vV_nJ\|^2\leq \eta_n+O_{n,d}(1/L).
\]
Here we used orthogonality of the eigenspaces before averaging in $v$.

If $T'$ is the direct sum of the shifted matrices, $Q\sqrt{T'}$ is now an exact self-adjoint square root. The isometry $K_v$ intertwines the original matrices $X_{in},\sqrt{T_n}$ with the new ones $X'_i,\sqrt{T'}$ up to errors bounded by $\sup_{0\leq u\leq h}\omega(u)$ and $\sqrt h$. Choose $h$ small, then $n$ large, then $L$ large. Strong convergence and the preceding estimate give approximation of $X_i$ and $W=\sqrt T J$ on $E$ under the asymptotically isometric maps $K_vV_n$. Taking $E$ to contain a test vector and its images by all words up to the desired degree, together with their images by $J$, gives the assertion by multiplication. For the other sign use $w(s-\lambda_j)$ and reverse the signs of the shifts.
\end{proof}

A matrix amplification is allowed in this lemma. More precisely, the $X_{in}(u)$ may act on a fixed number of copies of the matrix space, provided they are uniformly bounded on the full amplification and are uniformly close on the first copy to $X_{in}$ there, with error at most $\omega(u)$, and the new positive matrix is a direct sum of identical copies of $T_n-u1$. The same proof uses the first copy in the embedding and all copies for taking the root.

We return to the 2 concentric spheres. In 3 self-adjoint coordinates put
\[
 c=5/2,\qquad a=3/2,\qquad L_x(y)=\lambda[x,[x^2,y]],\qquad \lambda\in\mathbb R-\{0\}.
\]
Thus the equation of Proposition \ref{twospheres} for radii $1,2$ is equivalent to
\[
 W^2=a^2-L_x(y),\qquad z^2=c+W-x^2-y^2,
 \qquad W=x^2+y^2+z^2-c.
\]
We have to choose signs for 2 square roots. For the first we will retain a finite part of the negative spectral space and then correct the resulting error by adding one more matrix block.

\begin{samepage}
\begin{thm}\label{exactradial}
For a bounded solution of the $2$ sphere equation above, the norm of every polynomial is bounded by the supremum of its norms on matrix solutions if either of the following conditions holds.
\begin{enumerate}
\item $z$ is invertible.
\item $z\geq0$ or $z\leq0$, and the spectrum of $W$ misses $(-a^2/c,0)$.
\end{enumerate}
For $\lambda=1$ the universal $C^*$-algebra with the additional bounds $\|x\|\leq b$ and $z\geq0$ is residually finite dimensional for every $0<b\leq1/3$. The matrices then satisfy the same bounds.
\end{thm}
\end{samepage}

\begin{proof}
Put $J=\operatorname{sgn}W$, with sign $1$ at zero. For $0<s<1$ write
\[
 A_s=(1-s^4)a^2+s^4W^2,\qquad T_s=c+J\sqrt{A_s}-s^2(x^2+y^2).
\]
We first show that $T_s$ is strictly positive for $s$ sufficiently close to $1$, in all 3 cases. If $z^2\geq\delta1$ with $\delta>0$ we have $T_s\geq(\delta/2)1$ by norm continuity at $1$. In the second case subtract $s^2 z^2$ from $T_s$. On the part of the spectrum where $W\geq0$ the difference is at least $(1-s^2)c$. On writing $W=-q$ with $q\geq a^2/c$, it is also strictly positive since
\[
 \big((1-s^2)c+s^2q\big)^2-\big((1-s^4)a^2+s^4q^2\big)
 =(1-s^2)\big((1-s^2)(c^2-a^2)+2s^2(cq-a^2)\big).
\]
For the last assertion,
\[
 \|y\|^2\leq c+\|W\|\leq c+\sqrt{a^2+4\|y\|/27}
\]
implies $\|y\|\leq3$. Hence $\|L_x(y)\|\leq4/9$ and $|W|\geq\sqrt{a^2-4/9}>a^2/c$, bringing us back to the second case.

Fix such an $s$. We claim that $sx,sy,J\sqrt{A_s}$ are strong limits of uniformly bounded self-adjoint matrices $X,Y,V$ on increasing finite dimensional spaces, with
\[
 A=a^2-L_X(Y)\geq\eta_s1,\qquad
 \|V^2-A\|\to0,\qquad c+V-X^2-Y^2\geq\gamma_s1
\]
for some $\eta_s,\gamma_s>0$. In the first case $\gamma_s$ can be taken independent of $s$ near $1$. We work on the separable reducing space generated by a test vector under the original coordinates.

For this purpose choose finite rank projections $P_n$ with
\[
 P_n\leq 1_{(-\infty,0)}(W),\qquad
 P_n\to 1_{(-\infty,0)}(W)\ \text{strongly},\qquad
 \|[P_n,W]\|\to0 .
\]
Indeed split the negative spectrum into intervals of length at most $1/n$, and in each spectral space take the span of the projections of the first $n$ vectors of a dense sequence. Apply Lemma \ref{cutoff} to $x,y,W,J$ with a starting space containing these vectors, the range of $P_n$ and the preceding finite space, with the length tending to infinity. Write $D_n$ for the contraction and take
\[
 X=sD_n x D_n,\qquad Y=sD_n y D_n,\qquad J_n=1-2P_n,\qquad
 A'=(A+J_n A J_n)/2,\qquad V=J_n\sqrt{A'}.
\]
We justify positivity below for large $n$. For the moment these formulas act on the full space. The finite word space containing the ranges of $D_n,P_n$ reduces $X,Y,J_n$ and hence all matrices so defined.

Work modulo sequences converging to zero in norm. The image $D$ of the $D_n$ commutes with $x,y,W,J$. The image $P$ of the $P_n$ commutes with $W$ and $DP=P$. Thus in this quotient
\[
 A=(1-s^4D^8)a^2+s^4 D^8 W^2=A',\qquad
 V=(1-2P)\sqrt A.
\]
In particular $A\geq(1-s^4)a^2$ there and $V^2=A$. To check the last inequality in the claim use the central element $D$ in the algebra generated by $D,P,x,y,W,J$. In an irreducible representation $D$ is a scalar. If this scalar is $1$, we have $V\geq J\sqrt{A_s}$ since $P\leq(1-J)/2$, and the bound follows from $T_s>0$. If it is less than $1$, we have $P=0$. Writing $t=sD^2$ we get
\[
 c+\sqrt{(1-t^4)a^2+t^4W^2}-t^2(x^2+y^2)
 \ \geq\ c(1-t^2)+t^2 z^2 .
\]
Here we used $|W|\geq W$. The last quantity is at least $c(1-s^2)$ and in the first case at least $\min(c,\delta)$. These estimates have uniform positive margins for each fixed $s$. Returning to the finite spaces gives the claim, after reducing the margins and discarding finitely many indices. Strong convergence follows by functional calculus.

We next make $V^2=A$ exact. We have $\|x\|\leq2$, since on unit approximate eigenvectors at a spectral value of modulus $\|x\|$ the expectation of the outer commutator tends to zero, giving limiting squared norm $a^2$ for the image under $W$ and therefore $\|x\|^2\leq c+a$. In the first case this improves to $\|x\|^2\leq c+a-\delta$. Choose a scalar $d$ with $s\|x\|<d<2$. In the first case take $d$ fixed between $\|x\|$ and $2$. In the case with bound $b$ take $d=b$ instead. Thus $d-\|X\|$ has a positive lower bound for fixed $s$. Since $A$ is uniformly positive and $V^2-A\to0$, we can choose $\tau\leq1$ tending to $1$ with $B=(A-\tau^2 V^2)^{1/2}$ well defined and tending to zero. On 2 copies take
\[
 \widetilde X=\begin{pmatrix}X&0\\0&d\end{pmatrix},\qquad
 \widetilde V=\begin{pmatrix}\tau V&B\\ B&\sqrt{a^2-B^2}\end{pmatrix},\qquad
 \widetilde Y=\begin{pmatrix}Y&F\\F^*&0\end{pmatrix}.
\]
The 2 diagonal entries of $\widetilde V^2$ are exactly $A,a^2$. Choose $F$ by
\[
 \lambda(X-d)^2(X+d)F=-\tau VB-B\sqrt{a^2-B^2}.
\]
The inverse on the left is uniformly bounded for fixed $s$, so $F\to0$. This gives $\widetilde V^2=a^2-L_{\widetilde X}(\widetilde Y)$ exactly. Also
\[
 \widetilde T=c+\widetilde V-\widetilde X^2-\widetilde Y^2
\]
is uniformly strictly positive for large indices, by comparison with the direct sum of $c+V-X^2-Y^2$ and $c+a-d^2$. In the first case both lower bounds stay positive uniformly as $s\to1$.

On the first copy we have strong approximation of $sx,sy,J\sqrt{A_s},T_s$. The second copies can be embedded orthogonally to the first finite spaces inside the fixed infinite dimensional space. In finite dimension the original solution already suffices. By a diagonal choice with $s\to1$ we get strong approximation of $x,y,W,z^2$. If $z$ has fixed sign we take that sign times $\sqrt{\widetilde T}$, proving the assertion including the bound on $x$ when imposed.

In the first case we have a uniform positive lower bound on $\widetilde T$ along the diagonal sequence, and can arrange the sign by Lemma \ref{signglue}. Set
\[
 U=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 R=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Replace $\widetilde X,\widetilde Y,\widetilde V$ respectively by
\[
 \widetilde X\otimes U,\qquad
 \widetilde Y\otimes U+\sqrt u\,1\otimes R,\qquad
 \widetilde V\otimes1 .
\]
The double commutator is unchanged up to amplification, while the remaining square becomes $(\widetilde T-u1)\otimes1$. This gives the required shifts and proves the assertion.
\end{proof}

The same argument covers a further case of (2). Keep the spectral assumption on $W$ and suppose there is a symmetry $K$ commuting with $W$ such that $z=K|z|$. Then $K$ commutes with $x^2+y^2=c+W-z^2$, hence with $T_s$. For each fixed $s<1$ sufficiently close to $1$, apply Lemma \ref{signglue} to $K\sqrt{T_s}$, using the positive lower bound at this fixed $s$. This gives the matrix norm bound at $sx,sy,K\sqrt{T_s}$. Only now let $s$ tend to $1$. This order of limits avoids any uniform invertibility assumption on $z$.

For instance both signs of the radial variable can occur in an irreducible point covered by the first assertion. Let
\[
 H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 K=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad x=t(1+H),\qquad y=tK
\]
with small $t>0$. We have $L_x(y)=8\lambda t^3 y$. Set $W=K\sqrt{a^2-L_x(y)}$, which has one eigenvalue of each sign. Since $c>a$, the remaining square $c+W-x^2-y^2$ is strictly positive and one may take either sign on each of its 2 spectral spaces. The matrices $x,y$ already generate the full matrix algebra.

We shall need a version in which the interval of shifts shrinks to zero. Allow extra coordinates $u_i$ besides $x,y,z$, writing
\[
 D=x^2+y^2+\sum_i u_i^2,\qquad T=z^2=c+W-D,\qquad W^2=a^2-L_x(y).
\]
Call $x,y,u_i,W$ with these relations and $T\geq0$ unsigned data. The missing coordinate can be any self-adjoint square root of $T$. Theorem \ref{exactradial} applies when $T$ is invertible. Indeed include the $u_i$ in the cutoffs, compress them with the same factor $s$, use zero on the correcting copy and tensor them with $1$ in the last step. All the inequalities use $D$ in place of $x^2+y^2$, and the only correction to the double commutator is still in $y$.

\begin{samepage}
\begin{lem}\label{mixsign}
Fix a bounded solution, put $J_0=\operatorname{sgn}z$ with sign $1$ at zero, and let $E$ be a finite dimensional $J_0$-invariant test space. Consider uniformly bounded unsigned data on larger spaces approaching the original data in norm on the original summand as $t\downarrow0$, with remaining squares $T(t)\geq 2\gamma t1$ for some $\gamma>0$. For a continuous probability density $w$ supported in $(0,\gamma)$ put
\[
 G_t(v)=\left[t^{-1}w((T(t)-v)/t)\right]_E ,
\]
where the brackets denote compression. Suppose that for every $E$ and every tolerance we can choose such data and $w$ so that finite convex combinations of $G_t-J_0G_tJ_0$ have $L^1$ norm below the tolerance for arbitrarily small parameters. Then all polynomial norms at the solution are bounded by their matrix suprema.
\end{lem}
\end{samepage}

\begin{proof}
For weights $\theta_i$ at $t_i$, take the direct sum of spaces of square integrable functions of $b\in(0,\gamma t_i)$ with values in the enlarged spaces, amplified by the 2 matrices $U,R$ of Theorem \ref{exactradial}. At $b$ make the same change $x\to x\otimes U$, $y\to y\otimes U+\sqrt b\,1\otimes R$, leaving the other data tensored with $1$. Thus the remaining square $A$ acts by $(T(t_i)-b)\otimes1$ and is invertible. Embed the original space isometrically by
\[
 V\xi=\bigoplus_i\sqrt{\theta_i t_i^{-1}w(b/t_i)}\,\xi\otimes e_1 .
\]
This intertwines the coordinates other than $z$, and also the positive square roots, up to errors tending to zero with $\max_i t_i$. For the roots this follows by uniform polynomial approximation. The compression of the spectral measure of $A$ by $V|_E$ has density $G=\sum_i\theta_i G_{t_i}$ by integration in $b$.

On the closed span of $f(A)V\xi$ for $\xi\in E$ and bounded Borel $f$ the map
\[
 f(A)V\xi\ \longrightarrow\ f(v)\sqrt{G(v)}\,\xi
\]
is an isometry onto a reducing subspace of multiplication by $v$ on $L^2(\mathbb R,E)$. The range consists of functions valued in $\operatorname{ran} G(v)$ almost everywhere, as one sees by testing orthogonality. Take $\dim E$ additional copies of the data. In each copy use the same description of this subspace. Wherever $G(v)\ne0$ the sum of the fiber spaces now admits an isometry $U_v$ from $E$ extending the inclusion of $\operatorname{ran}G(v)$ into the first copy. The extension can be made measurable by Gram-Schmidt applied in order to the projections of a fixed basis. Take the symmetry equal to $U_vJ_0U_v^*$ on $U_v E$ and $1$ on its complement. Use the identity on the remaining reducing spaces. The resulting symmetry $Q$ commutes with $A$ and satisfies
\[
 \|(QV-VJ_0)|_E\|^2
 \leq\int\|\sqrt{G(v)}-\sqrt{J_0G(v)J_0}\|^2\,dv
 \leq\int\|G(v)-J_0G(v)J_0\|\,dv .
\]
Thus $\sqrt A Q$ approximates $z$ on the test vectors. Taking $E$ to contain the required word vectors and their images by $J_0$, the assertion follows from the invertible case applied to this bounded solution for each fixed finite combination.
\end{proof}

Before dealing with the sign in full generality we give a different finite matrix construction when at least 2 squares remain. This gives explicit control of the number of copies needed after a cutoff, without any spectral averaging.

\begin{samepage}
\begin{lem}\label{rowslack}
Let $Z_1,\ldots,Z_n$ be self-adjoint on a finite dimensional space $E$, with $n\geq2$, and let $D>0$ on $E$. Put $B_i=D^{-1/2}Z_iD^{1/2}$. There are self-adjoint $\widehat Z_i$ on $E\oplus E^n$, with upper left corners $Z_i$, such that
\[
 \sum_i\widehat Z_i^2=
 \begin{pmatrix}\sum_iZ_i^2+D&0\\0&G\end{pmatrix},\qquad
 0\leq G\leq
 \left(\frac{\|D\|}{n}+\frac{n}{(n-1)^2}
 \left\|\sum_i B_iB_i^*\right\|\right)1.
\]
The sum of the squared norms of the lower left corners on $\xi\in E$ is $\langle D\xi,\xi\rangle$.
\end{lem}
\end{samepage}

\begin{proof}
Write $P_i:E^n\to E$ for coordinate projection and put
\[
 L_i=(D/n)^{1/2}P_i,\qquad
 \widehat Z_i=\begin{pmatrix}Z_i&L_i\\L_i^*&C_i\end{pmatrix}.
\]
Choose $C_i$ with entries $-B_j/(n-1)$ in positions $ij$ for $j\ne i$, their adjoints in positions $ji$ and zero elsewhere. Then $\sum_i L_iL_i^*=D$ and $\sum_i(Z_iL_i+L_i C_i)=0$. Thus $G$ is the sum of $\mathrm{diag}(D,\ldots,D)/n$ and $\sum_i C_i^2$. With $b=\|\sum_j B_jB_j^*\|$ we have
\[
 (n-1)^2\sum_i\|C_i w\|^2
 =\sum_i\left\|\sum_{j\ne i}B_j w_j\right\|^2+
 \sum_i\sum_{j\ne i}\|B_j^* w_i\|^2
 \leq (n-1)b\|w\|^2+b\|w\|^2 .
\]
Indeed the row with entries $B_j$ has squared norm $b$, and each $w_j$ occurs in $n-1$ of the truncated rows. This proves the assertions.
\end{proof}

For 2 squares the constant in this estimate is too large. We can do better when the defect is proportional, up to a small error, to an operator with spectrum in $\{1,4\}$. In the following construction we use the row estimate on the trace part of a matrix of vectors and the column estimate on its traceless part.

\begin{samepage}
\begin{lem}\label{rowslacktwo}
Let $A_0=e_1+4e_2$ with $e_1,e_2$ complementary projections, and let $Z_1,Z_2$ be self-adjoint with $Z_1^2+Z_2^2\leq A_0$. Write $B_j^0=A_0^{-1/2}Z_jA_0^{1/2}$. There exist self-adjoint $2$ by $2$ operator matrices $C_i^0$ satisfying
\[
 \sum_i P_i C_i^0=-\sum_j B_j^0 P_j,\qquad
 \sum_i(C_i^0)^2\leq3\,1 .
\]
They can be chosen linear in $Z_1,Z_2$ for fixed projections.
\end{lem}
\end{samepage}

\begin{proof}
Put $d_1=1,d_2=4$ and take
\[
 p=\begin{pmatrix}1/3&7/6\\-1/3&1/3\end{pmatrix},\qquad
 2p_{ab}+p_{ba}=\sqrt{d_b/d_a}.
\]
Define the entries of $C_i^0$ by
\[
 -e_a(C_i^0)_{jl}e_b
 =e_a\big(p_{ab}\delta_{ij} Z_l+p_{ba}\delta_{il} Z_j\big)e_b .
\]
These matrices are self-adjoint. Setting $j=i$ and summing over $i$ gives the required row identity.

For $w=(w_1,w_2)$ let $w_b'=(e_bw_1,e_bw_2)$ and form the $2$ by $2$ matrices of vectors $M_{ab}=(e_aZ_je_bw_l)_{jl}$. Use the sum of the squared vector norms for the squared norm of such a matrix. We have
\[
 \sum_a\|M_{ab}\|^2\leq d_b\|w_b'\|^2 .
\]
The output matrix $(-e_a(C_i^0w)_j)_{ij}$ is
\[
 \sum_b\big(p_{ab}Tr(M_{ab})1+p_{ba}M_{ab}^t\big).
\]
Split this orthogonally into its scalar and traceless parts. The scalar part has squared norm $\|\sum_j e_a B_j^0 w_j\|^2/2$. Summing over $a$, this gives at most $\sum_b d_b\|w_b'\|^2/2$, because the row with entries $A_0^{-1/2}Z_j$ is contractive.

For the traceless part put $h_1=5/2,h_2=1/4$. The weighted sums for the rows of $p^t$ are
\[
 \sum_b p_{b1}^2/h_b=22/45,\qquad
 \sum_b p_{b2}^2/h_b=89/90 .
\]
Both are below $1$. Thus with $M_{ab}'$ denoting the traceless part of $M_{ab}$, weighted Cauchy-Schwarz gives
\[
 \sum_a\left\|\sum_b p_{ba}(M_{ab}')^t\right\|^2
 \leq\sum_{ab}h_b\|M_{ab}\|^2\leq\sum_b d_b h_b\|w_b'\|^2 .
\]
Adding the scalar bound gives $3\|w\|^2$ since $d_b(1/2+h_b)=3$ for both $b$.
\end{proof}

For $n=2$ we can therefore modify Lemma \ref{rowslack} using any such $A_0$. Take $C_i^0$ as above and add to it the off-diagonal matrix from the proof of Lemma \ref{rowslack} formed with $B_j-B_j^0$ in place of $B_j$. This gives the required row identity exactly, hence the same formula for $G$. The construction makes sense without any bound on $Z_1^2+Z_2^2$. We use the bound only to estimate the result, allowing also a common rescaling of the $Z_j$ by linearity.

We apply the construction to the original equation of the 2 spheres, without changing its ordering.

\begin{samepage}
\begin{thm}\label{exactmany}
For $0<|\lambda|\leq10^{-3}$ and all $n\geq2$, the compact free hypersurface
\[
 (S-1)(S-4)+\lambda[x,[x^2,y]]=0,\qquad S=x^2+y^2+\sum_{j=1}^n z_j^2
\]
has residually finite dimensional universal $C^*$-algebra. In particular matrices recover every universal polynomial norm in at least $4$ real coordinates.
\end{thm}
\end{samepage}

\begin{proof}
Use $a=3/2$, $c=5/2$, $W=S-c$ and $J=\operatorname{sgn}W$ as before. We first record uniform estimates. For any bounded point,
\[
 \|W^2-a^2\|\leq4|\lambda|\|S\|^2,\qquad
 \|S\|\leq c+a+2\sqrt{|\lambda|}\|S\|.
\]
Write $A_0=c+aJ$, $w=|W|$ and put, for $0\leq t<1$,
\[
 H_t=\sqrt{(1-t^4)a^2+t^4w^2},\qquad S_t=c+JH_t,\qquad
 D_t=S_t-t^2 S,\qquad E_t=\frac{D_t}{1-t^2}.
\]
For the indicated range of $\lambda$ we obtain
\[
 \|S\|\leq4/0.936<4.28,\qquad
 \|W^2-a^2\|\leq4\cdot10^{-3}\cdot4.28^2<0.074,\qquad w\geq1.475 .
\]
Thus $\|S-A_0\|=\|w-a\|\leq0.074/2.95$. Rationalizing $H_t-((1-t^2)a+t^2w)$ gives the exact identity
\[
 E_t-A_0=\frac{-2at^2(S-A_0)}{H_t+(1-t^2)a+t^2w}.
\]
All factors are functions of $W$. As the denominator is at least $2.95$, we obtain $\|E_t-A_0\|\leq3\cdot0.074/2.95^2<0.026$. Hence
\[
 0.974\leq E_t\leq4.026,\qquad S\leq1.026A_0\leq1.054 E_t .
\]
In particular $D_t\geq0.974(1-t^2)1$. It is this uniform lower bound which will allow us to complete the remaining squares.

Fix a unit test vector and $0<s<1$. Use finite rank cutoffs $Q_l$ of Lemma \ref{cutoff} for $x,y,z_j$, keeping the full sign $J$ on each finite space. To do so start with the span of the test vector and its image under $J$. At each step take the span of the previous space and its images under the coordinates, then add its image under $J$. These spaces are $J$-invariant, and the tridiagonal proof still applies. Restrict to their closed union. Take
\[
 X=sQ_l x Q_l,\quad Y=sQ_l y Q_l,\quad Z_j=sQ_l z_j Q_l,\quad
 A=a^2-L_X(Y),\quad V=J\sqrt{(A+JAJ)/2}.
\]
As in Theorem \ref{exactradial} use the quotient by sequences tending to zero in norm. In the algebra generated by the constant coordinates, $J$ and the class $Q$ of the cutoffs, $Q$ is central. In an irreducible representation, writing $t=sQ^2\in[0,s]$, the above operators become $tx,ty,tz_j$ and
\[
 A=(1-t^4)a^2+t^4W^2,\qquad c+V=S_t .
\]
Thus $A$ is uniformly positive for large $l$, justifying the square root, and $V^2-A\to0$ in norm. The defect $D=c+V-X^2-Y^2-\sum_j Z_j^2$ becomes $D_t$ in this representation. It is uniformly strictly positive for fixed $s$ and large $l$.

We need the bound on $G$ in Lemma \ref{rowslack} separately at each value of $t$. Use its explicit formula
\[
 G=\mathrm{diag}(D,\ldots,D)/n+\sum_i C_i^2 .
\]
The formula passes to the quotient, including the inverse square roots of $D$ since $s<1$. In the representation at $t$ we have $B_j=E_t^{-1/2}t z_jE_t^{1/2}$. The inequalities $\sum_j z_j^2\leq S\leq1.054 E_t$ give
\[
 \left\|\sum_j B_jB_j^*\right\|\leq4.026\cdot1.054t^2 .
\]
For $n\geq3$ Lemma \ref{rowslack} therefore bounds $\|G\|$ by
\[
 4.026\cdot1.054\left(\frac{1-t^2}{n}+\frac{n}{(n-1)^2}t^2\right)
 \leq4.026\cdot1.054\cdot3/4<3.2 .
\]

For $n=2$ use the modified construction with $A_0=c+aJ$. Let $\beta_j=B_j-B_j^0$ at $Z_j=tz_j$. On $[0.974,4.026]$ the derivatives of the square root and inverse square root have absolute values at most $0.53$. Changing the inverse square root first and then the square root, we obtain
\[
 \|\beta_j\|\leq0.53\cdot0.026\cdot2.07(2.01+1)t\leq0.086t
\]
since $\|z_j\|\leq\sqrt{4.28}$ and $\|E_t^{1/2}\|\leq\sqrt{4.026}$. The correcting matrices are
\[
 J_1=-\begin{pmatrix}0&\beta_2\\\beta_2^*&0\end{pmatrix},\qquad
 J_2=-\begin{pmatrix}0&\beta_1^*\\\beta_1&0\end{pmatrix}.
\]
Thus $\|J_1\|=\|\beta_2\|$ and $\|J_2\|=\|\beta_1\|$, giving a column norm at most $\sqrt2\cdot0.086t\leq0.122t$. Applying Lemma \ref{rowslacktwo} with the common rescaling from $S\leq1.026A_0$ and using the triangle inequality for columns now gives
\[
 \|G\|\leq\frac{4.026}{2}(1-t^2)+
 \left(\sqrt{1.026\cdot3}+0.122\right)^2 t^2<3.6 .
\]
Thus $\|G\|<4$ with a uniform margin in every representation at $t$. The strict inequality holds for large $l$ and persists on the finite spaces, which reduce all the data used in the formula.

As before $\|x\|\leq2$. On these finite spaces use the correction on 2 copies from the proof of Theorem \ref{exactradial} with $2s<d<2$ and extend $Z_j$ by zero on the additional copy. This gives
$\widetilde V^2=a^2-L_{\widetilde X}(\widetilde Y)$ exactly. The new defect differs in norm by $o(1)$ from $D\oplus(4-d^2)1$ at fixed $s$. Thus it is strictly positive and the corresponding $G$ still has norm less than $4$. In the formula for 2 squares extend $A_0$ by $4$ on the additional copy. Indeed for the direct sum the additional block of $G$ is just $(4-d^2)1/n$, and the formula for $G$ is uniformly norm continuous here by the fixed lower bound on the defect.

Use Lemma \ref{rowslack} with this corrected defect. Keep $\widetilde X,\widetilde Y$ on the first summand and use $\sqrt{4-G},0$ on the auxiliary summand. The sum of all the squares is now $(c+\widetilde V)\oplus4$, while the double commutator is $L_{\widetilde X}(\widetilde Y)\oplus0$ including the coefficient. Thus we have exact matrix points.

For fixed $s$, the uncorrected operators converge strongly to $sx,sy,sz_j,S_s-c$ and the defect to $D_s$. The first correction tends to zero in norm on the original summand. On vectors of that summand the squared errors from the new lower left corners sum to the expectation of the corrected defect. Since $\|D_s\|\to0$ as $s$ increases to $1$, we obtain approximation of the original generators on any prescribed finite family of vectors by first taking $s$ close to $1$ and then $l$ large. Take this family to contain the test vector and its images by words through the desired degree. Uniform boundedness gives the approximation for polynomials by multiplication. This proves the norm assertion.
\end{proof}

\section{The double commutator spheres}

We return to the equation
\[
 (S-1)(S-4)+\lambda[x,[x^2,y]]=0,\qquad
 S=x^2+y^2+z^2+\sum_i u_i^2 .
\]
Our main case is that of $3$ coordinates, when the sum over $i$ is empty. Recall the notation
\[
 c=5/2,\quad a=3/2,\quad W=S-c,\quad D=S-z^2,\quad
 L_x(y)=\lambda[x,[x^2,y]].
\]
We have to choose signs in $W^2=a^2-L_x(y)$ and $T=z^2=c+W-D$. By unsigned data we mean $x,y,u_i,W$ satisfying the first equation with $T\geq0$. The norms at points with invertible $T$ are recovered by matrices, by Theorem \ref{exactradial} and the observation before Lemma \ref{mixsign}.

There are 2 difficulties. Contracting $x,y,u_i$ need not leave a positive square. Even after opening a gap of order $t$ at zero, we have to arrange the signs on the same scale $t$. We use different auxiliary spaces for the 2 steps. We start with an estimate for the commutator itself.

\begin{samepage}
\begin{thm}\label{sharpdc}
For self-adjoint operators $X,Y$ with $X^2+Y^2\leq1$ we have
\[
 \big\|[X,[X^2,Y]]\big\|\leq\frac{2}{3\sqrt3}.
\]
The bound is sharp in size $2$. If either endpoint of this spectral interval is an eigenvalue, the pair has a common reducing subspace of dimension $2$ on which the bound is attained.
\end{thm}
\end{samepage}

\begin{proof}
Put $R=X^2$, $A=12R-1$, $B=3-4R$ and
\[
 (F_1,F_2)=(2XA,A),\qquad (G_1,G_2)=(B,-2XB).
\]
With $K=[X,[X^2,Y]]$ we have the certificate
\[
 \begin{split}
 256-384\sqrt3 K={}&A^2B^2+4\sum_i F_i(1-R-Y^2)F_i\\
 &+\sum_i (2YF_i-3\sqrt3G_i)^*(2YF_i-3\sqrt3G_i).
 \end{split}
\]
Indeed $\sum_i(F_iYG_i+G_iYF_i)=64K$ by expansion, and the terms without $Y$ give
\[
 A^2B^2+(1+4R)\big(4(1-R)A^2+27B^2\big)=256 .
\]
Replacing $Y$ by $-Y$ gives the other inequality. For sharpness take
\[
 X=\frac{\sqrt3}{6}\begin{pmatrix}3&0\\0&-1\end{pmatrix},\qquad
 Y=\frac12\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
We have $X^2+Y^2=\mathrm{diag}(1,1/3)$ and $K=4Y/(3\sqrt3)$.

Suppose now that $K\xi=2\xi/(3\sqrt3)$ with $\xi\ne0$. Since $AB\xi=0$ we have $\xi=\eta+\nu$ with $R\eta=3\eta/4$ and $R\nu=\nu/12$. Since $A\xi=8\eta$ and $B\xi=8\nu/3$, the last 2 squares give
\[
 Y\eta=-\sqrt3 X\nu,\qquad YX\eta=\frac{\sqrt3}{4}\nu .
\]
The defect $1-R-Y^2$ kills $\eta$ and $X\eta$, so $Y^2$ equals $1/4$ on their span. In particular $\eta\ne0$. Take a nonzero component $\eta_\sigma$ of $\eta$ at $X=\sigma\sqrt3/2$, $\sigma=\pm1$. Since $\eta_\sigma=\eta/2+\sigma X\eta/\sqrt3$, the displayed relations give
\[
 Y\eta_\sigma=-\frac{\sqrt3}{2}X\nu+\frac{\sigma}{4}\nu,\qquad
 XY\eta_\sigma=-\frac{\sigma}{2\sqrt3}Y\eta_\sigma .
\]
Thus $\eta_\sigma,2Y\eta_\sigma$ are orthogonal of equal norm and span the desired copy of the example, up to changing the sign of $X$. Replacing $Y$ by $-Y$ treats the other endpoint.
\end{proof}

To open a gap at zero we will use different arguments in the 2 ranges of coefficients
\[
 \Lambda=\{\lambda\in\mathbb R:0<|\lambda|\leq1/5\ \text{or}\ |\lambda|\geq4/5\}.
\]
Fix $\lambda\in\Lambda$. All unsigned data are uniformly bounded. Indeed $\|x\|\leq2$ as before, and $\|L_x(y)\|\leq16|\lambda|\|y\|$ by centering $x^2$ at $2$. Thus $\|y\|^2\leq c+\sqrt{a^2+16|\lambda|\|y\|}$, giving the result. Write $M$ for the supremum of $\|T\|$ over all unsigned data in our dimension. We have $4\leq M<\infty$.

\begin{samepage}
\begin{lem}\label{opengap}
Let $K\subset(0,M)$ be a compact set of Lebesgue measure zero. For $s=\sqrt{1-t}$ we can enlarge the data with $sx,sy,su_i$ as direct summands of the respective coordinates. The new radial variable tends to $W$ on the original space and the remaining square has the form
\[
 T(t)=\begin{pmatrix}T+t A_t&\sqrt t\,B_t\\ \sqrt t\,B_t^*&C_t\end{pmatrix}
 \geq 4\gamma t1 .
\]
Here $\gamma>0$, the $3$ coefficients have norm limits $A,B,C$ as $t\downarrow0$, and $C$ is strictly positive with finite spectrum disjoint from $K\cup\{M\}$. An empty auxiliary summand is allowed.
\end{lem}
\end{samepage}

\begin{proof}
Write $L=L_x(y)=a^2-W^2$. The new radial square on the original summand must be $a^2-s^4L$. When $W$ is invertible the usual signed root gives
\[
 c+\operatorname{sgn}(W)\sqrt{a^2-s^4L}-(1-t)D
 =(1-t)T+t(c+a^2W^{-1})+O(t^2)
\]
by differentiation. The expansion of the terms involving $W$ is uniform away from zero. Thus we can always use this choice on the spectral region $W<-1$ or $W>1/10000$, since there $c+a^2W^{-1}\geq1/4$. Here and below we estimate the difference from $(1-t)T$ by functional calculus of $W$, without requiring $D$ to reduce the spectral regions.

Suppose first that $|\lambda|\leq1/5$. Write $b=\|S\|$, $R=x^2$. We have $b>0$. By Theorem \ref{sharpdc} applied after division by $\sqrt b$,
\[
 \|L\|\leq\frac{2b^2}{15\sqrt3}.
\]
For $b\geq4$ the left hand side is at least $(b-1)(b-4)$. Comparing these expressions gives $b<9/2$, since $(b-1)(b-4)/b^2$ is increasing for $b\geq4$.

We need a better estimate on vectors where $S$ is small. Put $E=R-5/3$. For a unit vector $\xi$ write $\langle A\rangle=\langle A\xi,\xi\rangle$. Expanding the double commutator as $xEy-xyE$ plus its adjoint gives
\[
 \begin{split}
 |\langle [x,[x^2,y]]\rangle|
 &\leq 3\|y\xi\|^2+\frac13\|xE\xi\|^2+
 \frac54\|yx\xi\|^2+\frac45\|E\xi\|^2\\
 &\leq 3\langle S\rangle+\langle P(R)\rangle ,
 \end{split}
\]
where we used $y^2\leq S-R\leq9/2-R$ and
\[
 P(r)=\left(\frac r3+\frac45\right)(r-5/3)^2+\frac54r(9/2-r)-3r .
\]
Since $\|x\|\leq2$, we can use the identity
\[
 \frac{12}{5}-P(r)
 =\frac{4-r}{3}(r-1/3)^2+\frac{6r^2+45r+32}{1080}\geq\frac4{135}
 \qquad(0\leq r\leq4).
\]
On approximate unit eigenvectors of $W$ at $-q$ with $0\leq q\leq1$, the equation $L=a^2-W^2$ therefore gives
\[
 a^2-q^2\leq\frac15\left(3(c-q)+\frac{12}{5}-\frac4{135}\right),
 \qquad (q-9/10)(q+3/10)\geq\frac4{675}.
\]
In particular $q>0.904$. Also $\|L\|<a^2$, so $W$ is invertible. We obtain $c+a^2W^{-1}\geq0.01$ on the whole spectrum, and the ordinary signed root proves the assertion.

Suppose now that $|\lambda|\geq4/5$. For a spectral value $p\in[-1,1/10000]$ of $W$, the following $2$ by $2$ model will provide a second copy of the value $a^2-p^2$ of the double commutator. Put
\[
 x'=\begin{pmatrix}m+d&0\\0&m-d\end{pmatrix},\qquad
 y'=r\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 r=\frac{a^2-p^2}{8\lambda md^2}.
\]
In the symmetric and antisymmetric basis $L_{x'}(y')$ is diagonal with entries $a^2-p^2,p^2-a^2$. The sum of squares has diagonal $b=m^2+d^2+r^2$ and off-diagonal $h=2md$. For the radial entries $-p$ and $k=\sqrt{2a^2-p^2}$ the remaining square and its first Schur complement are
\[
 C(p)=\begin{pmatrix}c-p-b&-h\\-h&c+k-b\end{pmatrix},\qquad
 c-p-e,\qquad e=b+\frac{h^2}{c+k-b}.
\]
Take $m=1/2$, $d=17/20$ and write $q=|p|\leq1$. For $|\lambda|\geq4/5$ we have $h=17/20$ and
\[
 b\leq b_0(q)=\frac{389}{400}+
 \left(\frac{1125}{1156}-\frac{125}{289}q^2\right)^2,\qquad
 k\geq k_0(q)=\frac{53}{25}-\frac{q^2}{4}.
\]
The latter inequality follows by concavity in $q^2$ and checking the endpoints. We claim that $e+q<c-1/1000$. Since $b_0<2$ and $c+k_0-b_0>0$, it suffices to check positivity on $[0,1]$ of
\[
 P(q)=(c-q-b_0(q)-1/1000)(c+k_0(q)-b_0(q))-289/400 .
\]
Expand $1000(1+v)^8P((u+wv)/(1+v))$ in powers of $v$. The integer parts of its coefficients in order of increasing degree are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|r|r|r|r|r|r|r|r|r|}
\hline
$[u,w]$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\hline
$[0,3/4]$ & 842 & 4711 & 10874 & 13209 & 8855 & 3109 & 493 & 33 & 2\\
$[3/4,1]$ & 2 & 15 & 74 & 238 & 431 & 437 & 240 & 62 & 4\\
\hline
\end{tabular}
\end{center}
Using $v\geq0$ and the leading coefficient at infinity proves the claim.

We may vary $m,d$ slightly and keep $e+|p|<c-1/2000$, with both eigenvalues of $C(p)$ constant locally in $p$ and outside $K\cup\{M\}$. To see this, the Jacobian of $(b,h)$ in $(m,d)$ is $4(m^2-d^2+r^2)$, which can be made nonzero by an arbitrarily small perturbation. The eigenvalues have nonsingular Jacobian in $(b,h)$ since $h>0$ and their difference is $\sqrt{(p+k)^2+4h^2}$. The inverse function theorem first allows us to avoid the closed null set and then to keep the 2 values fixed. Use a finite cover and a disjoint Borel refinement, restricting to smaller neighborhoods with compact closure in the charts. We thus have bounded Borel choices and uniform margins.

For the actual construction use $sx',sy'$ and zero extra coordinates on the auxiliary space over $p$. Set $l=a^2-p^2$, $v=p+10000t$ and
\[
 R=a^2-(1-t)^2l-v^2=t(2l-20000p)-t^2(l+10^8)>0
\]
for small $t$, uniformly in the indicated interval. Over $p$ on the original space and the first auxiliary component take the radial block
\[
 \begin{pmatrix}v&\sqrt R\\ \sqrt R&-v\end{pmatrix}.
\]
On the second component take $\sqrt{a^2+(1-t)^2 l}$. This gives the required radial square exactly. All formulas over $p$ are implemented by bounded Borel functional calculus on copies of the indicated spectral subspace of $W$. In particular the lower corner tends in norm to the operator given by $C(p)$.

Eliminate the auxiliary space in the remaining square. On this part of the spectrum the coefficient of $t$ in the Schur complement minus $(1-t)T$ is
\[
 c+p+10000-\frac{2l-20000p}{c-p-e}
 =c+p+\frac{10000(c+p-e)-2l}{c-p-e}>0 .
\]
Indeed $10000(c+p-e)>5$ and $2l\leq4.5$. The remainders are uniformly $O(t^2)$. Together with the ordinary signed root elsewhere this gives a strictly positive uniform first order bound. The triangular matrices giving the Schur elimination and their inverses are uniformly bounded. This proves the lower bound on $T(t)$, and the stated norm limits follow from the formulas.
\end{proof}

Here is an example of the difficulty with the ordinary signed root. Take $\lambda=1$ and the matrices $x',y'$ above with $m=1/2$, $d=5/6$ and $p=-1/100$. This time use $W=\mathrm{diag}(p,k)$ in the symmetric and antisymmetric basis. Replace $y'$ by $y'+b1$, which leaves $L_{x'}(y')$ unchanged. The remaining square is
\[
 T_b=\begin{pmatrix}
 c+p-17/18-(b+r)^2&-5/6\\
 -5/6&c+k-17/18-(b-r)^2
 \end{pmatrix}.
\]
Since $0<r<0.81$ and $k>2$, at $b=0$ its diagonal entries exceed $0.88$ and $2.89$, so it is strictly positive. It is indefinite when its first diagonal entry reaches zero. Take the first $b>0$ at which it is singular. Its second diagonal entry is larger than its first, so a unit kernel vector has at least half its squared norm on the first coordinate. On this vector $c+a^2W^{-1}$ has strictly negative expectation. The ordinary contraction in the first display of the proof would immediately give a negative value on this vector. The radial block in the proof removes precisely this problem.

How far could we get by optimizing $m,d$? For the small coefficients we used an estimate on vectors near a negative spectral value of $W$. For the large coefficients we needed $e+|p|<c$ in the auxiliary model. The latter condition nearly forces the threshold $4/5$, even if we choose $m,d$ separately at every $p$.

\begin{samepage}
\begin{prop}\label{obstruct}
In the $2$ dimensional construction of Lemma \ref{opengap}, suppose that at $p=-4/5$ one can choose $m,d$ so that
\[
 b+\frac{h^2}{c+k-b}<c-|p|,\qquad c+k-b>0 .
\]
Then $|\lambda|>0.798$. In particular this construction cannot reach $|\lambda|=1/2$ by changing $m,d$ alone.
\end{prop}
\end{samepage}

\begin{proof}
Put $q=4/5$, $k=\sqrt{2a^2-q^2}$. The matrix with diagonal $c-q-b,c+k-b$ and off-diagonal $-|h|$ is strictly positive by the hypothesis. Testing on $(1,2/7)$ gives
\[
 m^2+d^2+r^2+A|md|<B,\qquad
 A=\frac{56}{53},\qquad B=\frac{17}{10}+\frac{4(k+q)}{53}.
\]
Write $t=|d/m|$ and $g(t)=1+t^2+At$. Under $g(t)m^2+r^2<B$ we have
\[
 |m|^3|r|<\frac{3\sqrt3}{16}\frac{B^2}{g(t)^{3/2}},
\]
by maximizing $u^3(B-u)$ at $u=3B/4$. Since $8|\lambda m d^2 r|=a^2-q^2$ we conclude that
\[
 |\lambda|>\frac{2(a^2-q^2)}{3\sqrt3 B^2}\min_{t>0}\frac{g(t)^{3/2}}{t^2}>0.798 .
\]
Indeed the minimum is at $t_0=A/4+\sqrt{2+A^2/16}$. The last bound follows by using $k<1.965$, $g(t_0)>g(1.70282)$ and $t_0<1.70283$, and squaring.
\end{proof}

This is an obstruction to the choice of auxiliary matrices. The norm problem for the hypersurface itself remains open in the intermediate interval.

We next prepare some finite matrices. We need to place a chosen eigenvalue of the remaining square in a gap of a closed null set, while keeping all the other eigenvalues away from that set. The following construction works even above $4$ if $M>4$.

\begin{samepage}
\begin{lem}\label{movepole}
Fix $q\in(0,M)$ and a compact null set $K\subset(0,M)$ containing $q$. For arbitrarily small $\alpha>0$ there exist finite unsigned data with strictly positive remaining square $T_0$, a unit vector $e$ with $We=-ae$, and $0<h<3$, such that the matrix
\[
 P=\begin{pmatrix}T_0+h ee^*&\sqrt{h(3-h)}\,e\\
 \sqrt{h(3-h)}\,e^*&\alpha-h\end{pmatrix}
\]
has a simple eigenvalue $\rho>q$ with positive weight at the last coordinate. Here $ee^*$ denotes the projection onto $e$. We can make these choices so that $b=\rho-q$ satisfies $0<b<\alpha$, $P-b>0$, and the other eigenvalues of $P-b$ and the number $\alpha-b$ lie outside $K\cup\{M\}$.
\end{lem}
\end{samepage}

\begin{proof}
We first produce finite data with a strictly positive radial variable and a strictly positive remaining square having an eigenvalue just above $q$. By the definition of $M$ there is a bounded point at which the square has norm greater than $q$. Test on a unit vector with expectation greater than $q$. By Lemma \ref{opengap} this strict inequality persists for small $t$, with an invertible remaining square. The proof of Theorem \ref{exactradial} up to the exact repair, before arranging the sign, gives strictly positive matrix squares converging on this vector. Take one with norm greater than $q$.

Replace its radial variable $W$ by $|W|$. This preserves the radial equation and increases the remaining square in the operator order. Denote the latter by $T_1$ and contract $x,y,u_i$ by $s\in[0,1]$. Along the path take
\[
 W_s=\sqrt{(1-s^4)a^2+s^4W^2},\qquad
 T_s=c+W_s-s^2 D\geq c(1-s^2)+s^2T_1 ,
\]
where the inequality follows from $W_s\geq s^2|W|$. Thus $W_s$ is strictly positive for $s<1$ and the $T_s$ have a common strictly positive lower bound. If $q\geq4$, the continuous function $s\to\|T_s\|$ goes from $4$ to a value greater than $q$ and therefore takes values arbitrarily close to $q$ from above at $s<1$. If $q<4$, take a scalar point on the outer sphere with $z^2$ just above $q$.

Choose a small interval of possible $\alpha$ bounded away from zero and below $q$ and the prescribed bound. We take the excess over $q$ smaller than a quarter of both the lower endpoint of the interval and the available lower bound on the square, reducing this bound to $3/4$ if necessary.

We explain how to make the chosen spectral cluster visible from a vector with radial value $-a$. Denote the current matrices by $X,Y,W$ and choose a unit vector $\xi$ in the selected eigenspace. Append a basis vector with $x=0$, $y=d\in(0,1)$, all $u_i=0$, radial value $a$. Insert $\varepsilon\xi$ and its adjoint in the new off-diagonal blocks of $y$, keeping the positive radial root. The old $W$ is strictly positive, so the positive root exists and is differentiable for small $\varepsilon$, and $W+a$ is invertible. Differentiating the radial square and then the remaining square gives the off-diagonal derivative of the latter as
\[
 -\big((W+a)^{-1}\lambda X^3+Y+d\big)\xi .
\]
Choose $d$ so that $4-d^2$ is outside the old spectrum and the displayed vector has nonzero inner product with $\xi$. Then for small nonzero $\varepsilon$ the appended coordinate has nonzero projection on the chosen cluster. Indeed the derivative of the cluster projection in the new column is the old eigenprojection applied to the displayed vector divided by the difference of the 2 eigenvalues, as follows by differentiating commutation with the square. The projection is differentiable by the contour formula for an isolated cluster.

Append a further basis vector $e$ with $x=0$, $y=d'\in(0,1/2)$, all $u_i=0$ and radial value $-a$. Couple it in $y$ to the preceding coordinate $e'$ only. The double commutator is unchanged since both $x$ values are zero, so the radial variable remains unchanged as well. Choose an eigenvalue in the cluster seen by $e'$. The new derivative is $-(Y_{\rm new}+d')e'$ with $Y_{\rm new}$ the matrix before this last coupling. Again we can choose $d'$ avoiding coincidence and with nonzero projected derivative. Thus $e$ sees an eigenvalue just above $q$. Both couplings can be arbitrarily small. The 2 added diagonal values of the remaining square have lower bounds $3$ and $3/4$ before coupling, so the desired uniform positivity is retained. Denote the result by $T_0$.

Append a scalar point with $x=0$, $y=\sqrt{4-\alpha}$, $W=a$ and $u_i=0$. Take $h>0$ sufficiently small. The displayed change is precisely the effect of rotating the radial values $-a,a$ on $e$ and the new coordinate, with $3\sin^2\theta=h$. The rotation preserves the radial square. Work on the cyclic space of $T_0$ generated by $e$, together with the last coordinate. On this space every eigenvalue of $P$ is simple and has nonzero last component, by cyclicity. Take the branch $\rho$ close to the chosen eigenvalue. By continuity we have $0<\rho-q<\alpha$ and $P-(\rho-q)>0$, taking the initial excess small and the couplings and $h$ sufficiently small.

Finally vary $\alpha$ in a small interval, avoiding the eigenvalues of $T_0$ when choosing the initial $\alpha$. On the cyclic space the eigenvalues $v$ solve
\[
 v-h(3-h)\langle(v-T_0-h ee^*)^{-1}e,e\rangle=\alpha-h
\]
with the inverse taken on the old cyclic space. Each branch is real analytic with derivative strictly between $0$ and $1$. No 2 branches differ by a constant on an interval, since that would give a nonzero period of the rational function on the left. On the orthogonal complement the eigenvalues are fixed. Hence every other eigenvalue after subtracting $\rho-q$, and also $\alpha-(\rho-q)$, is a nonconstant real analytic function of $\alpha$. Each takes values in $K\cup\{M\}$ only on a null set, by local inversion off its discrete critical set. We may also avoid coincidences of $\rho$ with the fixed eigenvalues. This proves the lemma.
\end{proof}

After these choices we can move the selected eigenvalue to any $r$ in a neighborhood of $q$ by using $b=\rho-r$. By shrinking the neighborhood we keep uniform positivity margins and uniform separation of the other eigenvalues and $\alpha-b$ from $K\cup\{M\}$. The weight of the moving eigenvalue at the last coordinate is fixed.

Here is the scalar interpolation we will use. The small total mass in the assertion is essential for preserving the gap at zero.

\begin{samepage}
\begin{lem}\label{nullpeak}
Let $K$ be a compact real null set and let $K_1$ be both open and closed in $K$. Given either sign we can approximate $\pm 1_{K_1}$ uniformly on $K$ by functions
\[
 g(v)=\sum_j\frac{\beta_j}{r_j-v},\qquad \beta_j>0 ,
\]
where the $r_j$ are outside $K$ and in any prescribed neighborhood of $K_1$, with $\sum_j\beta_j$ arbitrarily small.
\end{lem}
\end{samepage}

\begin{proof}
Cover $K_1$ by finitely many intervals $(a_i,b_i)$ with disjoint closures, of arbitrarily small total length $l$, in a smaller neighborhood separated from $K-K_1$. Put
\[
 H(v)=\prod_i\frac{b_i-v}{a_i-v},\qquad
 g(v)=\frac{m(H(v)-1)}{1\pm m(H(v)-1)} .
\]
On the intervals $H<0$, so $g$ differs from the prescribed sign by at most $1/(m-1)$ for $m>1$. The partial fractions of $H-1$ have positive weights by interlacing, of sum $l$ by expansion at infinity. Thus $H$ has positive imaginary part in the upper half-plane and positive derivative on the real line off its poles. Consequently the poles of $g$ are simple real points and its weights in the indicated convention are positive. Their sum is $ml$ by expansion at infinity. At distance at least $\delta$ from the intervals we have $|H-1|\leq l/\delta$ by the partial fractions. First take $m$ large and then $l$ small. This localizes the poles and makes $g$ small on $K-K_1$, proving the result.
\end{proof}

We now combine the last 2 lemmas. For a block matrix as in Lemma \ref{opengap} define
\[
 F(v)=A-B(C-v)^{-1}B^* .
\]
This is the coefficient of $t$ in the Schur complement of $T(t)-v$ after subtracting $T-v$. We can change this function on a null set at arbitrarily small cost in the Schur complement at zero.

\begin{samepage}
\begin{prop}\label{cancel}
Given a compact null set $K\subset(0,M)$ there are $\gamma>0$ and an open neighborhood $V$ of $K$ with closure in $(0,M)$ such that for every $\varepsilon>0$ we can construct unsigned data as in Lemma \ref{mixsign} with the block form and norm limits of Lemma \ref{opengap}, satisfying
\[
 \sup_{v\in K}\|P F(v) P\|<\varepsilon,\qquad P=1_V(T).
\]
Here $C>0$ has finite spectrum disjoint from $K\cup\{M\}$ and $T(t)\geq2\gamma t1$. The auxiliary spaces and the spectrum of $C$ may depend on $\varepsilon$.
\end{prop}
\end{samepage}

\begin{proof}
Start with Lemma \ref{opengap}, denoting its function by $F_0$. Choose $V$ as in the statement. For $p=1_{\{x^2\leq4-\delta\}}$ we have
\[
 \|(1-p)P\|\longrightarrow0\qquad(\delta\downarrow0).
\]
Indeed on either of the 2 end intervals of $x$ cut off by $p$, the expectation of $L_x(y)$ on unit vectors is $O(\delta)$, by subtracting $2$ or $-2$ in the outer commutator. Thus $\|W\xi\|\leq a+O(\delta)$ there, and $\|z\xi\|^2\leq c+a+O(\delta)-\|x\xi\|^2=O(\delta)$. Adding the 2 estimates gives $\|z(1-p)\|=O(\sqrt\delta)$, proving the assertion since $V$ stays away from zero. Fix $\delta$ such that replacing $F_0$ by $pF_0p$ costs less than $\varepsilon/4$ after compression by $P$ on $K$.

Cover $K$ by finitely many of the neighborhoods following Lemma \ref{movepole} with $0<\alpha<\delta/2$, using smaller neighborhoods with uniform margins. We first describe how to subtract a term
\[
 \frac{\beta H}{r-v}
\]
from $F_0(v)$, with $r$ in one such neighborhood outside $K$, $\beta>0$ and $0\leq H\leq1$ on $\mathcal L=p\mathcal H$, extended by zero. The error on $K$ and at zero will be bounded by a constant times $\beta$, independently of $H$ and $r$.

Take 3 copies of $\mathcal L$. On the first 2 put the same $x$ coordinate $sx|_{\mathcal L}$ and take the $y$ coordinate
\[
 \begin{pmatrix}0&m_t\\m_t&0\end{pmatrix},\qquad
 m_t=(4-\alpha-s^2x^2)^{1/2}|_{\mathcal L}.
\]
On the third take $x=0$, $y=\sqrt{4-\alpha}$. All extra coordinates are zero. With radial value $a$ the remaining square is $\alpha$ throughout. On the last 2 copies use the isometry
\[
 I\eta=(\sqrt H\,\eta,\sqrt{1-H}\,\eta).
\]
Adjoin the finite data of Lemma \ref{movepole} tensored with $\mathcal L$. Rotate the radial values $-a,a$ on $e\otimes\mathcal L$ and $I\mathcal L$ as in that proof. This keeps the radial square fixed, including for $H$ not commuting with $x$. The remaining square on the finite data together with $I\mathcal L$ is exactly the matrix of that lemma tensored with $1$. On the complement it is still $\alpha$.

Apply the Pauli matrices of Theorem \ref{exactradial} to this auxiliary system with shift $b=\rho-r$. Its remaining square is now independent of $t$, strictly positive and with the chosen eigenvalue $r$. On the second copy in the first Pauli component the compression of the spectral projection at $r$ is $\omega H$, where $\omega>0$ is the weight at the last coordinate in Lemma \ref{movepole}. The first copy belongs to the eigenvalue $\alpha-b$ in both Pauli components.

Finally insert an off-diagonal entry $\sqrt t\,Z$ in the $y$ coordinate from the first copy in the first Pauli component to the original space, together with its adjoint, where
\[
 Z=\sqrt{\beta/\omega}\, \iota m_0^{-1}
\]
and $\iota$ is the inclusion of $\mathcal L$. Here $m_0^2\geq(\delta-\alpha)1>(\delta/2)1$ by the choice $\alpha<\delta/2$. Since $p$ is a spectral projection of $x$ and $m_0$ is a function of its restriction, $Z$ intertwines the squares of the $x$ coordinates. Thus the double commutator is unchanged. The radial variable is left untouched. In the remaining square this adds $-tZZ^*$ to the original corner. The new off-diagonal row in the remaining square, divided by $\sqrt t$, has just the entries
\[
 -syZ,\qquad -\sqrt b\,Z,\qquad -Zm_t
\]
on the first copy in the 2 Pauli components and the second copy in the first component, respectively. The first 2 entries correspond only to $\alpha-b$. The last one gives at $r$ exactly the numerator
\[
 Zm_0(\omega H)m_0 Z^*=\beta\,\iota H\iota^* .
\]
This proves the assertion about the pole. Every other contribution is $O(\beta)$ on $K$ by the uniform separation and the bound on $m_0^{-1}$. At zero the whole change is $O(\beta)$.

Use separate copies for all poles. The limiting lower block is their direct sum together with the original auxiliary block. Indeed the only further terms in the lower block come from squaring the added row in $y$, and are $O(t)$ for each fixed construction. Thus the changes in $F_0$ add. All new coordinates converge on the original summand as required.

Partition $K$ into finitely many relatively open and closed pieces subordinate to the cover, sufficiently small for $pF_0p$ to vary by less than $\varepsilon/4$ on each. Such partitions are obtained by choosing interval endpoints outside $K$. Write each chosen constant value as a difference of positive operators and normalize them to contractions, absorbing the norms into the weights. Apply Lemma \ref{nullpeak} separately to the 2 signs on each piece. This approximates $pF_0p$ within $\varepsilon/4$ on $K$ by the sum of the desired fractions, with $\sum\beta$ arbitrarily small. The remaining errors cost less than $\varepsilon/4$ by further decreasing this mass.

For positivity, the Schur complement at zero before the additions is at least $4\gamma t1$, by minimizing the quadratic form over the auxiliary variables. Its change is bounded by $t\,O(\sum\beta)+o(t)$, so we can retain $3\gamma t1$. The new lower block is uniformly strictly positive for the fixed construction and the triangular factors in the elimination tend to $1$ in norm. We obtain $T(t)\geq2\gamma t1$ for sufficiently small $t$, with the original $\gamma$. This proves all assertions.
\end{proof}

We can now prove Theorem F from the introduction for nonzero coefficients. The case of coefficient zero will follow in Theorem \ref{limitnorm}. The auxiliary matrices will be used to treat all the interior singular spectrum at once, including eigenvalues of arbitrary multiplicity.

\begin{samepage}
\begin{thm}\label{monster}
Let $N\geq3$, $S=x_1^2+\ldots+x_N^2$ and
\[
 f_\lambda=(S-1)(S-4)+\lambda[x_1,[x_1^2,x_2]],\qquad \lambda\in\mathbb R .
\]
For every $\lambda\ne0$ the matrix solutions of size $2d+1$ arbitrarily close to any scalar point recover $(f_\lambda)$ through degree $d$. For $0<|\lambda|\leq1/5$ or $|\lambda|\geq4/5$ the universal $C^*$-algebra of $f_\lambda=0$ is residually finite dimensional.
\end{thm}
\end{samepage}

\begin{proof}
The local assertion follows from Proposition \ref{twospheres}. For the norm assertion take $\lambda\in\Lambda$, write $x=x_1$, $y=x_2$, $z=x_3$ and use the notation of Lemma \ref{mixsign}. Fix a bounded point and a finite dimensional test space $E$ as in that lemma. It suffices to make the mixed entries of the densities $G_t$ between opposite signs of $J_0$ small in $L^1$, after finite convex combinations. We use a basis of $E$ consisting of eigenvectors of $J_0$.

Split the vectors according to $T$ into the endpoint eigenspaces at $0,M$, the singular part in $(0,M)$ including all interior atoms, and the absolutely continuous part. All these projections commute with $J_0$. On the interior singular part restrict to a common compact null set $K\subset(0,M)$, losing arbitrarily little in vector norm by regularity. On the absolutely continuous part truncate to bounded spectral densities. Such truncations are harmless. For any positive operator density of integral $1$ the $L^1$ norm of an entry between $\xi,\eta$ is at most $\|\xi\|\|\eta\|$ by Cauchy-Schwarz. This estimate holds on the whole original space, so the truncated vectors need not belong to $E$.

Use Proposition \ref{cancel}. Choose a continuous probability density $w$ supported in $(0,\gamma)$. The precision $\varepsilon$ of the proposition will be chosen after $w$. If there is no interior singular part we can just use Lemma \ref{opengap}. For fixed data the densities converge against continuous functions to the spectral measures of $T$ by polynomial approximation. If the limiting diagonal measures of 2 vectors are mutually singular, the mixed density tends to zero in $L^1$. Indeed split it with continuous functions $f,1-f$ between $0$ and $1$ with integrals against the respective diagonal measures arbitrarily small, and apply Cauchy-Schwarz. This deals with different parts in the splitting. At zero there is just one sign.

Put $\phi(v)=w(-v)$ and $\phi_t(v)=t^{-1}\phi(v/t)$.
\medskip

\noindent\emph{The interior singular part.}
We compare the spectral measures on the original summand at resolution $t$. For $\zeta=v+i\kappa t$ with $\kappa>0$ the compression of the enlarged resolvent is
\[
 R'_t(\zeta)=\big(T-\zeta+tF_t(\zeta)\big)^{-1},\qquad
 F_t(\zeta)=A_t-B_t(C_t-\zeta)^{-1}B_t^* .
\]
On a closed neighborhood of $K$ disjoint from $\operatorname{spec}(C)$ we have uniform convergence of $F_t(v+i\kappa t)$ to $F(v)$. On a smaller neighborhood $U$ of $K$ with closure in $V$, we have $\|P F_t(\zeta)P\|\leq2\varepsilon$ for small $t$. Eliminate $1-P$ as well. Since $v\in U$ stays a positive distance from the spectrum of $T$ on $1-P$, the inverse of that corner is uniformly bounded by a Neumann series. Thus on $P\mathcal H$
\[
 P R'_t(\zeta)P=(T|_{P\mathcal H}-\zeta+t H_t(\zeta))^{-1},
 \qquad \|H_t(\zeta)\|\leq3\varepsilon ,
\]
the additional term in $H_t$ being $O(t)$ for the fixed construction.

For a self-adjoint operator $A'$ we have by integration
\[
 \int\|(A'-v-i\kappa t)^{-1}\xi\|^2\,dv=\frac{\pi}{\kappa t}\|\xi\|^2 .
\]
The left side can only decrease by compressing the resolvent for vectors in the compression space. Put $R(\zeta)=(T-\zeta)^{-1}$. For $\xi,\eta$ supported on $K$ the resolvent identity brings in the factor $tH_t$ between the compressed resolvent and $R$. By Cauchy-Schwarz we obtain
\[
 \frac1\pi\int_U|\langle (R'_t(\zeta)-R(\zeta))\xi,\eta\rangle|\,dv
 \leq\frac{3\varepsilon}{\kappa}\|\xi\|\|\eta\| .
\]
The same bound holds in the lower half-plane. Subtracting the 2 resolvents and dividing by $2\pi i$ gives the comparison of the spectral measures convolved with the Poisson kernel $p_{\kappa t}(v)=\kappa t/(\pi(v^2+\kappa^2t^2))$. Outside $U$ the convolved measures have $L^1$ mass tending to zero by weak convergence of the diagonal measures and Cauchy-Schwarz.

The entries of $G_t$ are obtained by convolution with $\phi_t$. Inserting the Poisson convolution first costs at most
\[
 \|\phi_t-p_{\kappa t}*\phi_t\|_1\|\xi\|\|\eta\|
 =\|\phi-p_\kappa*\phi\|_1\|\xi\|\|\eta\|
\]
for each measure. Choose $\kappa$ small and then $\varepsilon$ small compared with $\kappa$. Since the original spectral measures between opposite signs vanish identically, the mixed entries on $K$ are now as small as desired for all sufficiently small $t$.

\medskip
\noindent\emph{The absolutely continuous part.}
After fixing the construction remove small neighborhoods of the finite spectrum of $C$ from the spectral supports of these vectors, with arbitrarily small loss in norm. We show weak convergence in $L^1$ to zero for the mixed entries between opposite signs. On a compact neighborhood of the remaining supports disjoint from $\operatorname{spec}(C)$ take $\zeta=v+it$. We have $\|F_t(\zeta)\|\leq b$ there for some fixed $b$. For a vector with spectral density bounded by $l$,
\[
 \|R(\zeta)\xi\|^2\leq\pi l/t,\qquad
 \|R'_t(\zeta)\xi\|\leq(1+b)\|R(\zeta)\xi\|
\]
by $R'_t=R-tR'_t F_t R$ and $\|R'_t\|\leq1/t$. Thus the diagonal entry of the resolvent difference is bounded in absolute value by $\pi b(1+b)l$, using the adjoint estimate as well. The Poisson densities are uniformly bounded there, hence so are our densities since $\phi_t\leq C_w p_t$. Outside this neighborhood the mass tends to zero as before. On the compact interval containing the spectra, approximation of bounded measurable functions in $L^1$ by continuous functions with the same uniform bound now gives the claimed weak convergence.

\medskip
\noindent\emph{The upper endpoint.}
We do not need to know $M$. The key is that every $T(t)$ is itself the square of a coordinate of a bounded solution, by taking its positive square root. Hence $T(t)\leq M1$. Put $P_M=1_{\{M\}}(T)$ and $H=P_M F(M)P_M$ on the corresponding eigenspace. Compressing to the auxiliary summand and passing to the limit gives $C\leq M1$. Its spectrum is finite and omits $M$. Therefore Schur elimination at $M$ gives $H\leq0$ by passage to the limit.

We can treat this endpoint using a single real resolvent. Put $D_t=(T(t)-M)/t\leq0$ and fix $b>\|F(M)\|+1$. The upper left block of $(b-D_t)^{-1}$ is
\[
 \big(b+(M-T)/t-F_t(M+tb)\big)^{-1}.
\]
Indeed the lower diagonal block of $b-D_t$ has inverse $t(M+tb-C_t)^{-1}=O(t)$ since $M-C$ is strictly positive. This also shows that $F_t(M+tb)\to F(M)$ in norm. The off-diagonal entries of $b-D_t$ are $O(t^{-1/2})$, so the block inverse formula gives $O(\sqrt t)$ for the off-diagonal entries of the inverse and $O(t)$ for its lower right entry.

By the spectral theorem $(b+(M-T)/t)^{-1}$ tends strongly to $P_M/b$, without any isolation assumption at $M$. The Neumann series for the displayed upper block converges uniformly for small $t$, by our choice of $b$. Passing to the strong limit term by term gives $(b-H)^{-1}P_M$, extended by zero on the other summands. Hence
\[
 f(D_t)\ \longrightarrow\ f(H)P_M\quad\text{strongly}
\]
for every continuous function $f$ on $(-\infty,0]$ vanishing at $-\infty$. Indeed the change of variable $r\to(b-r)^{-1}$ reduces this to uniform approximation on $[0,1/b]$ by polynomials with zero constant term.

Take opposite signs $\xi,\eta$ at $M$ and put $v=M+tu$. Applying the preceding convergence to $f(r)=w(r-u)$ gives pointwise convergence of the rescaled mixed density, including the factor $t$ from $dv$, to
\[
 g(u)=\langle w(H-u)\xi,\eta\rangle .
\]
This convergence holds in $L^1(du)$. For a diagonal entry the densities and their limit are positive and have the same integral, the squared norm of the vector. The minimum of each density and its limit converges in integral by dominated convergence. Subtracting twice this minimum from the sum proves the assertion, and polarization gives the mixed case. The function $g$ is supported on the negative half-line and has integral $\langle\xi,\eta\rangle=0$. Thus the cancellation takes place on a single half-line, even when the sign does not commute with $H$.

Average the densities with $dt/t$ over $[\rho^2,\rho]$, dividing by $|\log\rho|$. The contribution from $t^{-1}g((v-M)/t)$ tends to zero in $L^1$. Indeed the change of variable $\log(M-v)$ turns these dilations of a density into translations of an integrable function $f$ of integral zero. With $k_L$ a normalized interval indicator of length $L=|\log\rho|$,
\[
 \|k_L*f\|_1\leq\int |f(r)|\min(2,2|r|/L)\,dr\ \longrightarrow\ 0 .
\]
The error in using the limiting density tends to zero in norm as well.

\medskip
\noindent\emph{Putting the measures together.}
These averages keep the small bounds for the interior singular and mixed terms. The absolutely continuous terms still tend weakly to zero. Apply Hahn-Banach in the finite sum of the $L^1$ spaces of those entries to make them simultaneously small in norm by a finite convex combination of any tail of the averages. On each closed parameter interval away from zero the data in our formulas are norm continuous, so functional calculus gives $L^1$ continuity of the densities. Thus every average used here is itself a norm limit of finite convex combinations. We have proved the hypothesis of Lemma \ref{mixsign}. This gives the norm assertion at every bounded point, hence residual finite dimensionality by density of the polynomials.
\end{proof}

There is a consequence for the dependence on the coefficient. At zero we must distinguish the equation obtained by substitution from the relations which persist as the coefficient goes to zero.

\begin{samepage}
\begin{thm}\label{limitnorm}
For $N\geq3$ put $S=\sum_i x_i^2$, $L=[x_1,[x_1^2,x_2]]$ and denote by $\|p\|_\lambda$ the universal norm of a polynomial on $(S-1)(S-4)+\lambda L=0$. This norm is continuous at each real $\lambda$ with $0<|\lambda|\leq1/5$ or $|\lambda|\geq4/5$. Moreover
\[
 \lim_{\lambda\to0,\ \lambda\ne0}\|p\|_\lambda
 =\sup\big\{\|p(x)\|:(S-1)(S-4)=0,\ [S,L]=0\big\},
\]
where the supremum is over bounded self-adjoint solutions. The universal algebra of the single equation at zero is residually finite dimensional and the limit can be strictly smaller than $\|p\|_0$.
\end{thm}
\end{samepage}

\begin{proof}
For the upper bounds take a sequence of parameters tending to the given one and points approaching the corresponding norms. The coordinates are uniformly bounded by the estimates preceding Lemma \ref{opengap}. In the product of the operator algebras modulo sequences tending to zero the coordinate classes satisfy the limiting equation and the norm is the upper limit. For nonzero parameters $L$ is a polynomial in $S$, so $[S,L]=0$ persists even at zero.

For the converse, first observe that the proof of Theorem \ref{monster} recovers norms by bounded solutions with invertible $z=x_3$, before the final application of Theorem \ref{exactradial} in Lemma \ref{mixsign}. The same observation holds at zero, with or without the additional commutation relation. We give the details to make sure that this relation is preserved.

At zero $W=aJ$ with $J$ a symmetry. Keep $W$ and multiply all coordinates other than $z$ by $s=\sqrt{1-t}$. The square left over is $(1-t)T+t(c+W)\geq t1$. This gives Lemma \ref{opengap} without auxiliary spaces, and $L$ is multiplied by $s^4$. Here $M=4$ even with the extra relation. For Lemma \ref{movepole} start at a scalar point with $x=0$, $y=\sqrt{4-r}$, $W=a$ and $q<r<4$ close to $q$. Couple this point directly in $y$ to the coordinate $e$ with $x=0$, $y=d'\in(0,1/2)$ and $W=-a$, choosing $1-(d')^2\ne r$. The off-diagonal derivative $-(\sqrt{4-r}+d')$ is nonzero. The rest of the lemma is unchanged, and $L$ vanishes throughout these finite data.

In Proposition \ref{cancel} the additional blocks have zero double commutator and the new off-diagonal entries intertwine the squares of the $x$ coordinates. Hence the final $L$ is the direct sum of $s^4 L$ on the original space and zero on the additional spaces. The radial variable has remained block diagonal between these spaces. The Pauli shifts in Lemma \ref{mixsign} preserve both $L$ and $W$ up to amplification, and the choice of sign of $z$ leaves both unchanged. Thus we get the asserted approximation by invertible points in both cases. For the single equation at zero the invertible case of Theorem \ref{exactradial} works directly. In its finite approximants take $V=aJ_n$, so $V^2=a^2$ already and the correction by a second copy can be omitted. This proves residual finite dimensionality at zero.

Take now any such point with $T$ invertible at a parameter $\lambda$, using the extra relation when $\lambda=0$. For a nearby parameter $\mu$ keep $x$ and all $u_i$ fixed. If $\lambda\ne0$, replace $y$ by $(\lambda/\mu)y$ and keep $W$ fixed. If $\lambda=0$, keep $y$ fixed and take
\[
 W_\mu=J\sqrt{a^2-\mu L}.
\]
This is self-adjoint since $J$ commutes with $L$. In each case the new remaining square converges in norm to $T$ and is bounded below uniformly. To recover the sign, take a fixed continuous probability density of shifts supported in $(0,h)$ below this bound. The compressed shifted densities converge in $L^1$ to those for $T$ by functional calculus and bounded convergence. The latter commute with $J_0$ on the test space. Apply the direct integral construction in Lemma \ref{mixsign} with this fixed density and a single summand. The shift errors are $O(\sqrt h)$ and the sign error tends to zero as $\mu\to\lambda$. Letting $h$ decrease to zero proves the lower bounds.

Finally take $S=\mathrm{diag}(1,4)$, $x=\mathrm{diag}(1/2,0)$ and $y=(e_{12}+e_{21})/2$. Complete the sum with $z=\sqrt{S-x^2-y^2}$ and set any extra coordinates to zero. This gives a point at zero with $\|[S,L]\|=3/16$, whereas the same polynomial vanishes for every nonzero parameter.
\end{proof}

\section{Curves in separated variables}

Consider the free curves studied in \cite{curves}, given by
\[
 f=p(x)-g(y),\qquad p,g\in\mathbb R[s],\qquad
 d=\deg p,\quad e=\deg g.
\]
We assume $d,e\geq2$. When one of the degrees is $1$, we can eliminate a variable and the real scalar points already recover the ideal. Our first question is whether the matrices recover the equation, and for this we will need to keep track of the nonreal roots too.

In $A=\mathbb C\langle x,y\rangle/I$, with $I=(f)$, the element $t=p(x)=g(y)$ is central. We have a basis over $\mathbb C[t]$ consisting of $1$ and the alternating products of blocks
\[
 x^i\quad(1\leq i<d),\qquad y^j\quad(1\leq j<e).
\]
Indeed, adjoining a central indeterminate $t$ and imposing $p(x)=t$ and $g(y)=t$ gives the same algebra. Reduce $x^d$ and $y^e$ by these 2 rules. Each reduction shortens the word, and the only overlaps are powers of the same letter. The 2 reductions of an overlap agree since the replacement for $x^d$ commutes with $x$, and likewise for $y$. This proves the basis assertion. The argument works also with 2 arbitrary monic polynomials in the separate letters set equal to zero over $\mathbb C$.

For finite nonempty sets $E,F\subset\mathbb C$, denote by $B(E,F)$ the algebra obtained by imposing
\[
 \prod_{a\in E}(x-a)=0,\qquad \prod_{b\in F}(y-b)=0.
\]
The following observation allows us to test a polynomial in this algebra by a single entry of a matrix.

\begin{samepage}
\begin{lem}\label{pathwitness}
Suppose that a nonzero element of $B(E,F)$ has at most $m$ blocks in each word of its normal form. Some pair of symmetric complex matrices of size at most $m+1$ satisfying the $2$ equations detects this element. When $E,F$ are real the matrices can be chosen real.
\end{lem}
\end{samepage}

\begin{proof}
Take $m$ minimal. For $m=0$ use scalar points. Otherwise choose a pattern of $m$ alternating letters occurring with a nonzero coefficient, and mark the consecutive edges of the path $0,1,\ldots,m$ by these letters. Fix $a_0\in E$ and $b_0\in F$. On each edge marked $x$ put the following block of the matrix $X$, choosing $a\in E-\{a_0\}$ independently on each such edge,
\[
 \frac12\begin{pmatrix}a+a_0&a-a_0\\a-a_0&a+a_0\end{pmatrix}.
\]
Edges with this mark are disjoint. Put $a_0$ on the remaining vertices and construct $Y$ in the same way using $F$. The blocks have the prescribed eigenvalues.

A power of either matrix moves a vertex by at most one step. Thus the entry $(0,m)$ only sees words with the chosen pattern, and a block $x^i$ contributes the factor $(a^i-a_0^i)/2$, with the analogous formula for $y^j$. The matrix
\[
 (a^i-a_0^i)_{a\in E-\{a_0\},\,1\leq i<\# E}
\]
is invertible by subtracting the row of $a_0$ from the other rows in the Vandermonde matrix. The same holds for $F$. Varying all the choices therefore applies a tensor product of invertible matrices, up to a nonzero scalar, to the coefficient array of our pattern. Some entry obtained this way is nonzero.
\end{proof}

Call a level $c\in\mathbb R$ totally real and regular if $p-c$ and $g-c$ have respectively $d$ and $e$ distinct real roots. One such level gives an open interval of such levels. We can now state the criterion.

\begin{samepage}
\begin{thm}\label{separatedcriterion}
For the curve $p(x)=g(y)$ we have
\[
 I_{\rm alg}=I,\qquad I_{\rm mat}=I_b.
\]
Moreover $I_{\rm mat}=I$ precisely when there exists a totally real regular level. A polynomial of degree $D$ outside $I_b$ can be detected by real symmetric matrices of size at most $D+1$.
\end{thm}
\end{samepage}

\begin{proof}
A nonzero element of $A$ has a nonzero polynomial coefficient in its normal form. We can specialize $t$ to a complex number $c$ avoiding the zeros of this coefficient and the finitely many critical values of both polynomials. The specialization is $B(E,F)$ for the 2 sets of complex roots at $c$, so Lemma \ref{pathwitness} proves the assertion about $I_{\rm alg}$. If there is a totally real regular level, we can make the same choice inside a real interval and use real symmetric matrices.

Next take a bounded point at which the test polynomial is nonzero. An irreducible representation of the $C^*$-algebra generated by this point still detects the polynomial. In this representation $t$ is a real scalar $c$. The spectra of the 2 operators are contained in the respective sets $E,F$ of distinct real roots at $c$, so the representation factors through $B(E,F)$ by the spectral theorem. In passing to its normal form a word of length $D$ acquires at most $D$ blocks. Lemma \ref{pathwitness} gives the required bound and proves $I_{\rm mat}=I_b$.

For the converse, put
\[
 \mathrm{Alt}_k(a_1,\ldots,a_k)=
 \sum_{\sigma\in S_k}\mathrm{sgn}(\sigma)
 a_{\sigma(1)}\ldots a_{\sigma(k)}
\]
where $S_k$ denotes the symmetric group. Consider the product
\[
 \mathrm{Alt}_{d-1}\big([x^i,y]\big)_{1\leq i<d}\,
 \mathrm{Alt}_{e-1}\big([x,y^j]\big)_{1\leq j<e}.
\]
If there is no totally real regular level, in each bounded irreducible point at least one of the 2 lists is linearly dependent. Indeed, if $x$ has fewer than $d$ distinct spectral values, the powers $x,\ldots,x^{d-1}$ are dependent modulo scalars, and similarly for $y$. The product therefore vanishes.

On the other hand, to obtain a word of $2(d+e-2)$ blocks starting with $x$, one must choose the term starting with $x$ in every commutator. Any change of orientation joins 2 adjacent blocks. The resulting words are already reduced and record both permutations separately. Thus this product is nonzero in $A$.
\end{proof}

This proof also describes $I_b$ in the absence of a totally real regular level. One specializes at all real $c$ with both real root sets nonempty and reduces by the 2 products over the distinct real roots. The coefficients must all vanish. It suffices to do this at the real critical values and on the complementary intervals, using analytic root functions on each interval. There the coefficients are algebraic functions of $c$ and the test is an identity of germs at any one interior point.

We illustrate the difference between the equation and the ideal of points on a family which gives the same compact quantum space throughout. Indeed, the changes $x\to x|x|^{r-1}$ and $y\to y|y|^{s-1}$ identify the following curves with the free circle by continuous functional calculus, as in \cite{curves}.

\begin{samepage}
\begin{prop}\label{fermatradical}
For $f=x^{2r}+y^{2s}-1$ with $r,s\geq1$ we have
\[
 I_b=I_{\rm mat}=(f,[x^2,y],[x,y^2]).
\]
Real symmetric matrices of size $2$ suffice. This ideal is strictly larger than $(f)$ unless $r=s=1$.
\end{prop}
\end{samepage}

\begin{proof}
In a bounded point $x^2$ is the unique positive $r$-th root of the central element $x^{2r}$, and the same argument applies to $y^2$. Conversely, in the quotient by the displayed ideal, $u=x^2$ and $v=y^2$ are central. The reduction above, now by $x^2=u$ and $y^2=v$, gives a free module on the alternating words in $x,y$ over
\[
 \mathbb C[u,v]/(u^r+v^s-1).
\]
The positive arc $u,v>0$ is Zariski dense in this curve. Indeed the polynomial is irreducible by Eisenstein at $u-1$ in the variable $v$, and the arc is infinite.

On this arc the 2 letters divided by $\sqrt u,\sqrt v$ are symmetries. The rotation calculation in Section 4 separates their alternating words by real symmetric matrices of size $2$. Thus the coefficients of a polynomial vanishing on these matrices vanish along the arc, proving the reverse inclusion. Finally, if $r>1$ then $x^2y$ and $yx^2$ are distinct basis words in the original algebra, and similarly for $s>1$.
\end{proof}

The free circle thus already exhibits a change of vanishing ideal under a change of polynomial presentation. For a different phenomenon we now allow the operators to be unbounded.

\medskip

For the unbounded points we use a weighted filtration. A small issue arises because a group algebra used in the proof has an involution different from the usual one. We deal with this first.

\begin{samepage}
\begin{lem}\label{twistedfree}
Let $H$ be a free group of finite rank, and let $\varphi$ be an automorphism with $\varphi^2=1$. Equip $\mathbb C[H]$ with the involution $h^*=\varphi(h)^{-1}$ for $h\in H$. Then the finite dimensional $*$-representations separate its elements.
\end{lem}
\end{samepage}

\begin{proof}
First, arbitrary complex matrix representations separate the elements. For a given finite support take a word ball about $1$ containing the support. Left multiplication by each free generator, restricted to pairs of vertices staying in the ball, is a partial bijection. Complete each of these independently to a permutation of the ball. The resulting representation sends the vector at $1$ to the vector at $h$ under each $h$ in the support, since every suffix stays in the ball.

Now fix the matrix size $k$. If $H$ has rank $l$, its space of complex representations of size $k$ is $GL_k(\mathbb C)^l$. The map
\[
 \sigma(\rho)(h)=\big(\rho(\varphi(h))^*\big)^{-1}
\]
is an antiholomorphic involution whose fixed points are exactly the $*$-representations. It fixes the trivial representation. In local holomorphic coordinates $z$ centered there, we can arrange that its differential is conjugation, by taking a real basis of the fixed tangent space. Then
\[
 w=\frac{z+\overline{z\circ\sigma}}{2}
\]
has identity differential and satisfies $w\circ\sigma=\bar w$. Consequently the fixed points contain a real open ball in these coordinates. A holomorphic function vanishing on them vanishes locally by its power series and then everywhere by connectedness. Apply this to each entry of the evaluation of a group algebra element.
\end{proof}

We return to $I=(p(x)-g(y))$ with the degrees $d,e$ as above. The distinction here is governed by the behavior of the 2 polynomials at infinity.

\begin{samepage}
\begin{thm}\label{separatedunbounded}
If $d,e$ are both even and the leading coefficients have opposite signs, the curve is archimedean and $I_u=I_b$. In all other cases $I_u=I$, and the coordinate algebra admits a faithful representation on a common invariant dense domain.
\end{thm}
\end{samepage}

\begin{proof}
In the first case, after a possible change of sign, the equation reads $p(x)+q(y)=0$ with both leading coefficients positive. For suitable $\lambda,R>0$ the polynomials
\[
 R+\lambda p(s)-s^2,\qquad R+\lambda q(s)-s^2
\]
have values $\geq0$ on the line, hence sums of squares of real polynomials. Adding gives the archimedean bound, so every point on a common invariant domain extends to a bounded point.

In the other cases, by real rescaling of the coordinates and the equation we can take both $p$ and $g$ monic. Put $L=\mathrm{lcm}(d,e)$ and give $x,y$ weights $L/d,L/e$ respectively. The normal form for the central letter above, with $t$ of weight $L$, does not increase weight. Hence the basis elements $t^j$ times alternating words of weight at most $n$ in total give a basis of the filtered piece of order $n$. Comparing with the same basis for the leading equation gives
\[
 \mathrm{gr}\,A=\mathbb C\langle x,y\rangle/(x^d-y^e).
\]
In this graded algebra specialize $t=x^d=y^e$ to $1$. The result is the group algebra of $G=\mathbb Z_d*\mathbb Z_e$, with generators $x,y$ still self-adjoint. Specialization is injective on each homogeneous piece separately. Indeed, the alternating word determines the exponent of $t$ once the weight is fixed, and different reduced words give different group elements.

Consider the homomorphism
\[
 G\longrightarrow\mathbb Z_L,\qquad
 x\to L/d,\qquad y\to L/e
\]
and denote its kernel by $H$. This map is injective on each cyclic factor, so $H$ acts freely on the tree of the free product. Thus $H$ is free, of finite rank by finite index, see \cite{serre}. The automorphism $\varphi$ inverting each of $x,y$ preserves $H$, and the involution on the group algebra is $h^*=\varphi(h)^{-1}$.

Suppose that $\sum_i a_i^*a_i=0$ in $\mathrm{gr}\,A$ with all $a_i$ homogeneous of the same weight. Their images under specialization are supported in one coset $Hh$, determined by the weight modulo $L$. Writing them as $b_i h$ and cancelling the invertible elements $h^*,h$ gives $\sum_i b_i^*b_i=0$ in $\mathbb C[H]$. Lemma \ref{twistedfree} gives $b_i=0$ for all $i$, and homogeneous injectivity gives $a_i=0$. We can now apply Lemma \ref{filtered} to obtain a faithful positive functional on $A$ and the asserted representation.
\end{proof}

For instance, on the cusp $y^2=x^3$ every bounded point has commuting coordinates, since $x$ is the unique self-adjoint cube root of $y^2$. Yet the commutator survives on an invariant dense domain. The same distinction occurs on smooth curves, and we can see it appear within a family having constant classical topology.

\begin{samepage}
\begin{cor}\label{smoothjump}
For $-1\leq a\leq1$ put $f_a=y^2-x^3+ax-1$. The real curves are nonsingular and homeomorphic to $\mathbb R$. We have $I_u=I_{\rm alg}=(f_a)$ throughout, while
\[
 I_b=I_{\rm mat}=
 \begin{cases}
 (f_a,[x,y])&\text{for }a\leq0,\\
 (f_a)&\text{for }a>0.
 \end{cases}
\]
For $a\leq0$ the inclusion $(f_a)\subset I_b$ is strict.
\end{cor}
\end{samepage}

\begin{proof}
The discriminant $4a^3-27$ is negative. Thus $x^3-ax+1$ has a single simple real zero, and the 2 real branches meet smoothly there. The assertions about $I_u,I_{\rm alg}$ follow from Theorems \ref{separatedunbounded} and \ref{separatedcriterion}. For $a\leq0$ the cubic is strictly increasing, so $x$ is a continuous function of $y^2$ at every bounded point. Modulo the commutator and the equation, a polynomial reduces to $A(x)+yB(x)$. Evaluating on the 2 branches forces $A=B=0$ if it vanishes there. The original alternating basis shows that $[x,y]\neq0$ modulo $(f_a)$. For $a>0$ the level $1$ gives the distinct roots $0,\pm\sqrt a$ and $\pm1$ on the 2 sides. Theorem \ref{separatedcriterion} applies.
\end{proof}

The change at $a=0$ occurs when the 2 critical points of $x^3-ax+1$ coalesce at the level $1$. This level stays strictly above the branch value $0$ of $y^2$.

\section{Compact cubic hypersurfaces}

In degree 3 the scalar points already impose a strong restriction.
Write the cubic part of $f=f^*$ as a tensor $T$, with
$T_{ijk}=\overline{T_{kji}}$. If its commutative image is nonzero,
we can pick a real unit vector $v$ with $T(v,v,v)\ne0$. At $Rv$ and
$-Rv$ the signs of $f$ are opposite for all large $R$. In dimension
$N\geq2$ this gives a zero on every sufficiently large sphere. We
therefore concentrate on the cubics with $T(v,v,v)=0$ for all real $v$.

\begin{samepage}
\begin{lem}\label{cubicsymbol}
Suppose that the cubic part of $f$ vanishes on scalars and that $T$ is
not alternating. Then $I_u=(f)$, and the coordinate algebra admits a
faithful unbounded representation.
\end{lem}
\end{samepage}

\begin{proof}
If $T(v,v,w)=0$ for all real $v,w$, polarization gives antisymmetry
in the first 2 places, and the involution gives it in the last 2.
Thus we can choose orthonormal directions $v,w$ with $T(v,v,w)=A\ne0$,
since the component of $w$ along $v$ makes no contribution.
Call the corresponding variables $x,y$. Give them weights $3,2$ and
give all remaining variables weight $1$. The top part of $f$ is
\[
 g=A x^2y-(A+\overline A)xyx+\overline A yx^2
   =A x[x,y]-\overline A[x,y]x .
\]
Indeed the coefficient of $x^3$ vanishes and the 3 coefficients
of the words with 2 $x$'s and one $y$ sum to zero. Order words by
weight and then lexicographically with $x$ first. The leading word
$xxy$ has no overlap with itself. By the diamond lemma \cite{bergman}
the words avoiding $xxy$ form a basis for both quotients by $f$ and
by $g$. Thus the associated graded algebra is precisely the quotient
by $g$.

Consider first the part generated by $x,y$. With $h=i[x,y]$ and
$q=\overline A/A$ we have the equivalent presentation
\[
 xy=yx-ih,\qquad xh=q hx,\qquad x=x^*,\quad y=y^*,\quad h=h^* .
\]
The 2 reductions moving $x$ to the right terminate and have no
overlaps. Hence every element has a unique expression $\sum_j p_jx^j$
with $p_j\in\mathbb C\langle y,h\rangle$. Define the algebra
automorphism $\sigma$ of this free algebra by $\sigma(y)=y$ and
$\sigma(h)=qh$. In $xp$ the coefficient of $x$ is $\sigma(p)$.
For a nonzero family $(u_j)$ let $k$ be the largest right degree in
$x$ and let $p_j$ be the coefficient of $x^k$ in $u_j$. The coefficient
of $x^{2k}$ in $\sum_j u_j^*u_j$ is
\[
 \sigma^k\left(\sum_j p_j^*p_j\right)\ne0 .
\]
Here the sum of squares in the free algebra is nonzero, as seen from
the coefficient of $w^*w$ for a word $w$ of maximal length occurring
in the $p_j$.

The remaining variables contribute a free product with a free $*$-algebra. Both factors have faithful positive functionals by Lemma \ref{filtered}, applied to their gradings. The free product construction in the proof of Lemma \ref{indefinite} gives a faithful positive functional on the whole graded algebra.

This proves formal reality of the associated graded algebra. Apply
Lemma~\ref{filtered} to the original quotient. In its construction we
can make the squared norm of $x^j$ larger than $j^2$ times that of
$x^{j-1}$ at the step of weight $3j$, since $x^j$ has nonzero symbol
there. Left multiplication by $x$ is then unbounded.
\end{proof}

The remaining tensor is purely imaginary and alternating. Here the
obstruction already occurs in matrices of size 2. Write $s_3$ for
the signed sum of the 6 permutations of $xyz$.

\begin{samepage}
\begin{lem}\label{cubicalt}
If the cubic tensor is nonzero and alternating, the set of matricial
points of size $2$ is unbounded, whatever the lower terms.
\end{lem}
\end{samepage}

\begin{proof}
Restrict to a real subspace of dimension 3 on which the tensor
is nonzero. Its contribution is $i\lambda s_3(x,y,z)$ with
$\lambda\in\mathbb R-\{0\}$. Translating $x$ by a scalar $a$
adds $i\lambda a[y,z]$, and similarly for the other 2 variables.
We can thus remove all 3 quadratic commutators. Diagonalizing the
real quadratic part by a rotation gives the equation
\[
 A x^2+B y^2+C z^2+p x+q y+s z+i\lambda s_3(x,y,z)=R .
\]
Arrange that $A\ne0$ if the quadratic part is nonzero. Otherwise
rotate so that $p=q=0$. With the usual Pauli matrices, satisfying
$\sigma_1\sigma_2=i\sigma_3$ and its cyclic variants, put
\[
 x=t\sigma_1+a\mathbf{1},\qquad y=rt\sigma_2+d\mathbf{1},\qquad z=b\sigma_3+e\mathbf{1}
\]
where $r>0$ is fixed and $t$ tends to infinity. The 3 Pauli
coefficients vanish provided
\[
 (2A-2\lambda rb)a=-p,\qquad (2Br-2\lambda b)d=-qr,\qquad
 (2Cb-2\lambda rt^2)e=-sb .
\]
The scalar equation, divided by $t^2$, becomes
\[
 A+Br^2-6\lambda rb+
 t^{-2}\big(Aa^2+Bd^2+C(b^2+e^2)+pa+qd+se-R\big)=0 .
\]
At $t^{-2}=0$ its root is $b_0=(A+Br^2)/(6\lambda r)$.
If $A\ne0$, choose $r$ avoiding $5A=Br^2$ and $5Br^2=A$.
The first 2 equations then determine $a,d$ smoothly near $b_0$.
If the quadratic part vanishes take $a=d=0$. In both cases the third
equation gives $e$ smoothly in $b,t^{-2}$ near $(b_0,0)$, with
$e=0$ at the limit. The scalar equation has derivative $-6\lambda r$
in $b$ there. The implicit function theorem supplies solutions for
all large $t$, and $\|x\|\geq t$.
\end{proof}

Combining the 2 cases gives the following obstruction to sums of
squares certificates.

\begin{samepage}
\begin{thm}\label{nocubic}
In $N\geq2$ variables no self-adjoint polynomial of degree $3$
defines an archimedean hypersurface. If the hypersurface is matricially
compact, then $I_u=(f)$ and there is a faithful unbounded point.
\end{thm}
\end{samepage}

\begin{proof}
A nonzero scalar cubic part gives unbounded scalar points. An
alternating cubic part gives Lemma~\ref{cubicalt}. In the remaining
case Lemma~\ref{cubicsymbol} applies. An archimedean certificate would
bound the generators on the common invariant domain of every point.
\end{proof}

The dimension restriction is necessary, since a single self-adjoint
variable satisfying $x^3=x$ has $1-x^2=(1-x^2)^2$ in the quotient.

In the plane there is no alternating tensor of order 3. The
commutator estimate of \cite{curves} extends to the whole family.

\begin{samepage}
\begin{thm}\label{planarcubic}
For a self-adjoint cubic in $2$ variables with a nonempty scalar locus,
compactness, matricial compactness and compactness of the scalar locus
are equivalent. Up to real affine changes of variables and multiplication
by a nonzero real constant the compact curves have equations
\[
 x^2+y^2+c[x,[x,y]]+i\big(a[x^2,y]+b[x,y^2]+d[x,y]\big)=\delta
\]
with $\delta\in\{0,1\}$, $c\geq0$, $a,b,d$ real and $(c,a,b)\ne0$.
Every bounded point satisfies $\|x\|^2\leq\delta$ and
$\|y\|^2\leq\delta+4c\delta\|y\|$.
\end{thm}
\end{samepage}

\begin{proof}
A compact scalar locus forces the scalar cubic part to vanish.
A real quadratic equation with nonempty compact zero set in the
plane has definite quadratic part. Completing the square and changing
coordinates gives $x^2+y^2=\delta$ on scalars. Among self-adjoint
cubic terms vanishing on scalars the real parts are spanned by
$[x,[x,y]]$ and $[y,[x,y]]$, and the imaginary parts by $i[x^2,y]$
and $i[x,y^2]$. This follows by comparing coefficients of the 3
words with each multiplicity pattern. A rotation aligns the real
combination with the first axis. The remaining quadratic correction
is a real multiple of $i[x,y]$.

At approximate unit eigenvectors for an extreme spectral value of
$x$ of modulus $\|x\|$, the expectation of $[x,B]$ tends to zero
for every bounded $B$. Every correction term is such a commutator,
using $[x^2,y]=[x,xy+yx]$. Thus $\|x\|^2\leq\delta$.
Interchanging the roles of the variables kills all imaginary
corrections, since $[x,y^2]=[xy+yx,y]$. The double commutator has
norm at most $4\|x\|^2\|y\|$, giving the other estimate. The 2
reverse implications follow by restricting the class of points.
\end{proof}

For real coefficients the unit circle case reduces to
$x^2+y^2+c[x,[x,y]]=1$ with $c>0$. This includes the example $c=1$
of \cite{curves}, which is therefore compact and not archimedean.
For every $c>0$ there are irreducible points
\[
 x=t\sigma_3,\qquad
 y=-2ct^2\mathbf{1}+\sqrt{1-t^2-4c^2t^4}\,\sigma_1
\]
for small $t>0$, as is seen by substitution. For $\delta=0$, on the
other hand, the bounds force $x=y=0$ at every bounded point. Thus
$I_u=(f)\subsetneq I_b=I_{\rm mat}=(x,y)$, with strictness following
from the normal words in Lemma~\ref{cubicsymbol}.

A different strict inclusion occurs even with the scalar circle.

\begin{samepage}
\begin{prop}
For $z=x+iy$ and real $0<|a|\leq1/16$, the compact
cubic $z^*z+ia[x^2,y]=1$ satisfies $I_b\subsetneq I_{\rm mat}$. Its
universal $C^*$-algebra is the Toeplitz algebra.
\end{prop}
\end{samepage}

\begin{proof}
Write the equation as $x^2+y^2+D=1$ with $D=i[x+ax^2,y]$.
In matrices, multiplication by $D$ and cyclicity of the trace give
$Tr(D^2)=0$, since both $x^2$ and $y^2$ pair to zero with
$D$. Thus $D=0$, and $x^2=1-y^2$ commutes with $y$, giving $[x,y]=0$.

For the bounded points let $S$ be any isometry and put
$z=S(1+h/2)$ with $h=h^*$ bounded. Take $x,y$ to be the real and
imaginary parts of $z$. Our equation becomes $h=F(h)$, where
\[
 F(h)=-h^2/4-ia[x^2,y] .
\]
On the closed unit ball of self-adjoint operators, $x,y$ have norm
at most $3/2$ and Lipschitz constant $1/2$ as functions of $h$.
Expanding differences of products gives
\[
 \|F(h)\|\leq 1/4+27|a|/4,\qquad
 \mathrm{Lip}(F)\leq 1/2+27|a|/4 .
\]
Both bounds are strictly less than one, so there is a fixed point.
Iterating from zero shows that $h\in C^*(S)$. For the unilateral shift
this gives an injective $z$ with proper closed range, hence $[x,y]\ne0$.

Conversely, Theorem~\ref{planarcubic} gives $\|x\|,\|y\|\leq1$,
so $\|z^*z-1\|\leq2|a|\leq1/8$. Thus $S=z|z|^{-1}$ is an isometry,
and $h=2(|z|-1)$ has norm less than one. By uniqueness it is exactly
the fixed point constructed from $S$. The 2 constructions commute
with $*$-homomorphisms, by functional calculus and norm convergence of
the iterations. They therefore identify the universal algebra with
the universal $C^*$-algebra of one isometry, which is the Toeplitz algebra by Coburn \cite{cob}.
\end{proof}

Thus already among compact cubic curves, changing the class of
points can change the vanishing ideal at either of the 2 steps.

\section{Dynamics of the logistic quartics}

We finish with the curves $L_r$ from \cite{curves}. Put
\[
 1<r\leq4,\qquad F(s)=rs(1-s),\qquad A=zz^*,\qquad f=z^*z-F(A).
\]
Here $z=x+iy$. The dynamics of such relations goes back to Ostrovsky\u\i\ and Samo\u\i lenko \cite{os1,os2}. The finite dimensional representations in the quadratic case were studied by Correia Ramos, Martins and Sousa Ramos \cite{crm}. We recall how the periodic orbits give the matrix points. Our questions concern the resulting ideal of polynomials and the separation of the universal $C^*$-algebra. We will see that the answers differ even within this family. Write $F^j$ for iteration and $E_r$ for the set of periodic points in $[0,1]$, including $0$.

First observe that $r/4-z^*z=r(A-1/2)^2$. This gives the archimedean property, since from $R-z^*z$ a sum of squares, $R>0$, we also get
\[
 R-zz^*=R^{-1}\big((R-zz^*)^2+z(R-z^*z)z^*\big).
\]
Thus $A$ has spectrum in $[0,r/4]$ at every bounded point.

\begin{samepage}
\begin{lem}\label{lognormal}
Grade the polynomial algebra modulo $(f)$ by giving $z,z^*$ degrees $1,-1$. Each component of degree $n\geq0$ is spanned by expressions
\[
 z^n\left(p_0(A)+\sum_{k=1}^K z^k A p_k(F(A))(z^*)^k\right)
\]
where the $p_k$ are ordinary polynomials. Negative degrees are obtained by taking adjoints.
\end{lem}
\end{samepage}

\begin{proof}
The relations $Az=zF(A)$ and $z^*A=F(A)z^*$ show that the span of $z^j p(A)(z^*)^k$ is stable under right multiplication by either letter and contains $1$. For $j,k>0$ write $p(s)=u(F(s))+s v(F(s))$, possible uniquely by the degrees and leading coefficients since $F$ is quadratic. In the first term use
$z u(F(A))z^*=A u(A)$ to reduce both exponents by one. Repeating gives the asserted expression.
\end{proof}

For a bilateral orbit $F(\mu_j)=\mu_{j+1}$ with values in $(0,1)$ put
\[
 ze_j=\sqrt{\mu_{j+1}}\,e_{j+1},\qquad j\in\mathbb Z .
\]
Then $Ae_j=\mu_j e_j$. For a periodic orbit we can take the indices modulo its period. In either construction we can multiply $z$ by any scalar of modulus one. Thus vanishing on these models implies vanishing of every homogeneous component by extracting Fourier coefficients.

\begin{samepage}
\begin{thm}\label{lograd}
For the logistic quartic we have $I=I_u=I_b$. When $E_r$ is finite put $Q(s)=\prod_{\mu\in E_r-\{0\}}(s-\mu)$. For the matrix points we have
\[
 I_{\rm mat}=
 \begin{cases}
 I &\text{if } E_r\text{ is infinite},\\
 (f,AQ(A),zQ(A),Q(A)z^*) &\text{if } E_r\text{ is finite}.
 \end{cases}
\]
In the second case the matrix ideal strictly contains $I$.
\end{thm}
\end{samepage}

\begin{proof}
Apply the expression of Lemma \ref{lognormal} to $e_0$. Removing the common nonzero weight of $z^n$, the result is given by the polynomial
\[
 P(s)=p_0(F^K(s))+
 \sum_{k=1}^K\left(\prod_{j=K-k+1}^K F^j(s)\right)
 F^{K-k}(s)\,p_k(F^{K-k+1}(s)),\qquad s=\mu_{-K}.
\]
An empty sum is allowed. For $K\geq1$ the term $k=K$ is in $s\mathbb C[F(s)]$ and all the other terms are in $\mathbb C[F(s)]$. These spaces are independent by parity of the leading degrees. If $P=0$, this gives $p_K=0$, and we can repeat the argument with $K-1$, because substitution by $F$ is injective. Thus an infinite set of available $s$ separates the algebra and proves uniqueness in Lemma \ref{lognormal}.

For bounded points we always have such a set. Put $\alpha=1-1/r$. Each $s\in(0,\alpha)$ has a preimage in $(0,s)$ since $F(s)>s$ there. Iterate backwards, and in the forward direction omit the countable set of points eventually hitting $0$ or $1$. This gives the required orbits. If $E_r$ is infinite the same proof works with just cyclic matrices.

In a finite dimensional point $A$ and $F(A)$ have the same eigenvalues counted with multiplicity. Hence $F$ permutes the finite spectrum of $A$ and its elements are periodic. Suppose that $E_r$ is finite and impose first the extra relation $AQ(A)=0$. In this algebra let $e_\mu$ be the Lagrange idempotents of $A$ on $E_r$. They are self-adjoint and
\[
 z e_\mu=e_{F(\mu)}z,\qquad
 (ze_\mu)^*ze_\mu=F(\mu)e_\mu,\qquad
 (ze_\mu)(ze_\mu)^*=F(\mu)e_{F(\mu)} .
\]
At $\mu=0$ positivity in every matrix representation forces $ze_0=0$ and its adjoint. Since $e_0=Q(A)/Q(0)$ these are the 2 other relations in the statement. In the resulting quotient the zero vertex contributes just a scalar summand. On a positive cycle the elements $ze_\mu/\sqrt{F(\mu)}$ have products with their adjoints equal to the respective source and target projections. They give invertible maps between the successive corners, with adjoints as inverses.

More explicitly, on a cycle of length $l$ choose a base vertex and let $v_i$ be the products along the first $i$ edges, $0\leq i<l$, starting with the base projection. The full turn $u$ is unitary in the base corner. Cancellation of consecutive inverse edges reduces all words on this cycle to linear combinations of $v_i u^j v_k^*$, $j\in\mathbb Z$. In the cyclic matrices with an arbitrary phase on the closing edge these elements become matrix units times the $j$-th power of the phase. Uniqueness of Laurent coefficients proves separation of the quotient. The extra polynomial $AQ(A)$ is nonzero before imposing the extra relations, by the infinite collection of bounded orbits above.
\end{proof}

There is a reason for keeping the 2 relations at the zero vertex. If we imposed only $AQ(A)=0$, we could still send the 2 letters $z,z^*$ to a formal nilpotent $\eta=\eta^*$ with $\eta^2=0$ in the algebra of dual numbers. This would give $zQ(A)=Q(0)\eta\ne0$.

For arbitrary complex matrices the answer is again simpler. The polynomial $F$ has infinitely many complex periodic points. Indeed for large primes $l$ the polynomial $F^l(s)-s$ has degree $2^l$. Its fixed points inherited from $F$ are $0,\alpha$, with multipliers $r,2-r$ for $F$. Both are simple roots for every odd prime $l$, since neither multiplier raised to $l$ equals $1$. Thus there are points of exact period $l$. Use the cycle with $z e_j=e_{j+1}$ and with the independent letter $z^*$ acting by $e_j\to\mu_j e_{j-1}$. These matrices satisfy the equation. The same polynomial $P$ occurs in the calculation above. Scaling the 2 letters by inverse phases separates the degrees, and the ideal of arbitrary matrix evaluations is $*$-stable by taking adjoints of the substituted original coordinates. This proves $I_{\rm alg}=I$ for every $r$.

Let us compare the preceding result with the matrix models of the compact space, in the sense of \cite{bb}. Recall that a $C^*$-algebra is residually finite dimensional if its finite dimensional $*$-representations separate its elements. Denote the universal $C^*$-algebra of $L_r$ by $C(L_r)$.

\begin{samepage}
\begin{thm}\label{lognorm}
The algebra $C(L_r)$ is residually finite dimensional precisely for $r=4$. For example at $r=39/10$ the matrix points separate the polynomial algebra and fail to separate its universal completion.
\end{thm}
\end{samepage}

\begin{proof}
Suppose first $r<4$. Write $\beta=r/4<1$ and choose $0<\delta<\min(\alpha,F(\beta))$. No positive periodic point is smaller than $\delta$. Indeed, if the minimum $m$ on such a cycle were smaller, the concavity of $F$ would give
\[
 F(s)\geq\min(F(m),F(\beta))>m\qquad (m\leq s\leq\beta),
\]
contradicting the existence of the predecessor of $m$. A continuous function supported inside $(0,\delta)$ and nonzero at some point there therefore gives a function of $A$ killed by all matrices. It is nonzero on a bilateral orbit from Theorem \ref{lograd}, choosing the point away from the exceptional countable set.

At $r=4$ the positive periodic points are dense in $[0,1]$. Indeed
\[
 F(\sin^2\pi t)=\sin^2(2\pi t)
\]
and the periodic grids $j/(2^l-1)$ for doubling become dense. We prove that the matrix representations preserve the norm on the fixed algebra for the circle action $z\to\lambda z$. Its dense polynomial part consists of sums
\[
 B=\sum_{k=0}^K z^k p_k(A)(z^*)^k .
\]
This follows by averaging polynomials over the circle and using Lemma \ref{lognormal}.

In any bounded representation $\ker A$ reduces $z$ and gives the zero point, since $F(0)=0$. On its orthogonal complement write the polar decomposition $z=U\sqrt{F(A)}$. We have $UU^*=1$ and $U^*AU=F(A)$, even when $U^*U\ne1$. It follows that $h(A)U=Uh(F(A))$ for polynomials $h$. Indeed $AU=UF(A)$ by the polar decomposition. Consequently
\[
 B=U^K H(A)(U^*)^K,\qquad
 H(s)=\sum_{k=0}^K p_k(F^{K-k}(s))
                 \prod_{j=K-k+1}^K F^j(s).
\]
To see this, move the factors in $z^k$ to the right of $U^k$ and then use $h(A)=Uh(F(A))U^*$ to bring each term to level $K$.

The norm of $B$ is bounded by the maximum of $|H|$ on $[0,1]$, including the zero point where the value is $H(0)$. Every value of $H$ on a positive periodic orbit appears on the diagonal of a cycle representation. Density gives equality of the universal and matrix norms on the fixed algebra. The intersection of the matrix kernels is invariant under the circle action. If it contains $a$, it contains the average of $a^*a$, which now vanishes. Averaging over a compact group is faithful, as seen by applying states to the continuous positive integrand. Thus $a=0$.

Finally at $r=39/10$ put $b=1/2$, $c=F(b)=39/40$ and $a=F(c)=1521/16000$. We have $a<b<c$ and $F(a)<b$. Thus $F$ maps $[a,b]$ over $[b,c]$ and $[b,c]$ onto $[a,c]$. For every $l\geq2$ we can prescribe one visit to the first interval followed by $l-1$ visits to the second, and then a return. Indeed by taking inverse intervals along these monotone branches we obtain a subinterval of $[a,b]$ mapped onto $[a,b]$ by $F^l$, giving a fixed point there. The common endpoint $b$ cannot be periodic, since for an iterate with odd numerator and even denominator in lowest terms the exponent of $2$ in the denominator more than doubles at the next step. Hence the itinerary has exact period $l$, and Theorem \ref{lograd} applies.
\end{proof}

The distinction in this example is between an infinite set and a dense one. On the polynomial side each coefficient in the proof is a polynomial in a single orbit coordinate. On passing to the completion we can use a continuous function supported in a gap of the periodic set.

Let us return to the problem of lifting an ordinary real equation.

\begin{samepage}
\begin{question}
Let $N\geq3$ and let $F$ have a nonempty compact zero set in $\mathbb R^N$ with $dF$ nowhere zero there. Can we always choose both lifts of Theorem \ref{realize} with residually finite dimensional universal $C^*$-algebras? Can this be done along a whole segment with continuous polynomial norms, as for the concentric spheres?
\end{question}
\end{samepage}

For the original spheres Proposition \ref{twospheres} gives the local ideal test at every nonzero coefficient. The norm argument in Lemma \ref{opengap} excludes radial values in $[-9/10,0]$ for small coefficients and pairs opposite radial values for large coefficients. Proposition \ref{obstruct} explains the limitation of the second method.

\begin{samepage}
\begin{question}
For $N\geq3$, $S=\sum_i x_i^2$ and $1/5<|\lambda|<4/5$, consider
\[
 (S-1)(S-4)+\lambda[x_1,[x_1^2,x_2]]=0 .
\]
Do the matrix points recover every universal polynomial norm? Are these norms continuous in $\lambda$ throughout the remaining range?
\end{question}
\end{samepage}

The least size needed to detect a polynomial also remains open in several cases, including the rank $3$ cone of Proposition \ref{cone}.

\medskip
\noindent\emph{Computations.} The program \texttt{checks.py} checks the pole formulas, the sphere and projection relations, the cubic calculations and the logistic orbits. It tests the alternating Lie polynomial of Section 3, cancellation of both commutators in Section 7 and the 2 matrix enlargements in Section 8, including the estimate for 2 squares in Lemma \ref{rowslacktwo}. It verifies the certificate in Theorem \ref{sharpdc}, the estimates in Lemma \ref{opengap} and Proposition \ref{obstruct}, the rational functions of Lemma \ref{nullpeak}, the matrix weights in Proposition \ref{cancel}, and the example at zero in Theorem \ref{limitnorm}. For Proposition \ref{twospheres} it gives rank $120$ on the $121$ words through degree 4 at each pole in triangular size $17$. For the cone the $88$ normal words through degree 4 have rank $88$ modulo $1009$ on 4 rational points of size $5$. The 2 trees in size $8$ for $(1/2,1/3,-1/4)$ give $191/72$ and $133/36$. The proofs are independent of these checks.

\phantomsection
\end{document}